\documentclass[11pt,a4paper]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,amsthm,mathtools}
\usepackage{array}
\usepackage{tikz-cd}
\usepackage{enumitem}
\usepackage{hyperref}
\usepackage[margin=1.05in]{geometry}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{axiom}[theorem]{Axiom}
\newtheorem{hypothesis}[theorem]{Hypothesis}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Cat}{\mathbf{C}}

\newcommand{\Aat}{\mathbf{A}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\img}{\operatorname{im}}
\newcommand{\kerphi}{\ker_{\phi}(\partial)}
\newcommand{\kerzero}{\ker_{0}(\partial)}
\newcommand{\Iso}{\operatorname{Iso}}
\newcommand{\Bord}{\mathbf{Bord}}
\newcommand{\Cob}{\mathbf{Cob}}
\newcommand{\Hom}{\operatorname{Hom}}

\newcommand{\Man}{\mathbf{Man}}

\newcommand{\Graph}{\mathbf{Graph}}
\newcommand{\Simp}{\mathbf{Simp}}
\newcommand{\Cyl}{\operatorname{Cyl}}
\newcommand{\Tor}{\operatorname{Tor}}

\title[Categories With Boundaries, Bordism and Cobordism]{Categories With Boundaries, Bordism and Cobordism}

\author{Yuri Ximenes Lecca}
\thanks{Formerly publishing as Yuri Ximenes Martins.}
\address{Lemma Group, Brazil}
\email{ximenesyuri@gmx.ie}

\author{Willian Goulart Gomes Velasco}
\address{UTFPR, Curitiba, Brazil}
\email{willianvelasco@utfpr.edu.br}


\begin{document}

\begin{abstract}
We develop a natural-isomorphism, symmetric monoidal variant of Stong's cobordism categories, with boundary categories, exact cobordism categories, and a formal orientation involution. We construct the cospan bordism category \(\mathbf{Bord}(\mathbf C)\), compact closed under bent-cylinder data, and the span cobordism category \(\mathbf{Cob}(\mathbf C)\), which carries canonical Frobenius and hypergraph structures under cartesian hypotheses. Boundary bordism \(H_\partial(\mathbf C)\) is defined as Stong's stable-boundary quotient and categorified by monoidal localization; we prove a Grothendieck presentation \(K(A)/\langle J\rangle\) and a Mayer--Vietoris isomorphism \(H_\partial(\mathbf C)\cong\pi_0(\mathbf{Bord}(\mathbf C))\). We study the relative boundary sequence associated with a boundary subcategory. We isolate a one-step presentation hypothesis sufficient for monoid-level cyclic exactness, a capping criterion for the zero case, and verify the hypothesis for the one- and two-dimensional manifold filtrations at the monoid level. We formulate the exact-couple spectral sequence of a filtered boundary category and compute it for the one-dimensional manifold filtration: its first page is \(\mathbb Z\to\mathbb Z^2\) with differential \(d^1(a,b)=2b\), and it converges to the associated graded. For collared simplicial pairs we prove a monoid-level exact sequence, identify the raw relative term, and show that the exact relative term is its quotient, with equality for \(p=1\). Every Stong cobordism category is a cobordism category in our basic sense; we compare the collarable and exact refinements with Stong's axioms and construct exact and collarable examples that admit no Stong structure. A raw relative sequence for the even graph subcategory fails at the relative term. The oriented, higher-dimensional, and PL-manifold cases remain open.
\end{abstract}

\maketitle

\section{Introduction}

The categorical formulation of cobordism theory begins with Thom's classification of manifolds up to bounding \cite{Thom1954}. Stong subsequently axiomatized precisely the stabilization calculus used below: his cobordism categories have finite sums, an initial object, an additive boundary functor with doubly iterated boundary initial, and a natural boundary inclusion; their closed objects modulo stable boundaries form the cobordism semigroup \cite{Stong1968}. Functorial field theories supply a different, later source of cobordism categories \cite{Atiyah1988,Segal1988}, while many modern compositional models use extrinsic structured cospans \cite{Fong2015,Grandis2007,Grandis2009,BaezCourser2020}. We consider a natural-isomorphism, symmetric monoidal variant of Stong's package, without requiring the additive product to be cocartesian. Thus the basic boundary and stabilization terminology is not claimed to be new.

From this data we form two ordinary span/cospan calculi. In a collarable symmetric monoidal boundary category, a closed-object decomposition $\rho:M\oplus N\simeq\partial W$ gives a cospan bordism $M\to N$, composed by relative pushout when the Mayer--Vietoris gluing axioms hold. Dually, spans $\partial X\leftarrow\Sigma\rightarrow\partial Y$ with closed apex compose by pullback and form $\mathbf{Cob}(\mathbf C)$. The oriented case is formalized by an orientation involution on the boundary category (Definition \ref{def:oriented-boundary}), which passes to a duality functor on $\Bord(\Cat)$ (Proposition \ref{prop:orientation-bord}) and a covariant involution on $\Cob(\Cat)$ (Proposition \ref{prop:orientation-cob}). We give a formal unpacking of compact closedness for dualizable exact cobordism categories, i.e. those equipped with bent-cylinder snake data and the accompanying dinaturality equations; the geometric examples are verified to satisfy it up to standard collar arguments (Proposition \ref{prop:geometric-dualizable}). When the ambient monoidal structure restricts to a cartesian structure on $\ker_{\phi}(\partial)$, the Frobenius structures in $\mathbf{Cob}(\mathbf C)$ are the standard diagonal special commutative Frobenius structures in span categories \cite{CarboniWalters1987,LackWaltersWood2010,Lack2004,CoyaFong2017,FongSpivak2019}; the precise hypotheses are stated in Theorem \ref{thm:span-frobenius}.

Boundary bordism is Stong's stable-boundary quotient in the collarable setting, here extended to additive symmetric monoidal boundary categories and categorified by Day's monoidal localization \cite{Stong1968,Day1973}. Under the gluing axiom, and when every closed object is active, it agrees with $\pi_0(\mathbf{Bord}(\mathbf C))$. We prove a conditional relative boundary sequence; its final stage assumes equality between the generated congruence and an explicit one-step relation, rather than transitivity alone. This sequence is a monoid-level analogue of the localization sequences of algebraic \(K\)-theory \cite{Quillen1973,Grayson1976}; no higher \(K\)-groups are constructed here.

The organization is as follows. Sections \ref{sec:boundary}--\ref{sec:monoidal} develop the boundary and monoidal axioms, including the formal orientation structure of Section \ref{subsec:oriented-boundaries}. Section \ref{sec:bordisms} develops cospan bordisms, the Mayer--Vietoris axioms, the cospan bordism category, and the compact-closedness and Frobenius generator criteria. Section \ref{sec:span-cobordisms} develops the dual span cobordism category and the span Frobenius theorem. Section \ref{sec:homotopy} develops boundary bordism, the Grothendieck presentation, the relative sequence, the comparison of the raw and exact relative monoids, and the filtered spectral sequence; the localization, Grothendieck, and exact-couple material is standard and can be skipped on a first reading. Section \ref{sec:stong-comparison} gives the formal comparison with Stong's cobordism categories and constructs examples in our sense that are not Stong. Section \ref{sec:examples} contains the examples and computations, with the exactness question as the guiding thread; the even-graph example is a raw illustration in Section \ref{subsec:graphs}. The standard manifold computations are consistency checks. A reader interested mainly in the new material may read Section \ref{subsec:relative-exact}, Section \ref{sec:stong-comparison}, and Section \ref{sec:examples}. The logical dependencies are as follows: Theorem \ref{thm:relative-exact-sequence} is the conditional general criterion; Proposition \ref{prop:manifold-d1-relative} is its main nondegenerate application; Theorem \ref{thm:simp-filtered-exactness} is proved independently of the criterion by a direct dimension argument; and Proposition \ref{prop:graph-relative} is a raw illustration outside the exact setting.

\emph{Contributions and scope.} The framework is a natural-isomorphism variant of Stong's; the localization, Grothendieck presentation, and exact-couple material are standard and are stated with references, not claimed as new. Section \ref{sec:stong-comparison} makes the comparison with Stong's axioms formal: every Stong cobordism category is a cobordism category in our basic sense, every Stong category with monic boundaries and the gluing axioms is exact in our sense, and Examples \ref{ex:manifold-embeddings}--\ref{ex:pointed-noninitial} show that the basic and exact notions are strictly broader. The contribution to the exactness problem is a precise exactness calculus for the relative boundary sequence: we isolate a one-step equality (Hypothesis \ref{hyp:one-step}) sufficient for cyclic exactness (Theorem \ref{thm:relative-exact-sequence}), isolate the zero case (Proposition \ref{prop:capping-criterion}), and verify the one-step equality for the one-dimensional manifold filtration and, at the monoid level, for the two-dimensional filtration. The simplicial filtration is proved exact independently by a direct dimension argument (Theorem \ref{thm:simp-filtered-exactness}). The one-step equality remains open for $\Man^d_{\mathrm{cpt}}$ with $d\ge3$, for the oriented variant, and for the PL-manifold subcategory; this is the main open problem. The even-graph example is a raw illustration of relative-term failure, not a test of the one-step hypothesis.

The examples are deliberately concrete. The two-term chain-pair category illustrates the span Frobenius theorem. Compact collared smooth manifolds recover the classical cobordism groups in dimensions below the ambient dimension \(d\). Graphs with boundary leaves form a free boundary bordism monoid, and the relative sequence for the even graph subcategory exhibits an exactness failure. Collared simplicial pairs and relative finite sets illustrate the monoid-level relative sequence.

Every Stong cobordism category is a cobordism category in our basic sense (Theorem \ref{thm:stong-is-boundary}); if its coproduct injections and boundary inclusions are monic, it is collarable, and if in addition it satisfies the Mayer--Vietoris gluing axioms, it is an exact cobordism category in our sense (Theorem \ref{thm:stong-exact}). The converse fails in both directions: the two-term chain-pair category is Stong but not exact (Remark \ref{rem:stong-not-exact}), while the embedding subcategory of compact manifolds and the injective relative-set category are exact or collarable in our sense but have no finite coproducts, hence are not Stong (Examples \ref{ex:manifold-embeddings} and \ref{ex:set-injections}). The examples of this paper include the two-term chain-pair, simplicial-pair, relative-set, and graph categories; they are not all geometric cobordism categories and do not all satisfy the full exact-cobordism axioms. We do not attempt a comparison with the higher-categorical cobordism frameworks; the present paper is strictly 1-categorical.

\emph{Scope.} The general exactness theorem is conditional, and the open cases are stated above. The standard manifold computations are consistency checks, not new topological invariants.

\section{Categories with Boundaries}\label{sec:boundary}

\subsection{Axiomatics of Boundary Structures}

\begin{remark}[Size convention]\label{rem:size}
Whenever isomorphism classes of objects are used to form a set-based monoid, Grothendieck group, or Gabriel--Zisman localization, the relevant category is assumed to be essentially small in the chosen universe. Equivalently, the statements may be read after passage to a larger universe. All concrete examples below are essentially small; in particular, vector-space examples use finite-dimensional vector spaces.
\end{remark}

\begin{remark}[Notation and Conventions]\label{rem:conventions}
For a category $\mathcal A$, we write $\Iso(\mathcal A)$ for the \emph{set of isomorphism classes of objects} of $\mathcal A$, and $\mathcal A^{\simeq}$ for its groupoid core. Thus $\Iso(\kerzero)$ is a commutative monoid under $\oplus$, while $H_{\partial}(\Cat)$ is its quotient by stable boundary equivalence. The group completion of a commutative monoid $M$ is denoted $\operatorname{Gr}(M)$, and for a set $S$ we write $\operatorname{Free}_{\mathrm{CMon}}(S)$ for the free commutative monoid on $S$ (the monoid of finitely supported functions $S\to\mathbb N$ under addition). A ``boundary bordism group'' means $\operatorname{Gr}(H_{\partial}(\Cat))$; the raw $H_{\partial}(\Cat)$ is only a commutative monoid in general. The word ``additive'' in ``additive monoidal category with boundaries'' refers to the monoidal operation $\oplus$ and does not imply that the underlying category is additive in the abelian sense. In the geometric examples, dimension is locally constant: different connected components of an object may have different dimensions unless a pure-dimensional condition is stated explicitly. The $n$-th dimensional part of a boundary bordism group is the subgroup generated by closed $n$-manifolds. When a full symmetric monoidal subcategory $\mathcal B_\partial\subseteq\kerzero$ is fixed, we write $H_\partial(\Cat;\mathcal B_\partial)\coloneqq\Iso(\mathcal B_\partial)/{\sim_\partial}$ for the restricted boundary bordism monoid; the unrestricted $H_\partial(\Cat)$ uses $\mathcal B_\partial=\kerzero$. The two can differ already for $\Man^1_{\mathrm{cpt}}$: the unrestricted monoid is $\mathbb N\times\mathbb Z/2\mathbb Z$, while the restriction to closed $0$-manifolds is $\mathbb Z/2\mathbb Z$. The notation $H_\partial(\Cat,\mathbf S_0)$ (with a comma) denotes the relative monoid of a boundary subcategory $\mathbf S_0\subseteq\Cat$, a different construction; the semicolon and comma notations should not be confused. In summary, $H_\partial(\Cat)$ is unrestricted, $H_\partial(\Cat;\mathcal B_\partial)$ is the restriction to a full subcategory of closed objects, $H_\partial(\Cat,\mathbf S_0)$ is the relative monoid of Definition \ref{def:relative-monoid} under the exactness hypotheses of Definition \ref{def:exact-relative-pair} (with the raw/direct-sum analogue used in the non-exact examples), $H_\partial^{\mathrm{raw}}(\Cat,\mathbf S_0)$ is the raw relative monoid, and $H_\partial^{\mathrm{amb}}(\mathcal B,\mathcal A)$ is the ambient-pair monoid.
\end{remark}

Let $\Cat$ be a category. Given an object $\phi \in \Cat$, we denote by $c_{\phi}: \Cat \to \Cat$ the constant functor sending every object $X \in \Cat$ to $\phi$ and every morphism $f: X \to Y$ to $\id_{\phi}: \phi \to \phi$.

\begin{definition}[Boundary Structure and Boundary Category]\label{def:boundary-cat}
Let $\Cat$ be a category. A \emph{boundary structure} on $\Cat$ is a quadruple $(\phi, \partial, \alpha, \imath)$ consisting of:
\begin{enumerate}[label=(\arabic*)]
    \item a distinguished object $\phi \in \Cat$, called the \emph{empty-boundary object};
    \item an endofunctor $\partial: \Cat \to \Cat$, called the \emph{boundary functor};
    \item a natural isomorphism $\alpha: \partial^2 \Rightarrow c_{\phi}$, called the \emph{nilpotency isomorphism}, such that for every morphism $f: X \to Y$ in $\Cat$, the following naturality triangle commutes:
    \[
    \begin{tikzcd}
        \partial^2 X \arrow[dd, "\partial^2 f"'] \arrow[dr, "\alpha_X", "\sim"'] \\
        & \phi \\
        \partial^2 Y \arrow[ur, "\alpha_Y"', "\sim"]
    \end{tikzcd}
    \]
    \item a natural transformation $\imath: \partial \Rightarrow \id_{\Cat}$, called the \emph{boundary (or collar) inclusion}, such that for every morphism $f: X \to Y$ in $\Cat$, the following naturality square commutes:
    \[
    \begin{tikzcd}
        \partial X \arrow[r, "\imath_X"] \arrow[d, "\partial f"'] & X \arrow[d, "f"] \\
        \partial Y \arrow[r, "\imath_Y"'] & Y
    \end{tikzcd}
    \]
\end{enumerate}
A category equipped with a boundary structure is called a \emph{category with boundaries} (or a \emph{boundary category}).
\end{definition}

\begin{definition}[Embedded, Ordinary, and Coherent Boundary Categories]\label{def:embedded-ordinary-coherent}
Let $(\Cat, \phi, \partial, \alpha, \imath)$ be a boundary category.
\begin{enumerate}[label=(\roman*)]
    \item $\Cat$ has \emph{embedded boundaries} if $\imath_X: \partial X \to X$ is a monomorphism for every $X \in \Cat$.
    \item $\Cat$ is \emph{ordinary} if the morphism $\imath_{\phi}: \partial\phi \to \phi$ is an isomorphism.
    \item An ordinary boundary category is \emph{coherent} if:
    \begin{enumerate}[label=(\alph*)]
        \item (\emph{Well-pointedness of $\partial$}) For every object $X \in \Cat$, the two canonical morphisms $\partial(\imath_X), \imath_{\partial X}: \partial^2 X \to \partial X$ coincide; equivalently, the following square with identity edges commutes:
        \[
        \begin{tikzcd}
            \partial^2 X \arrow[r, "\partial(\imath_X)"] \arrow[d, "\imath_{\partial X}"'] & \partial X \arrow[d, equal] \\
            \partial X \arrow[r, equal] & \partial X
        \end{tikzcd}
        \]
        \item (\emph{Unit compatibility at $\phi$}) At the distinguished object $\phi$, the nilpotency isomorphism $\alpha_{\phi}: \partial^2 \phi \to \phi$ satisfies $\alpha_{\phi}=\imath_{\phi}\circ\partial(\imath_{\phi})$, i.e.\ the following triangle of isomorphisms commutes:
        \[
        \begin{tikzcd}
            \partial^2 \phi \arrow[r, "\partial(\imath_{\phi})", "\sim"'] \arrow[dr, "\alpha_{\phi}"', "\sim"] & \partial\phi \arrow[d, "\imath_{\phi}", "\sim"'] \\
            & \phi
        \end{tikzcd}
        \]
    \end{enumerate}
\end{enumerate}
\end{definition}

\begin{remark}[Well-Pointedness Is Automatic for Embedded Boundaries]\label{rem:well-pointed-automatic}
If \(\imath_X\) is monic for every \(X\), then the well-pointedness condition of Definition \ref{def:embedded-ordinary-coherent}(iii)(a) is automatic. Indeed, applying naturality of \(\imath\) to \(f=\imath_X:\partial X\to X\) gives \(\imath_X\circ\partial(\imath_X)=\imath_X\circ\imath_{\partial X}\); since \(\imath_X\) is monic, \(\partial(\imath_X)=\imath_{\partial X}\). Thus condition (iii)(a) is recorded only for reference and does not impose an additional restriction on embedded boundary categories.
\end{remark}

\begin{lemma}[Coherence in Boundary Categories with Initial $\phi$]\label{lem:initial-coherence}
Suppose $(\Cat, \phi, \partial, \alpha, \imath)$ is a boundary category in which $\phi$ is an initial object, and for each $X \in \Cat$ let $u_X: \phi \to X$ denote the unique morphism from $\phi$. Then for every $X \in \Cat$, we have $\imath_{\partial X} = u_{\partial X} \circ \alpha_X$ (and $\partial(\imath_X) = \imath_{\partial X} = u_{\partial X} \circ \alpha_X$ automatically), so that the following square commutes:
\[
\begin{tikzcd}
    \partial^2 X \arrow[r, "\alpha_X", "\sim"'] \arrow[d, "\imath_{\partial X}"'] & \phi \arrow[d, "u_{\partial X}"] \\
    \partial X \arrow[r, "\id_{\partial X}"'] & \partial X
\end{tikzcd}
\]
Furthermore, if $\Cat$ is ordinary, then $\alpha_{\phi} = \imath_{\phi} \circ \partial(\imath_{\phi})$ holds automatically as well, so every ordinary boundary category with initial $\phi$ is coherent in the sense of Definition \ref{def:embedded-ordinary-coherent}(iii).
\end{lemma}

\begin{proof}
Because $\phi$ is initial, $\Hom_{\Cat}(\phi, \partial X)$ contains a single morphism $u_{\partial X}$. Since $\alpha_X: \partial^2 X \to \phi$ is an isomorphism, precomposition with $\alpha_X$ identifies $\Hom_{\Cat}(\phi, \partial X)$ with $\Hom_{\Cat}(\partial^2 X, \partial X)$, so the latter is also a singleton. This forces both $\imath_{\partial X} = u_{\partial X} \circ \alpha_X$ and $\partial(\imath_X) = u_{\partial X} \circ \alpha_X$. Similarly, at $X = \phi$, $\Hom_{\Cat}(\partial^2\phi, \phi)$ is a singleton via $\alpha_{\phi}: \partial^2\phi \xrightarrow{\sim} \phi$, forcing $\alpha_{\phi} = \imath_{\phi} \circ \partial(\imath_{\phi})$.
\end{proof}

\begin{remark}[Ambient Gluing Data and Relative Boundary Excision]\label{rem:ambient-pair}
Gluing along a shared boundary component $N$ sends $N$ into the interior. Consequently, the ambient cocone maps need not preserve boundaries and must not be required to do so. We therefore specify a faithful monoidal functor $U:\Cat\to\widetilde{\Cat}$ into an ambient category whose morphisms are allowed to forget boundary preservation. The structured pair data used below are only
\[
\big(U(X),U(\partial X),U(\imath_X)\big),\qquad X\in\Cat;
\]
no extension of $\partial$ to $\widetilde{\Cat}$ is assumed. A \emph{relative boundary-excised pushout} is additional structure, not an assertion that every such $U$ supplies it. Given decompositions $\partial W_1\simeq A_1\oplus N$ and $\partial W_2\simeq N\oplus A_2$ (or $\partial W_2\simeq N^*\oplus A_2$ in the oriented case, with $N^*$ the orientation reversal of Remark \ref{rem:orientation-involution}), it consists of an object $W_1\amalg_N^{\mathrm{rel}}W_2\in\Cat$, an ambient identification of its total object with the pushout of the two collar legs, and a boundary identification with $A_1\oplus A_2$, compatible with the unglued boundary inclusions. Axioms \ref{ax:mv-pushout}--\ref{ax:mv-cylinder} list the existence and coherence properties required of this operation. When $U$ is the identity and $\oplus$ is cocartesian, this is the collar-parametrized restriction of the structured-cospan construction \cite{BaezCourser2020}.
\end{remark}

\subsection{Fundamental Subcategories and Fixed Points}

\begin{definition}[Boundary, Boundaryless, and Bounded Objects]\label{def:fundamental-subcats}
Let $(\Cat, \phi, \partial, \alpha, \imath)$ be a boundary category. Recall that a subcategory $\mathbf{S} \subseteq \Cat$ is \emph{full} if $\Hom_{\mathbf{S}}(A,B) = \Hom_{\Cat}(A,B)$ for all objects $A, B \in \mathbf{S}$. We define three full subcategories of $\Cat$ by specifying their classes of objects:
\begin{enumerate}[label=(\arabic*)]
    \item The \emph{subcategory of boundary objects}, denoted $\img(\partial)$, is the full subcategory of $\Cat$ whose objects are those $Y \in \Cat$ for which there exist an object $X \in \Cat$ and an isomorphism $Y \simeq \partial X$.
    \item The \emph{subcategory of boundaryless (or closed) objects}, denoted $\kerphi$, is the full subcategory of $\Cat$ whose objects are those $X \in \Cat$ such that $\partial X \simeq \phi$. (When $\phi$ is denoted by $0$, $\emptyset$, or $1$ in additive, geometric, or cartesian settings, or when the ambient category needs to be emphasized, we write $\kerzero$, $\ker_{\emptyset}(\partial)$, $\ker_1(\partial)$, or $\ker(\partial_{\Cat})$ interchangeably for $\kerphi$.)
    \item The \emph{subcategory of objects with non-trivial boundary}, denoted $\Cat^{\partial}$, is the full subcategory of $\Cat$ whose objects are those $X \in \Cat$ such that $\partial X \not\simeq \phi$.
\end{enumerate}
\end{definition}

\begin{proposition}[Basic Relations]\label{prop:basic-relations}
Let $(\Cat, \phi, \partial, \alpha, \imath)$ be a boundary category. Then:
\begin{enumerate}[label=(\roman*)]
    \item $\img(\partial) \subseteq \kerphi$.
    \item The full subcategories $\Cat^{\partial}$ and $\kerphi$ are disjoint and partition $\operatorname{Ob}(\Cat)$.
    \item If $X \in \Cat$ is an object such that $\imath_X: \partial X \to X$ is an isomorphism, then $X \simeq \phi$. Thus, up to isomorphism, $\phi$ is the unique fixed object of $\partial$ via $\imath$.
    \item If $\Cat$ is ordinary, then $\phi \in \img(\partial) \subseteq \kerphi$. Conversely, if $\phi$ is initial, then $\Cat$ is ordinary if and only if $\phi \in \kerphi$, and also if and only if $\phi \in \img(\partial)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) If $Y \in \img(\partial)$, pick an isomorphism $f: Y \to \partial X$. By functoriality of $\partial$, $\partial f: \partial Y \to \partial^2 X$ is an isomorphism. Composing with $\alpha_X$ gives the commutative triangle of isomorphisms
\[
\begin{tikzcd}
    \partial Y \arrow[r, "\partial f", "\sim"'] \arrow[dr, dashed, "\sim"'] & \partial^2 X \arrow[d, "\alpha_X", "\sim"'] \\
    & \phi
\end{tikzcd}
\]
so $\partial Y \simeq \phi$ and $Y \in \kerphi$.

(ii) Immediate from the definitions of $\kerphi$ and $\Cat^{\partial}$.

(iii) Suppose $\imath_X: \partial X \to X$ is an isomorphism. Because the functor $\partial$ preserves isomorphisms, $\partial(\imath_X): \partial^2 X \to \partial X$ is also an isomorphism. Combining this with $\alpha_X: \partial^2 X \to \phi$, we obtain the composite isomorphism $\imath_X \circ \partial(\imath_X) \circ \alpha_X^{-1}: \phi \xrightarrow{\sim} X$:
\[
\begin{tikzcd}[column sep=large]
    \partial^2 X \arrow[r, "\partial(\imath_X)", "\sim"'] \arrow[d, "\alpha_X"', "\sim"] & \partial X \arrow[d, "\imath_X", "\sim"'] \\
    \phi \arrow[r, dashed, "{\imath_X \circ \partial(\imath_X) \circ \alpha_X^{-1}}"', "\sim"] & X
\end{tikzcd}
\]
Therefore $X \simeq \phi$.

(iv) If $\Cat$ is ordinary, then $\imath_{\phi}: \partial\phi \to \phi$ is an isomorphism, so $\phi \in \img(\partial)$, and hence $\phi \in \kerphi$ by (i). Conversely, assume that $\phi$ is initial. If $\phi \in \kerphi$, then $\partial\phi \simeq \phi$; since $\Hom_{\Cat}(\phi,\phi)$ and $\Hom_{\Cat}(\partial\phi,\phi)$ are singletons by initiality and the isomorphism $\partial\phi\simeq\phi$, the unique map $\imath_{\phi}:\partial\phi\to\phi$ is an isomorphism. The same argument applies if $\phi\in\img(\partial)$, since then $\partial\phi\simeq\phi$ as well. Without initiality (or another hypothesis forcing the relevant hom-set to be a singleton), membership of $\phi$ in $\kerphi$ or $\img(\partial)$ does not by itself imply that the specified collar map $\imath_{\phi}$ is invertible.
\end{proof}

%==============================================================================
\section{Monoidal Boundary Categories}\label{sec:monoidal}
%==============================================================================

To capture both disjoint unions ($\sqcup$) and geometric products of manifolds---or direct sums ($\oplus$) of chain complexes---we use an \emph{additive} monoidal boundary structure $(\Cat, \oplus, 0)$.

\begin{definition}[Additive (Cocartesian-Type) Monoidal Category with Boundaries]\label{def:monoidal-boundary}
An \emph{additive (or cocartesian-type) monoidal category with boundaries} is a monoidal category $(\Cat, \oplus, 0)$ equipped with a boundary structure $(\phi, \partial, \alpha, \imath)$ such that:
\begin{enumerate}[label=(\arabic*)]
    \item There is a specified isomorphism $\epsilon: \phi \to 0$ (identifying $\phi = 0$);
    \item $\partial: (\Cat, \oplus, 0) \to (\Cat, \oplus, 0)$ is a strong monoidal functor equipped with natural monoidal coherence isomorphisms $\mu_{X,Y}: \partial(X \oplus Y) \to \partial X \oplus \partial Y$ and $\mu_0: \partial 0 \to 0$;
    \item $\alpha: \partial^2 \Rightarrow c_{0}$ and $\imath: \partial \Rightarrow \id_{\Cat}$ are natural transformations, with the unit compatibility $\imath_{0} = \mu_0$ (under the identification $\phi = 0$ via $\epsilon$, with $\epsilon \circ \alpha_0 = \mu_0 \circ \partial\mu_0$) and, for all $X, Y \in \Cat$, the coherence for $\imath$ displayed below; the corresponding coherence for $\alpha$ is the standard monoidal coherence of the nilpotency isomorphism and is used only through the identification $\epsilon\circ\alpha_0=\mu_0\circ\partial\mu_0$:
    \[
    \begin{tikzcd}
        \partial(X \oplus Y) \arrow[r, "\mu_{X,Y}", "\sim"'] \arrow[dr, "\imath_{X \oplus Y}"'] & \partial X \oplus \partial Y \arrow[d, "\imath_X \oplus \imath_Y"] \\
        & X \oplus Y
    \end{tikzcd}
    \]
    and the coherence for $\alpha$ is the commutativity of
    \[
    \begin{tikzcd}
        \partial^2(X\oplus Y) \arrow[r, "\alpha_{X\oplus Y}"] \arrow[d, "\sim"'] & 0 \\
        \partial^2X\oplus\partial^2Y \arrow[r, "\alpha_X\oplus\alpha_Y"'] & 0\oplus0 \arrow[u, "\sim"']
    \end{tikzcd}
    \]
    where the vertical isomorphism is the monoidal coherence of $\partial^2$ and the right vertical isomorphism is the unit isomorphism.
\end{enumerate}
If $(\Cat, \oplus, 0)$ is symmetric monoidal and $\partial, \alpha, \imath$ are symmetric monoidal, we call $\Cat$ an \emph{additive symmetric monoidal category with boundaries}.
\end{definition}

\begin{definition}[Collarable Boundary Category]\label{def:collarable}
A \emph{collarable boundary category} is an ordinary additive symmetric monoidal category with embedded boundaries $(\Cat, \oplus, 0, \partial, \alpha, \imath)$ in which the additive unit $0 = \phi$ is initial and, for all $A,B$, the canonical maps $\id_A\oplus u_B:A\oplus0\to A\oplus B$ and $u_A\oplus\id_B:0\oplus B\to A\oplus B$---composed with the unitors $A\cong A\oplus0$ and $0\oplus B\cong B$ in the non-strict case---are monomorphisms. The last condition is not automatic for an arbitrary semicocartesian monoidal category and is imposed so that all bordism collar legs are monic.
\end{definition}

\begin{remark}[Ordinarity Is Automatic]\label{rem:ordinary-automatic}
If \(0=\phi\) is initial and boundaries are embedded, then \(\imath_\phi:\partial\phi\to\phi\) is an isomorphism: the unique morphism \(u:\phi\to\partial\phi\) satisfies \(\imath_\phi\circ u=\id_\phi\), and \(\imath_\phi\) is monic; since a monic split epimorphism is an isomorphism, \(\imath_\phi\) is an isomorphism. Hence the word ``ordinary'' in Definition \ref{def:collarable} is redundant under the stated hypotheses.
\end{remark}

\begin{remark}[Canonical Boundary Inclusions in Collarable Boundary Categories]\label{rem:collarable-injections}
A monoidal category whose unit is initial is called \emph{semicocartesian}. Initiality alone does not make the following maps monic, which is why Definition \ref{def:collarable} includes that requirement. For every pair $A,B$, the unique initial morphisms $u_A,u_B$ induce canonical maps $\eta_A: A \to A \oplus B$ and $\eta_B: B \to A \oplus B$ fitting into the commutative cospan diagram:
\[
\begin{tikzcd}
    A \arrow[d, "\sim"'] \arrow[dr, "\eta_A"] && B \arrow[d, "\sim"] \arrow[dl, "\eta_B"'] \\
    A \oplus 0 \arrow[r, "\id_A \oplus u_B"'] & A \oplus B & 0 \oplus B \arrow[l, "u_A \oplus \id_B"]
\end{tikzcd}
\]
This canonical cospan structure is what allows boundaries $\partial W \simeq M \oplus N$ to be decomposed into incoming and outgoing collar inclusions $M \to \partial W \leftarrow N$.
\end{remark}

\begin{proposition}[Stability of the Fundamental Subcategories]\label{prop:monoidal-subcats}
In any ordinary additive (symmetric) monoidal category with boundaries $(\Cat, \oplus, 0, \partial, \alpha, \imath)$:
\begin{enumerate}[label=(\roman*)]
    \item Both $\img(\partial)$ and $\kerzero$ are full (symmetric) monoidal subcategories of $(\Cat, \oplus, 0)$.
    \item The subcategory $\Cat^{\partial}$ does not contain $0$. It is closed under $\oplus$ if and only if $\img(\partial)$ has no non-trivial zero sums under $\oplus$ (i.e., $A \oplus B \simeq 0$ implies $A \simeq 0$ and $B \simeq 0$ for all $A, B \in \img(\partial)$).
\end{enumerate}
\end{proposition}

\begin{proof}
(i) Ordinarity gives $0 \in \img(\partial) \subseteq \kerzero$. For $X, Y \in \kerzero$, $\partial(X \oplus Y) \simeq \partial X \oplus \partial Y \simeq 0 \oplus 0 \simeq 0$, so $X \oplus Y \in \kerzero$. For $A \simeq \partial X$ and $B \simeq \partial Y$, $A \oplus B \simeq \partial X \oplus \partial Y \simeq \partial(X \oplus Y) \in \img(\partial)$.

(ii) Since $\partial 0 \simeq 0$, $0 \notin \Cat^{\partial}$. Given $X, Y \in \Cat^{\partial}$, we have $\partial X \not\simeq 0$ and $\partial Y \not\simeq 0$. Since $\partial(X \oplus Y) \simeq \partial X \oplus \partial Y$, we have $X \oplus Y \in \Cat^{\partial}$ for all $X, Y \in \Cat^{\partial}$ if and only if the direct sum of two non-zero boundary objects is never isomorphic to $0$.
\end{proof}

A \emph{collar monomorphism} is a monomorphism obtained by composing isomorphisms in $\Cat$ with canonical maps of the form $\id_A\oplus u_B:A\oplus0\to A\oplus B$ and $u_A\oplus\id_B:0\oplus B\to A\oplus B$, where $u_X:0\to X$ is the unique initial morphism. This is the class of monomorphisms along which relative boundary excision is required.

\subsection{Oriented Boundary Categories}\label{subsec:oriented-boundaries}

The unoriented theory is the special case \((-)^*=\id_{\Cat}\), \(\varepsilon=\id\), \(\beta=\id\). For the oriented theory we record the orientation data explicitly. We work relative to a faithful functor \(U:\Cat\to\widetilde{\Cat}\) into an ambient category, as in Remark \ref{rem:ambient-pair}; the orientation-reversing identifications \(\varepsilon_X\) are isomorphisms in \(\widetilde{\Cat}\) and need not be morphisms of \(\Cat\).

\begin{definition}[Oriented Boundary Category]\label{def:oriented-boundary}
An \emph{oriented boundary category} is a tuple
\[
(\Cat,\widetilde{\Cat},U,\phi,\partial,\alpha,\imath,(-)^*,\iota,\varepsilon,\beta)
\]
consisting of:
\begin{enumerate}[label=(\roman*)]
    \item a boundary category \((\Cat,\phi,\partial,\alpha,\imath)\) and a faithful functor \(U:\Cat\to\widetilde{\Cat}\);
    \item an endofunctor \((-)^*:\Cat\to\Cat\);
    \item a natural isomorphism \(\iota:\id_{\Cat}\Rightarrow((-)^*)^*\) satisfying the standard involution coherences;
    \item for every \(X\in\Cat\), an isomorphism \(\varepsilon_X:U(X)\to U(X^*)\) in \(\widetilde{\Cat}\), natural in \(X\);
    \item natural isomorphisms \(\beta_X:\partial(X^*)\to(\partial X)^*\) in \(\Cat\), and an isomorphism \(\beta_\phi:\phi^*\to\phi\);
\end{enumerate}
such that:
\begin{enumerate}[label=(\arabic*)]
    \item \(\varepsilon_{X^*}\circ\varepsilon_X=U(\iota_X)\) for every \(X\in\Cat\);
    \item the boundary inclusion is compatible with \(\varepsilon\): the triangle
    \[
    \begin{tikzcd}[column sep=large]
        U(\partial X) \arrow[r, "\varepsilon_{\partial X}", "\sim"'] \arrow[dr, "\varepsilon_X\circ U(\imath_X)"'] & U((\partial X)^*) \arrow[d, "U(\imath_{X^*})\circ U(\beta_X)^{-1}"] \\
        & U(X^*)
    \end{tikzcd}
    \]
    commutes;
    \item the nilpotency isomorphism is compatible with \(\beta\): the square
    \[
    \begin{tikzcd}[column sep=large]
        \partial^2(X^*) \arrow[r, "\alpha_{X^*}"] \arrow[d, "\beta_{\partial X}\circ\partial\beta_X"'] & \phi \arrow[d, "\beta_\phi"] \\
        (\partial^2X)^* \arrow[r, "(\alpha_X)^*"'] & \phi^*
    \end{tikzcd}
    \]
    commutes;
    \item for every morphism \(f:X\to Y\) in \(\Cat\), the naturality square
    \[
    \begin{tikzcd}[column sep=large]
        U(X) \arrow[r, "\varepsilon_X", "\sim"'] \arrow[d, "U(f)"'] & U(X^*) \arrow[d, "U(f^*)"] \\
        U(Y) \arrow[r, "\varepsilon_Y", "\sim"'] & U(Y^*)
    \end{tikzcd}
    \]
    commutes in \(\widetilde{\Cat}\);
    \item the empty boundary is fixed: \(U(\beta_\phi)\circ\varepsilon_\phi=\id_{U(\phi)}\).
\end{enumerate}
The oriented boundary category is \emph{strict} if \(((-)^*)^*=\id_{\Cat}\) and \(\iota=\id_{\Cat}\). It is \emph{unoriented} if \((-)^*=\id_{\Cat}\), \(\varepsilon=\id\), and \(\beta=\id\).
\end{definition}

\begin{definition}[Oriented Additive Monoidal Boundary Category]\label{def:oriented-monoidal-boundary}
Let \(\Cat\) be an oriented boundary category in the sense of Definition \ref{def:oriented-boundary}, with the notation thereof, equipped with an additive symmetric monoidal structure \((\Cat,\oplus,0)\) for which \(U\) is monoidal. It is \emph{monoidally oriented} if:
\begin{enumerate}[label=(\roman*)]
    \item \((-)^*\) is strong symmetric monoidal, with natural isomorphisms
    \[
    \kappa_{X,Y}:(X\oplus Y)^*\xrightarrow{\ \sim\ }X^*\oplus Y^*,
    \qquad
    \kappa_0:0^*\xrightarrow{\ \sim\ }0;
    \]
    \item \(\varepsilon\) is monoidal: for all \(X,Y\in\Cat\),
    \[
    \kappa_{X,Y}\circ\varepsilon_{X\oplus Y}=\varepsilon_X\oplus\varepsilon_Y,
    \qquad
    \kappa_0\circ\varepsilon_0=\id_0
    \]
    under the monoidal identifications \(U(X\oplus Y)\cong U(X)\oplus U(Y)\) and \(U(X^*\oplus Y^*)\cong U(X^*)\oplus U(Y^*)\), and the identification \(0^*\cong0\);
    \item the boundary isomorphisms \(\beta\) are monoidal: under \(\kappa\), the isomorphism \(\beta_{X\oplus Y}\) corresponds to \(\beta_X\oplus\beta_Y\), and \(\beta_0\) corresponds to \(\kappa_0\);
    \item \((-)^*\) is compatible with the symmetry: for all \(X,Y\),
    \[
    \kappa_{Y,X}\circ(\tau_{X,Y})^*=\tau_{X^*,Y^*}\circ\kappa_{X,Y}.
    \]
\end{enumerate}
\end{definition}

\begin{proposition}[Orientation on Fundamental Subcategories]\label{prop:orientation-fundamental}
Let $\Cat$ be an oriented boundary category, with the notation of Definition \ref{def:oriented-boundary}.
\begin{enumerate}[label=(\roman*)]
    \item \((-)^*\) preserves \(\ker_0(\partial)\) and \(\img(\partial)\).
    \item The assignment \([X]\mapsto[X^*]\) defines an involution on \(\Iso(\ker_0(\partial))\) and on \(\Iso(\img(\partial))\).
    \item If the category is monoidally oriented in the sense of Definition \ref{def:oriented-monoidal-boundary}, then this involution is compatible with \(\oplus\).
\end{enumerate}
\end{proposition}

\begin{proof}
(i) By Definition \ref{def:oriented-boundary} there is a natural isomorphism \(\beta_X:\partial(X^*)\to(\partial X)^*\). If \(\partial X\simeq0\), then \(\partial(X^*)\simeq0^*\simeq0\) by the orientation structure on \(\phi\), so \(X^*\in\ker_0(\partial)\). If \(X\simeq\partial Y\), then \(X^*\simeq(\partial Y)^*\cong\partial(Y^*)\in\img(\partial)\).

(ii) The natural isomorphism \(\iota_X:X\to X^{**}\) identifies the double dual with the identity, so the assignment is an involution on isomorphism classes.

(iii) The monoidal isomorphisms \(\kappa_{X,Y}:(X\oplus Y)^*\to X^*\oplus Y^*\) show that the involution is compatible with \(\oplus\).
\end{proof}

%==============================================================================
\section{Bordisms and Cospan Bordism Categories}\label{sec:bordisms}
%==============================================================================

In this section we develop the cospan calculus of \emph{bordisms}: closed-object decompositions of boundaries, collar parametrizations, relative pushout composition, and the Mayer--Vietoris gluing axioms. The dual span calculus, together with its Frobenius structures, is developed separately in Section \ref{sec:span-cobordisms}.

\subsection{Cospans and Pushouts}

\begin{definition}[Spans, Cospans, and Pushouts]\label{def:cospan-pushout}
Let $\Cat$ be a category.
\begin{enumerate}[label=(\arabic*)]
    \item A \emph{span} from $A$ to $B$ with apex $S$ is a diagram $A \xleftarrow{s} S \xrightarrow{t} B$; a \emph{cospan} from $A$ to $B$ with apex $W$ is a diagram $A \xrightarrow{\ell} W \xleftarrow{r} B$.
    \item The \emph{pushout} of a span $W_1 \xleftarrow{f_1} N \xrightarrow{f_2} W_2$, denoted $W_1 \amalg_N W_2$, is its colimit, with structure maps $j_i\colon W_i\to W_1\amalg_N W_2$ satisfying $j_1f_1=j_2f_2$.
    \item Cospans $M\to W_1\leftarrow N$ and $N\to W_2\leftarrow P$ compose, whenever the pushout of the middle span exists, to $M\to W_1\amalg_N W_2\leftarrow P$.
\end{enumerate}
For a category $\mathcal{A}$ with pushouts, $\mathbf{Cospan}(\mathcal{A})$ has the objects of $\mathcal{A}$ and isomorphism classes of cospans, composed as in (3) \cite{Grandis2007, BaezCourser2020}.
\end{definition}

\begin{remark}[Terminology: Bordisms and Cobordisms]\label{rem:bordism-cobordism-terminology}
In this paper a \emph{cospan bordism} is a cospan \(M\to W\leftarrow N\) with a collar parametrization of \(\partial W\), composed by pushout; a \emph{span cobordism} is a span \(\partial X\leftarrow\Sigma\to\partial Y\) with closed apex, composed by pullback. This follows the cospan/span terminology of the cited sources and is not the usual manifold-theoretic convention, where a bordism is a manifold with boundary and a cobordism is the equivalence relation. The two unrestricted calculi are formally opposite (Remark \ref{rem:opp-duality}), which explains the parallel names; the restricted collar-parametrized $\Bord(\Cat)$ and closed-apex $\Cob(\Cat)$ are not identified.
\end{remark}

\subsection{Cospan Bordisms and the Mayer--Vietoris Axioms}
We retain the term Mayer--Vietoris for the collar gluing axioms below; they are not the classical Mayer--Vietoris sequence.

Let $(\Cat, \oplus, 0, \partial, \alpha, \imath)$ be a collarable boundary category (Definition \ref{def:collarable}). By Remark \ref{rem:collarable-injections}, every pair of objects $X, Y \in \Cat$ determines a canonical \emph{cospan of boundaries}:
\[
\begin{tikzcd}
    & {\partial X \oplus \partial Y} \\
    {\partial X} && {\partial Y}
    \arrow["{\eta_{\partial X}}", from=2-1, to=1-2]
    \arrow["{\eta_{\partial Y}}"', from=2-3, to=1-2]
\end{tikzcd}
\]

\begin{definition}[Relative Gluing Presentation]\label{def:relative-gluing-presentation}
A \emph{relative gluing presentation} of a collarable boundary category $(\Cat, \oplus, 0, \partial, \alpha, \imath)$ is a tuple $(\Cat, \widetilde{\Cat}, U, \mathcal{B}_{\partial}, \mathcal{W}_{\mathrm{col}})$ consisting of:
\begin{enumerate}[label=(\roman*)]
    \item a faithful monoidal \emph{underlying total-object functor} $U: \Cat \to \widetilde{\Cat}$ into an \emph{ambient gluing category} $\widetilde{\Cat}$ as in Remark \ref{rem:ambient-pair} (taken to be $\id_{\Cat}: \Cat \to \Cat$ when unspecified);
    \item a full symmetric monoidal subcategory $\img(\partial) \subseteq \mathcal{B}_{\partial} \subseteq \kerzero$ of \emph{active (or codimension-1) boundary objects} (taken to be $\mathcal{B}_{\partial} = \kerzero$ when unspecified);
    \item a wide symmetric monoidal \emph{subgroupoid} $\mathcal{W}_{\mathrm{col}} \subseteq \Cat^{\simeq}$ of \emph{boundary-preserving collar equivalences}---that is, a wide symmetric monoidal subcategory of the groupoid core; the choice of subgroupoid is the additional data---satisfying $\partial(\mathcal{W}_{\mathrm{col}}) \subseteq (\kerzero)^{\simeq}$ (automatic because \(\partial(\mathcal{W}_{\mathrm{col}})\subseteq\img(\partial)\subseteq\kerzero\)). We also require that \(\mathcal{W}_{\mathrm{col}}\) contain the monoidal coherence isomorphisms (including unitors and symmetry), the canonical distributivity and associativity isomorphisms of Axioms \ref{ax:mv-pushout}(iii)--(iv), and every isomorphism between closed objects; the last requirement implies \(\partial(\mathcal{W}_{\mathrm{col}})\subseteq\mathcal{W}_{\mathrm{col}}\). It is taken to be $\mathcal{W}_{\mathrm{col}} = \Cat^{\simeq}$ when unspecified, or boundary-preserving PL homeomorphisms in $\Simp^{\partial}$, see Example \ref{ex:simplicial}. Thus every morphism of $\mathcal{W}_{\mathrm{col}}$ is invertible and its inverse lies in $\mathcal{W}_{\mathrm{col}}$, so $\mathcal{W}_{\mathrm{col}}$ is a groupoid. The chain-pair example below does not require this homotopical variant.
\end{enumerate}
\end{definition}

\begin{remark}[Homotopical Variant for Non-Invertible Collar Contractions]\label{rem:homotopical-variant}
Some examples carry natural \emph{non-invertible} collar contractions: in $\mathbf{Set}_{\partial}$ a collar contraction $(X,A)\to(X',A')$ need not be an isomorphism, and in geometric categories a collar rescaling can shrink a collar without being invertible. The strict construction of $\Bord(\Cat)$ used below requires $\mathcal{W}_{\mathrm{col}}\subseteq\Cat^{\simeq}$. For a non-invertible class $\mathcal{W}_{\mathrm{col}}$, one replaces the equivalence relation of Definition \ref{def:bordism}(2) by the localization $\Cat[\mathcal{W}_{\mathrm{col}}^{-1}]$ and requires that $\mathcal{W}_{\mathrm{col}}$ be a \emph{right multiplicative system} (a calculus of right fractions) stable under the relative collar pushouts of Axioms \ref{ax:mv-pushout}--\ref{ax:mv-cylinder}. Under that hypothesis the localized bordism category is well-defined and the proofs below apply to its homotopy category; without it, composition on equivalence classes need not be well-defined. The geometric examples used in this paper satisfy the strict hypothesis $\mathcal{W}_{\mathrm{col}}\subseteq\Cat^{\simeq}$. The chain-complex example uses only the boundary structure and componentwise pushouts, and does not invoke $\Bord(\mathbf{ChPair}(\Aat))$, so the strict hypothesis is not needed there; the homotopical variant is recorded for completeness and for the non-invertible contractions of $\mathbf{Set}_{\partial}$.
\end{remark}

\begin{definition}[Cospan Bordisms and Collar Parametrizations]\label{def:bordism}
Let $(\Cat, \oplus, 0, \partial, \alpha, \imath)$ be a collarable boundary category equipped with a relative gluing presentation $(\Cat, \widetilde{\Cat}, U, \mathcal{B}_{\partial}, \mathcal{W}_{\mathrm{col}})$.
\begin{enumerate}[label=(\arabic*)]
    \item Given two closed (boundaryless) objects $M, N \in \mathcal{B}_{\partial} \subseteq \kerzero$, a \emph{cospan bordism} $(W, \rho)$ from $M$ to $N$ consists of an object $W \in \Cat$ together with an isomorphism $\rho: M \oplus N \to \partial W$ (the \emph{collar parametrization}) fitting into the diagram below. In the oriented case the source is $M^*\oplus N$, with the orientation-reversing identification $\varepsilon_M:M\to M^*$ of Remark \ref{rem:orientation-involution}; the unoriented formula is the specialization $(-)^*=\id$.
    \[
    \begin{tikzcd}
        & W \\
        & {\partial W} \\
        & {M \oplus N} \\
        M && N
        \arrow["{\eta_M}", from=4-1, to=3-2]
        \arrow["{\eta_N}"', from=4-3, to=3-2]
        \arrow["{\rho}", "\sim"', from=3-2, to=2-2]
        \arrow["{\imath_W}", from=2-2, to=1-2]
    \end{tikzcd}
    \]
    The diagram is drawn in the unoriented case; in the oriented case replace \(M\oplus N\) by \(M^*\oplus N\) and \(\eta_M\) by \(\eta_{M^*}\circ\varepsilon_M\).
    We write $\rho_M = \rho \circ \eta_{M^*} \circ \varepsilon_M: M \to \partial W$ in the oriented case (and $\rho_M=\rho\circ\eta_M$ in the unoriented case, where \(M^*=M\) and \(\varepsilon_M=\id_M\)) and $\rho_N = \rho \circ \eta_N: N \to \partial W$ for the induced boundary leg morphisms, $\ell_W = \imath_W \circ \rho_M: M \to W$ and $r_W = \imath_W \circ \rho_N: N \to W$ for the resulting cospan $M \xrightarrow{\ell_W} W \xleftarrow{r_W} N$, which lies in $\Cat$ in the unoriented case and in the ambient category $\widetilde{\Cat}$ in the oriented case (the leg $\ell_W$ may involve the orientation-reversing identification $\varepsilon_M$, which need not be a morphism of $\Cat$), and $\rho^{\mathrm{op}} \coloneqq \rho \circ \tau_{N,M}: N \oplus M \xrightarrow{\sim} \partial W$ in the unoriented case (respectively $\rho^{\mathrm{op}} \coloneqq \rho \circ \tau_{N,M^*}: N \oplus M^* \xrightarrow{\sim} \partial W$ in the oriented case), where $\tau$ is the symmetry isomorphism, for the opposite collar parametrization reversing incoming and outgoing boundary legs. (The opposite bordism $N\to M$ uses the orientation-reversed apex $W^*$ and source $N^*\oplus M$.)
    \item Two cospan bordisms $(W, \rho)$ and $(W', \rho')$ from $M$ to $N$ are \emph{equivalent} if there is a collar equivalence $h \in \mathcal{W}_{\mathrm{col}}$ with $h: W \xrightarrow{\sim} W'$ making the following diagram commute:
    \[
    \begin{tikzcd}
        M \oplus N \arrow[r, "\rho", "\sim"'] \arrow[dr, "\rho'"', "\sim"] & \partial W \arrow[d, "\partial h", "\sim"'] \arrow[r, "\imath_W"] & W \arrow[d, "h", "\sim"'] \\
        & \partial W' \arrow[r, "\imath_{W'}"'] & W'
    \end{tikzcd}
    \]
    The diagram is drawn in the unoriented case; in the oriented case replace \(M\oplus N\) by \(M^*\oplus N\) and interpret the diagram in the ambient category when \(\varepsilon_M\) occurs.
    Since $\mathcal{W}_{\mathrm{col}}$ is a groupoid by Definition \ref{def:relative-gluing-presentation}(iii), this is an equivalence relation. In the homotopical variant of Remark \ref{rem:homotopical-variant}, one replaces this by the zigzag relation generated by $\mathcal{W}_{\mathrm{col}}$. We denote the equivalence class of $(W, \rho)$ by $[W, \rho]: M \to N$.
\end{enumerate}
\end{definition}

\begin{remark}[Orientation Reversal and the Ambient Category]\label{rem:orientation-involution}
In an oriented boundary category (Definition \ref{def:oriented-boundary}), the components \(\varepsilon_X:U(X)\to U(X^*)\) are isomorphisms in the ambient category \(\widetilde{\Cat}\) and need not be morphisms of \(\Cat\). In the geometric examples they are the identity maps with the orientation reversed. A bordism \((W,\rho):M\to N\) has boundary parametrization \(\rho:M^*\oplus N\xrightarrow{\sim}\partial W\). When composing \((W_1,\rho_1):M\to N\) and \((W_2,\rho_2):N\to P\), the outgoing collar leg of \(W_1\) is a copy of \(N\), while the incoming collar leg of \(W_2\) is a copy of \(N^*\); the gluing therefore uses the orientation-reversing identification \(\varepsilon_N:N\xrightarrow{\sim}N^*\). The map \(\varepsilon_N\) is an isomorphism in \(\widetilde{\Cat}\); it reverses the boundary orientation and need not be a morphism of the oriented category \(\Cat\). In the unoriented case \((-)^*=\id_{\Cat}\), \(\varepsilon=\id\), and \(\beta=\id\). When orientation is implicit we write \(\rho:M\oplus N\to\partial W\), with the incoming copy understood to be the source of \(\varepsilon_N\). The axioms below are stated in the oriented form; the unoriented form is obtained by setting \(N^*=N\) and \(\varepsilon_N=\id_N\).
\end{remark}

\begin{axiom}[Relative Collar Pushouts]\label{ax:mv-pushout}
A collarable boundary category $(\Cat, \oplus, 0, \partial, \alpha, \imath)$ equipped with a relative gluing presentation $(\Cat, \widetilde{\Cat}, U, \mathcal{B}_{\partial}, \mathcal{W}_{\mathrm{col}})$ satisfies the \emph{relative collar pushout axiom} if the following hold.
\begin{enumerate}[label=(\roman*)]
    \item (\emph{Existence}) For every collar leg morphism of the form $\imath_W \circ \rho_N:N\to W$, where $N\in\mathcal{B}_{\partial}$ and $\rho:A\oplus N\xrightarrow{\sim}\partial W$ is an isomorphism in $\Cat$, and every second collar leg of the same form $\imath_{W'}\circ\rho'_N:N\to W'$ with $\rho':A'\oplus N\xrightarrow{\sim}\partial W'$, the relative boundary-excised pushout
    \[
    W\amalg_N^{\mathrm{rel}}W'\in\Cat
    \]
    exists. In the oriented case the same assertion holds for a collar leg $N\to W$ and a second oriented collar leg $N^*\to W'$ (with $\rho':N^*\oplus A'\xrightarrow{\sim}\partial W'$, equivalently \(A'\oplus N^*\) after applying the symmetry of \(\oplus\)), the orientation-reversing identification $\varepsilon_N:N\to N^*$ being part of the gluing data. The underlying object satisfies
    \[
    U(W\amalg_N^{\mathrm{rel}}W')\simeq U(W)\amalg_{U(N)}U(W')
    \]
    in $\widetilde{\Cat}$, up to an isomorphism in $\widetilde{\Cat}$ that is the image under $U$ of an isomorphism in $\mathcal{W}_{\mathrm{col}}$. In particular, the relative pushout is not required to be a pushout in \(\Cat\); only its underlying total object is required to be a pushout in the ambient category \(\widetilde{\Cat}\), and the boundary is additionally required to be identified with the unglued summands.
    \item (\emph{Functoriality}) The construction is functorial with respect to collar equivalences $(h,h')\in\mathcal{W}_{\mathrm{col}}^2$: the induced map $h\amalg_N h'$ lies in $\mathcal{W}_{\mathrm{col}}$ and is compatible with the boundary identifications. In the homotopical variant of Remark \ref{rem:homotopical-variant}, the same statement holds for the localized morphisms.
    \item (\emph{Monoidal distributivity}) There are coherent isomorphisms
    \[
    (W_1\oplus W'_1)\amalg_{N\oplus N'}^{\mathrm{rel}}(W_2\oplus W'_2)
    \simeq
    (W_1\amalg_N^{\mathrm{rel}}W_2)\oplus(W'_1\amalg_{N'}^{\mathrm{rel}}W'_2).
    \]
    \item (\emph{Associativity}) There are canonical associativity equivalences
    \[
    (W_1\amalg_N^{\mathrm{rel}}W_2)\amalg_P^{\mathrm{rel}}W_3
    \simeq
    W_1\amalg_N^{\mathrm{rel}}(W_2\amalg_P^{\mathrm{rel}}W_3)
    \]
    in $\Cat$, lifting the pushout associators in $\widetilde{\Cat}$.
\end{enumerate}
\end{axiom}

\begin{axiom}[Interior Cancellation of Glued Boundaries]\label{ax:mv-cancellation}
Let $W_1,W_2\in\Cat$ be objects equipped with boundary isomorphisms
\[
\rho_1:A_1\oplus N\xrightarrow{\ \sim\ }\partial W_1,
\qquad
\rho_2:N^*\oplus A_2\xrightarrow{\ \sim\ }\partial W_2,
\]
where $A_1,A_2,N\in\mathcal{B}_{\partial}$; in the unoriented case $N^*=N$ and $\varepsilon_N=\id_N$. Let $W_1\amalg_N^{\mathrm{rel}}W_2\in\Cat$ be the relative pushout of the span
\[
W_1\xleftarrow{\ \imath_{W_1}\circ\rho_{1,N}\ }N\xrightarrow{\ \imath_{W_2}\circ\rho_{2,N^*}\circ\varepsilon_N\ }W_2,
\]
which is a span in $\Cat$ in the unoriented case and in the ambient category $\widetilde{\Cat}$ in the oriented case (the identification $\varepsilon_N$ is part of the gluing data); its underlying ambient pushout is computed in $\widetilde{\Cat}$, with ambient cocone morphisms $j_i:W_i\to W_1\amalg_N W_2$ as in Remark \ref{rem:ambient-pair}. Then there exists a canonical isomorphism
\[
\gamma_{W_1,N,W_2}:A_1\oplus A_2\xrightarrow{\ \sim\ }\partial(W_1\amalg_N W_2)
\]
in $\Cat$ such that, on the unglued boundary summands $A_1$ and $A_2$, the composite $\imath_{W_1\amalg_N W_2}\circ\gamma_{W_1,N,W_2}$ agrees in $\widetilde{\Cat}$ with the pair
\[
\big(j_1\circ\imath_{W_1}\circ\rho_{1,A_1},\ j_2\circ\imath_{W_2}\circ\rho_{2,A_2}\big).
\]
When $\oplus=\amalg$ is cocartesian, the following diagram commutes in $\widetilde{\Cat}$:
\[
\begin{tikzcd}[column sep=large]
    A_1\oplus A_2 \arrow[r, "\gamma_{W_1,N,W_2}", "\sim"'] \arrow[d, "\rho_{1,A_1}\oplus\rho_{2,A_2}"'] & \partial(W_1\amalg_N W_2) \arrow[dd, "\imath_{W_1\amalg_N W_2}"] \\
    \partial W_1\oplus\partial W_2 \arrow[d, "\imath_{W_1}\oplus\imath_{W_2}"'] \\
    W_1\oplus W_2 \arrow[r, "{(j_1,j_2)}"'] & W_1\amalg_N W_2 .
\end{tikzcd}
\]
The isomorphisms $\gamma$ satisfy the associativity coherence (Mac Lane pentagon) with respect to iterated relative pushouts
\[
(W_1\amalg_N W_2)\amalg_P W_3\simeq W_1\amalg_N(W_2\amalg_P W_3),
\]
so that composition in $\Bord(\Cat)$ is strictly associative on equivalence classes of bordisms. In the oriented case the identification $\varepsilon_N$ is part of the gluing data and is natural in $N$, compatible with the symmetry $\tau$ and with the involution $(-)^*$.
\end{axiom}

\begin{axiom}[Coherent Cylinder Units]\label{ax:mv-cylinder}
For every active closed boundary object $M\in\mathcal{B}_{\partial}$ there exists a \emph{cylinder bordism}
\[
(\Cyl(M),\rho^M_{\Cyl}):M\to M,
\qquad
\rho^M_{\Cyl}:M\oplus M\xrightarrow{\ \sim\ }\partial\Cyl(M)
\]
(or $\rho^M_{\Cyl}:M^*\oplus M\xrightarrow{\sim}\partial\Cyl(M)$ in the oriented case) that acts as a left and right identity under pushout gluing: for every bordism $(W,\rho):M\to N$ there are canonical equivalence isomorphisms
\[
\Cyl(M)\amalg_M W\simeq W\simeq W\amalg_N\Cyl(N)
\]
in $\Cat$, with $\Cyl(M\oplus N)\simeq\Cyl(M)\oplus\Cyl(N)$ and $\Cyl(0)\simeq0$. In the oriented case the involution acts on both the apex and the boundary feet, with coherent collar equivalences
\[
\big(\Cyl(M)^*,(\rho^M_{\Cyl})^*\big)\simeq\big(\Cyl(M^*),\rho^{M^*}_{\Cyl}\big),
\]
and reversing the two legs of $(\Cyl(M),\rho^M_{\Cyl})$ gives the identity bordism on $M^*$ (equivalently, on $M$ after applying the symmetry of $\oplus$). Bent-cylinder snake relations are not consequences of these unit identities and are assumed separately in Definition \ref{def:dualizable} and unpacked in Proposition \ref{prop:internal-bord-rigidity}.
\end{axiom}

\begin{definition}[Exact Cobordism Category with Boundaries]\label{def:exact-cobordism}
A collarable boundary category satisfying Axioms \ref{ax:mv-pushout}--\ref{ax:mv-cylinder} is called an \emph{exact cobordism category with boundaries}.
\end{definition}

\begin{definition}[Oriented Exact Cobordism Category]\label{def:oriented-exact}
An exact cobordism category with boundaries is \emph{oriented} if it is equipped with a monoidal orientation in the sense of Definition \ref{def:oriented-monoidal-boundary} for which:
\begin{enumerate}[label=(\roman*)]
    \item the relative collar pushout axiom holds in the oriented form stated in Axiom \ref{ax:mv-pushout}(i), with the orientation-reversing identification \(\varepsilon_N:N\to N^*\) as part of the gluing data;
    \item the interior cancellation axiom holds in the oriented form stated in Axiom \ref{ax:mv-cancellation}, with \(\varepsilon_N\) natural and compatible with \(\partial\);
    \item the cylinder axiom holds in the oriented form stated in Axiom \ref{ax:mv-cylinder}, compatible with \((-)^*\);
    \item \((-)^*\) preserves the collar subgroupoid \(\mathcal W_{\mathrm{col}}\) and the relative collar pushouts: \((W_1\amalg_N W_2)^*\cong W_1^*\amalg_{N^*}W_2^*\) up to a collar equivalence in \(\mathcal W_{\mathrm{col}}\).
\end{enumerate}
\end{definition}

\begin{proposition}[Closed Gluing Along Full Boundaries]\label{prop:closed-gluing}
Let $(\Cat, \oplus, 0, \partial, \alpha, \imath)$ be an exact cobordism category with boundaries. If $W_1, W_2 \in \Cat$ have boundary identifications $\rho_1: N \xrightarrow{\sim} \partial W_1$ and $\rho_2: N^* \xrightarrow{\sim} \partial W_2$ with $N \in \mathcal{B}_{\partial} \subseteq \kerzero$ (in the unoriented case $N^*=N$), then their relative pushout $W_1 \amalg_N W_2$ along $N$, with $N$ identified with $N^*$ via $\varepsilon_N$ in the oriented case, is a boundaryless (closed) object:
\[
W_1 \amalg_N W_2 \in \kerzero.
\]
\end{proposition}

\begin{proof}
Apply Axiom \ref{ax:mv-cancellation} with $A_1 = 0$ and $A_2 = 0$. Then $\gamma_{W_1, N, W_2}$ fits into the commutative triangle of isomorphisms
\[
\begin{tikzcd}
    0 \arrow[r, "\sim"] \arrow[dr, dashed, "\sim"'] & 0 \oplus 0 \arrow[d, "\gamma_{W_1, N, W_2}", "\sim"'] \\
    & \partial(W_1 \amalg_N W_2)
\end{tikzcd}
\]
proving that $W_1 \amalg_N W_2 \in \kerzero$.
\end{proof}

\subsection{The Cospan Bordism Category and Internal Structures}

\begin{proposition}[The Cospan Bordism Category $\Bord(\Cat)$]\label{prop:bord-cat}
Let $(\Cat, \oplus, 0, \partial, \alpha, \imath)$ be an exact cobordism category with boundaries (with active boundary subcategory $\img(\partial) \subseteq \mathcal{B}_{\partial} \subseteq \kerzero$). There is a well-defined symmetric monoidal category $(\Bord(\Cat), \oplus, 0)$ defined by:
\begin{itemize}
    \item \textbf{Objects:} Active boundaryless objects $M \in \mathcal{B}_{\partial}$ (equal to $\kerzero$ when $\mathcal{B}_{\partial} = \kerzero$; note that every top-dimensional closed object $W \in \kerzero$ still defines a closed endomorphism bordism $[W, \rho_0]: 0 \to 0$ over $0 \in \mathcal{B}_{\partial}$).
    \item \textbf{Morphisms:} Equivalence classes of cospan bordisms $[W, \rho]: M \to N$.
    \item \textbf{Composition:} Given $[W_1, \rho_1]: M \to N$ and $[W_2, \rho_2]: N \to P$, their composite is the pushout cospan bordism $[W_1 \amalg_N W_2, \gamma_{W_1, N, W_2}]: M \to P$ (in the oriented case the incoming copy of $N$ in $W_2$ is identified with $N^*$ via $\varepsilon_N$, as in Remark \ref{rem:orientation-involution}; this identification is part of the gluing data and need not be a morphism of $\Cat$).
    \item \textbf{Identity Morphisms:} For each $M \in \mathcal{B}_{\partial}$, $\id_M = [\Cyl(M), \rho^M_{\Cyl}]: M \to M$.
    \item \textbf{Symmetric Monoidal Structure:} Direct sum $M_1 \oplus M_2$ on objects and $(W_1 \oplus W_2, \mu_{W_1,W_2}^{-1}\circ(\rho_1\oplus\rho_2)\circ\sigma_{M_1,N_1,M_2,N_2})$ on bordisms, where $\sigma:(M_1\oplus M_2)\oplus(N_1\oplus N_2)\xrightarrow{\sim}(M_1\oplus N_1)\oplus(M_2\oplus N_2)$ is the canonical symmetry-associator in the unoriented case; in the oriented case \(\sigma:(M_1^*\oplus M_2^*)\oplus(N_1\oplus N_2)\xrightarrow{\sim}(M_1^*\oplus N_1)\oplus(M_2^*\oplus N_2)\).
\end{itemize}
In the oriented case the cospan legs are morphisms of the ambient category $\widetilde{\Cat}$, not necessarily of $\Cat$; in the unoriented case they lie in $\Cat$. The category $\Bord(\Cat)$ is defined using these ambient cospans together with the collar data.
\end{proposition}

\begin{proof}
Suppose $(W_1, \rho_1)$ and $(W'_1, \rho'_1)$ are connected by a collar equivalence $h_1: W_1 \xrightarrow{\sim} W'_1$ in $\mathcal{W}_{\mathrm{col}}$ and $(W_2, \rho_2)$ and $(W'_2, \rho'_2)$ are connected by $h_2: W_2 \xrightarrow{\sim} W'_2$ in $\mathcal{W}_{\mathrm{col}}$. Since $\mathcal{W}_{\mathrm{col}}\subseteq\Cat^{\simeq}$, both $h_1$ and $h_2$ are isomorphisms. By the universal property of pushouts on underlying objects in $\widetilde{\Cat}$ (Definition \ref{def:cospan-pushout}(2)) and the functoriality of relative boundary-excised pushouts with respect to $\mathcal{W}_{\mathrm{col}}$ in Axioms \ref{ax:mv-pushout} and \ref{ax:mv-cancellation}, $h_1$ and $h_2$ induce an isomorphism $h_1 \amalg_N h_2: W_1 \amalg_N W_2 \xrightarrow{\sim} W'_1 \amalg_N W'_2$ in $\mathcal{W}_{\mathrm{col}}$ compatible with $\gamma$. Hence composition is well-defined on equivalence classes. (In the homotopical variant of Remark \ref{rem:homotopical-variant}, the same argument applies after localizing at the right multiplicative system $\mathcal{W}_{\mathrm{col}}$.)

For three composable bordisms $W_1: M \to N$, $W_2: N \to P$, and $W_3: P \to Q$, the underlying objects of $(W_1 \amalg_N W_2) \amalg_P W_3$ and $W_1 \amalg_N (W_2 \amalg_P W_3)$ are colimits of the same diagram $U(W_1) \leftarrow U(N) \rightarrow U(W_2) \leftarrow U(P) \rightarrow U(W_3)$ in $\widetilde{\Cat}$, and the coherent associativity of relative boundary excision in Axiom \ref{ax:mv-pushout}(iv) lifts this canonical isomorphism to $\Cat$, establishing associativity. Unitality holds by Axiom \ref{ax:mv-cylinder}. The symmetric monoidal coherence follows from the coherence of $\oplus$ together with the monoidal distributivity and associativity data in Axiom \ref{ax:mv-pushout}(iii)--(iv); the coherence diagrams are the images under $U$ of the corresponding diagrams for $\oplus$, so they commute by Mac Lane's coherence theorem for symmetric monoidal categories. The only non-formal point is the compatibility of the boundary identifications $\gamma$ with the associator, which follows from the associativity coherence in Axiom \ref{ax:mv-cancellation}; we omit the remaining routine diagram chase.
\end{proof}

\begin{proposition}[Orientation Duality on the Cospan Bordism Category]\label{prop:orientation-bord}
Let \(\Cat\) be an oriented exact cobordism category with boundaries in the sense of Definition \ref{def:oriented-exact}. Then the assignment
\[
M\longmapsto M^*,
\qquad
[W,\rho]\longmapsto[W^*,\rho^*]
\]
defines a symmetric monoidal functor
\[
(-)^\vee:\Bord(\Cat)\longrightarrow\Bord(\Cat)^{\mathrm{op}}
\]
such that \((-)^{\vee\vee}\cong\id_{\Bord(\Cat)}\). It sends a bordism \(M\to N\) to a bordism \(N\to M\). If \(\Cat\) is dualizable, this is the compact-closed duality on \(\Bord(\Cat)\).
\end{proposition}

\begin{proof}
Let \((W,\rho):M\to N\) be a cospan bordism, with \(\rho:M^*\oplus N\xrightarrow{\sim}\partial W\). Applying \((-)^*\) and the boundary isomorphism \(\beta_W:\partial(W^*)\to(\partial W)^*\) gives an isomorphism
\[
\rho^*:N^*\oplus M\xrightarrow{\ \sim\ }\partial(W^*),
\]
so \((W^*,\rho^*)\) is a cospan bordism \(N\to M\). The assignment is well-defined on collar equivalence classes because \((-)^*\) sends collar equivalences to collar equivalences. If \((W_1,\rho_1):M\to N\) and \((W_2,\rho_2):N\to P\) are composable, then the reversed composite is the gluing of \(W_2^*\) and \(W_1^*\) along \(N^*\); the oriented form of Axiom \ref{ax:mv-pushout} identifies this with \((W_1\amalg_N W_2)^*\) up to a collar equivalence, and the identifications \(\varepsilon_N\) supply the compatibility of the parametrizations. Hence the assignment is functorial. The double dual is the identity up to \(\iota\). Monoidality follows from the monoidal orientation isomorphisms \(\kappa\). The last assertion is Proposition \ref{prop:internal-bord-rigidity}.
\end{proof}

\begin{remark}[Structured Cospans and TQFTs]\label{rem:structured-tqft-comparison}
When \(\oplus\) is cocartesian and the ambient functor \(U\) is the identity, the relative boundary-excised pushout of Remark \ref{rem:ambient-pair} is the collar-parametrized restriction of the structured-cospan construction of \cite{BaezCourser2020}; the comparison is at the level of the cospan calculus and does not require the exactness axioms. The TQFT comparison is through the compact-closed structure of Proposition \ref{prop:internal-bord-rigidity}: a functorial field theory on \(\Bord(\Cat)\) is a symmetric monoidal functor out of a compact-closed category. Neither comparison is used in the exactness computations of Section \ref{sec:examples}.
\end{remark}

The following definition isolates the additional data that the Mayer--Vietoris axioms must supply for the standard arguments to go through. Proposition \ref{prop:internal-bord-rigidity} is a formal verification lemma; the geometric verification is done example by example below.

\begin{definition}[Bent-Cylinder and Frobenius Generator Data]\label{def:bent-cylinder-data}
Let $(\Cat, \oplus, 0, \partial, \alpha, \imath)$ be an exact cobordism category with boundaries. Let \((-)^*:\Cat\to\Cat\) be the orientation involution of a monoidal orientation on \(\Cat\) in the sense of Definition \ref{def:oriented-monoidal-boundary}, restricted to $\mathcal{B}_{\partial}$. In the unoriented case, take \((-)^*=\id_{\Cat}\).
\begin{enumerate}[label=(\roman*)]
    \item A \emph{bent-cylinder dualization} on $\mathcal{B}_{\partial}$ consists, for each $M \in \mathcal{B}_{\partial}$, of evaluation and coevaluation bordisms
    \[
    \mathrm{ev}_M = [\Cyl(M),\rho_{\mathrm{cap}}]: M^* \oplus M \to 0,
    \qquad
    \mathrm{coev}_M = [\Cyl(M),\rho_{\mathrm{cup}}]: 0 \to M \oplus M^*,
    \]
    obtained by bending the two collar legs of the cylinder. Recall from Definition \ref{def:bordism} that a bordism \(A\to B\) carries a parametrization \(A^*\oplus B\cong\partial W\). Thus \(\mathrm{ev}_M\) is a bordism \(M^*\oplus M\to0\) whose parametrization is \((M^*\oplus M)^*\oplus0\cong M\oplus M^*\cong M^*\oplus M\), the last isomorphism being the symmetry \(\tau_{M,M^*}\); symmetrically, \(\mathrm{coev}_M\) is a bordism \(0\to M\oplus M^*\) with parametrization \(0^*\oplus(M\oplus M^*)\cong M\oplus M^*\). In the unoriented case \(M^*=M\) and the symmetry is the identity. The displayed source and target are understood up to these canonical symmetries. These data satisfy the two snake equations
    \[
    (\id_M\oplus\mathrm{ev}_M)\circ(\mathrm{coev}_M\oplus\id_M)=\id_M,
    \qquad
    (\mathrm{ev}_M\oplus\id_{M^*})\circ(\id_{M^*}\oplus\mathrm{coev}_M)=\id_{M^*}.
    \]
    and are required to be compatible with \emph{all} bordisms of $\Bord(\Cat)$ in the standard dinatural sense: for every bordism $W:M\to N$, with dual bordism $W^\vee:N^*\to M^*$ obtained by reversing the orientation and exchanging the two boundary legs, the diagrams
    \[
    \mathrm{ev}_N\circ(\mathrm{id}_{N^*}\oplus W)
    =
    \mathrm{ev}_M\circ(W^\vee\oplus\mathrm{id}_M),
    \]
    \[
    (\mathrm{id}_N\oplus W^\vee)\circ\mathrm{coev}_N
    =
    (W\oplus\mathrm{id}_{M^*})\circ\mathrm{coev}_M
    \]
    commute in $\Bord(\Cat)$. These are the well-typed evaluation and coevaluation dinaturality equations; they are not the naive equations obtained by inserting $W$ twice. The data are also compatible with the involution $(-)^*$ and with $\oplus$: $\mathrm{ev}_{M\oplus N}$ and $\mathrm{coev}_{M\oplus N}$ are the monoidal products of the evaluations and coevaluations of $M$ and $N$, composed with the canonical symmetries.
    \item A \emph{Frobenius generator datum} (not necessarily special) on $S \in \mathcal{B}_{\partial}$ with $S^*=S$ consists of a merger object $P_S$ and a cap object $D_S$ defining $m_S=[P_S,\rho_P]:S\oplus S\to S$, $\Delta_S=[P_S,\rho_P^{\mathrm{op}}]:S\to S\oplus S$, $\epsilon_S=[D_S,\rho_D]:S\to0$, and $\eta_S=[D_S,\rho_D^{\mathrm{op}}]:0\to S$, with the evident boundary parametrizations (for instance, $m_S$ is represented by a collar identification $(S\oplus S)^*\oplus S\cong S^*\oplus S^*\oplus S\to\partial P_S$, and the other three are obtained by reversing the legs; in the oriented case the leg reversal may use the orientation-reversed objects \(P_S^*,D_S^*\), and the displayed notation is literal when \(P_S\cong P_S^*\) and \(D_S\cong D_S^*\), as in the unoriented case), together with the associativity, Frobenius, commutativity, and two-sided unit relations
    \[
    \begin{gathered}
    m_S\circ(m_S\oplus\id_S)=m_S\circ(\id_S\oplus m_S),\\
    (m_S\oplus\id_S)\circ(\id_S\oplus\Delta_S)=\Delta_S\circ m_S=(\id_S\oplus m_S)\circ(\Delta_S\oplus\id_S),\\
    m_S\circ\tau_{S,S}=m_S,\\
    m_S\circ(\eta_S\oplus\id_S)=\id_S=m_S\circ(\id_S\oplus\eta_S),
    \end{gathered}
    \]
    together with the opposite co-associativity and co-unit relations obtained by reversing collar legs. In pushout terms, the unit laws are the collar equivalences $P_S\amalg_S(D_S\oplus\Cyl(S))\simeq\Cyl(S)\simeq P_S\amalg_S(\Cyl(S)\oplus D_S)$.
\end{enumerate}
\end{definition}

\begin{definition}[Dualizable Exact Cobordism Category]\label{def:dualizable}
An exact cobordism category $(\Cat, \oplus, 0, \partial, \alpha, \imath)$ equipped with a bent-cylinder dualization on $\mathcal{B}_{\partial}$ in the sense of Definition \ref{def:bent-cylinder-data}(i) is called \emph{dualizable}. A dualizable exact cobordism category is therefore a tuple
\[
(\Cat, \oplus, 0, \partial, \alpha, \imath, (-)^*, \mathrm{ev}, \mathrm{coev})
\]
satisfying the snake equations of Definition \ref{def:bent-cylinder-data}(i).
\end{definition}

\begin{proposition}[Formal Unpacking of Compact Closedness]\label{prop:internal-bord-rigidity}
This is a formal unpacking of the definition, not a criterion for compact closedness from weaker data: the snake equations and dinaturality are part of the hypothesis, so the proposition isolates exactly what must be checked in an example rather than deriving compact closedness from the cylinder unit laws alone. Let $(\Cat, \oplus, 0, \partial, \alpha, \imath, (-)^*, \mathrm{ev}, \mathrm{coev})$ be a dualizable exact cobordism category in the sense of Definition \ref{def:dualizable}.
\begin{enumerate}[label=(\roman*)]
    \item (\emph{Cylinder Bending and Compact Closedness}) The category $(\Bord(\Cat),\oplus,0)$ is compact closed, with $M^{\vee}=M^*$ for every $M \in \mathcal{B}_{\partial}$. The evaluation and coevaluation are the given $\mathrm{ev}_M$ and $\mathrm{coev}_M$; the snake equations are part of Definition \ref{def:dualizable}, and dinaturality with respect to all bordisms is part of Definition \ref{def:bent-cylinder-data}(i).
    \item (\emph{Internal Commutative Frobenius Monoid Generators}) Suppose $S \in \mathcal{B}_{\partial}$ with $S^*=S$ carries a Frobenius generator datum in the sense of Definition \ref{def:bent-cylinder-data}(ii). Then $(S,m_S,\eta_S,\Delta_S,\epsilon_S)$ is an internal commutative Frobenius monoid in $(\Bord(\Cat),\oplus,0)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) The evaluation and coevaluation have the correct types by Definition \ref{def:bent-cylinder-data}(i). The snake equations are exactly the two zigzag identities required for compact closedness. The dinaturality equations of Definition \ref{def:bent-cylinder-data}(i) are the compatibility with all bordisms. Compatibility with $\oplus$ gives the monoidal compact-closed structure. Thus the axioms of a compact closed category are satisfied.

(ii) The Frobenius generator datum includes, explicitly, the associativity, Frobenius, commutativity, and two-sided unit relations, and, by leg reversal, the co-associativity and two-sided co-unit relations. These are precisely the relations of a commutative Frobenius monoid in a symmetric monoidal category.
\end{proof}

\begin{proposition}[The Geometric Examples Are Dualizable: A Consistency Check]\label{prop:geometric-dualizable}
The exact cobordism categories $\Man^d_{\mathrm{cpt}}$, $\Man^d_{\mathrm{cpt},\mathrm{SO}}$, and $\Simp^\partial$ (Examples \ref{ex:smooth-manifolds} and \ref{ex:simplicial}) are dualizable in the sense of Definition \ref{def:dualizable}: they admit bent-cylinder evaluations and coevaluations satisfying the snake equations and the dinaturality equations with respect to all bordisms. For $\Man^d_{\mathrm{cpt}}$ and its oriented variant, the active boundary subcategory is taken to be the closed manifolds of dimension at most $d-1$, so that $M\times[0,1]$ is an object of the category for every active $M$. This is a consistency check; the exactness results of the paper do not depend on it.
\end{proposition}

\begin{proof}
This is a standard collar-straightening consistency check, not a new construction. We indicate the key identifications and cite the precise straightening theorems used. Let $M\in\mathcal B_\partial$. In each case set $\Cyl(M)=M\times[0,1]$ (with the product collar; in $\Simp^\partial$, the prism $M\times[0,1]$ with the induced PL structure). The cylinder is a bordism $M\to M$ with parametrization $\rho_{\Cyl}^M:M^*\sqcup M\to\partial\Cyl(M)$ (in the unoriented case $M\sqcup M$). Define
\[
\mathrm{ev}_M=[\Cyl(M),\rho_{\mathrm{cap}}]:M^*\oplus M\to0,
\qquad
\mathrm{coev}_M=[\Cyl(M),\rho_{\mathrm{cup}}]:0\to M\oplus M^*,
\]
where $\rho_{\mathrm{cap}}$ and $\rho_{\mathrm{cup}}$ are the two collar parametrizations obtained by bending the two collar legs of the cylinder to the two ends. Concretely, $\rho_{\mathrm{cap}}$ identifies the incoming boundary $M^*$ with one end of the cylinder and the outgoing boundary $M$ with the other; $\rho_{\mathrm{cup}}$ is the same manifold with the roles of the two ends exchanged. In the oriented case these are $\rho_{\mathrm{cap}}:M^*\sqcup M\to\partial\Cyl(M)$ and $\rho_{\mathrm{cup}}:M\sqcup M^*\to\partial\Cyl(M)$, the two parametrizations differing by the symmetry $\tau_{M,M^*}$; these are smooth (respectively PL) parametrizations because the collar of the cylinder is a product collar.

\emph{Snake equations.} The composite $(\id_M\oplus\mathrm{ev}_M)\circ(\mathrm{coev}_M\oplus\id_M)$ is represented by the pushout of three copies of the cylinder: one for $\mathrm{coev}_M$, one for $\mathrm{ev}_M$, and one for $\id_M$. The two inner boundary copies of $M$ are identified; the remaining boundary is $M^*\sqcup M$, and the resulting manifold is three cylinders glued along their boundary copies in the standard Zorro pattern, which straightens to a single cylinder. By the standard collar-straightening theorem \cite{Hirsch1976} in the smooth case, and by the PL collar and regular-neighborhood straightening theorems \cite[Chapter 3]{RourkeSanderson1982} in the PL case, this manifold is diffeomorphic rel boundary (PL homeomorphic rel boundary) to $\Cyl(M)$; the straightening is supported in the two cancelled collars and can be chosen to fix the remaining boundary parametrization. The diffeomorphism fixes the boundary parametrization and lies in $\mathcal W_{\mathrm{col}}$, so the composite equals $\id_M$ in $\Bord(\Cat)$. The other snake equation is proved by reversing the two ends.

\emph{Dinaturality.} Let $W:M\to N$ be a bordism, with dual bordism $W^\vee:N^*\to M^*$. The composite $\mathrm{ev}_N\circ(\mathrm{id}_{N^*}\oplus W)$ is obtained by gluing $\Cyl(N)$ and $W$ along the outgoing copy of $N$. Since $W^\vee$ is the same manifold as $W$ with the two boundary legs exchanged, the same collar straightening identifies this composite with the gluing of $W^\vee$ and $\Cyl(M)$ along the incoming copy of $M$, which is $\mathrm{ev}_M\circ(W^\vee\oplus\mathrm{id}_M)$. Both sides have source $N^*\oplus M$ and target $0$, and the identification is the collar equivalence supplied by Axiom \ref{ax:mv-cylinder} (chosen boundary-fixing in the geometric examples). This proves the evaluation dinaturality. The coevaluation identity is the reverse-leg dual:
\[
(\mathrm{id}_N\oplus W^\vee)\circ\mathrm{coev}_N
=
(W\oplus\mathrm{id}_{M^*})\circ\mathrm{coev}_M,
\]
with both sides having source $0$ and target $N\oplus M^*$. The oriented case uses the orientation-reversing identification $\varepsilon_N:N\to N^*$ of Remark \ref{rem:orientation-involution}; the collared PL case replaces smooth collars by prism collar germs. Compatibility with $\oplus$ follows because $\Cyl(M\sqcup N)=\Cyl(M)\sqcup\Cyl(N)$ and the parametrizations are the monoidal products.
\end{proof}

\section{Cobordisms and Span Cobordism Categories}\label{sec:span-cobordisms}
%==============================================================================

We now develop the dual theory of \emph{span cobordisms} and prove how they compose via pullbacks to form the category $\Cob(\Cat)$.

\subsection{Spans, Pullbacks, and Span Cobordisms}

\begin{definition}[Spans, Pullbacks, and Span Categories]\label{def:span-pullback}
Let $\Cat$ be a category.
\begin{enumerate}[label=(\arabic*)]
    \item The \emph{pullback} of a cospan $\Sigma_1 \xrightarrow{g_1} Y \xleftarrow{g_2} \Sigma_2$, denoted $\Sigma_1 \times_Y \Sigma_2$, is its limit, with projections $p_i$ satisfying $g_1p_1=g_2p_2$.
    \item Spans $X\leftarrow\Sigma_1\to Y$ and $Y\leftarrow\Sigma_2\to Z$ (in the sense of Definition \ref{def:cospan-pushout}(1)) compose, whenever the pullback of the middle cospan exists, to $X\leftarrow\Sigma_1\times_Y\Sigma_2\to Z$.
\end{enumerate}
For a category $\mathcal{A}$ with pullbacks, $\mathbf{Span}(\mathcal{A})$ has the objects of $\mathcal{A}$ and isomorphism classes of spans, composed as in (2) \cite{Grandis2007, BaezCourser2020}.
\end{definition}

\begin{definition}[Span Cobordism]\label{def:span-cobordism}
Let $(\Cat, \phi, \partial, \alpha, \imath)$ be a boundary category.
\begin{enumerate}[label=(\arabic*)]
    \item Given two objects $X, Y \in \Cat$ (in particular, $X, Y \in \Cat^{\partial}$), a \emph{span cobordism} $(\Sigma, \sigma_X, \sigma_Y)$ from $X$ to $Y$ is a span in $\Cat$ between their boundaries
    \[
    \begin{tikzcd}
        & \Sigma \arrow[dl, "\sigma_X"'] \arrow[dr, "\sigma_Y"] \\
        \partial X && \partial Y
    \end{tikzcd}
    \]
    such that the apex $\Sigma \in \kerphi$ is a boundaryless object ($\partial\Sigma \simeq \phi$).
    \item Two span cobordisms $(\Sigma, \sigma_X, \sigma_Y)$ and $(\Sigma', \sigma'_X, \sigma'_Y)$ from $X$ to $Y$ are \emph{equivalent} if there is an isomorphism $g: \Sigma \xrightarrow{\sim} \Sigma'$ in $\Cat$ making the following diagram commute:
    \[
    \begin{tikzcd}[row sep=small]
        & \Sigma \arrow[dd, "g", "\sim"'] \arrow[dl, "\sigma_X"'] \arrow[dr, "\sigma_Y"] \\
        \partial X && \partial Y \\
        & \Sigma' \arrow[ul, "\sigma'_X"] \arrow[ur, "\sigma'_Y"']
    \end{tikzcd}
    \]
    We denote the equivalence class of $(\Sigma, \sigma_X, \sigma_Y)$ by $[\Sigma, \sigma_X, \sigma_Y]: X \to Y$.
\end{enumerate}
\end{definition}

\begin{definition}[Pullback-Composable Span Cobordisms]\label{def:pullback-composable}
Let $(\Cat, \phi, \partial, \alpha, \imath)$ be a boundary category. We say that $\Cat$ has \emph{pullback-composable span cobordisms} if for every cospan $\Sigma_1 \xrightarrow{t_1} \partial Y \xleftarrow{s_2} \Sigma_2$ with $\Sigma_1, \Sigma_2 \in \kerphi$ and $Y \in \Cat$, the pullback $\Sigma_1 \times_{\partial Y} \Sigma_2$ (Definition \ref{def:span-pullback}(1)) exists in $\Cat$ and is again a boundaryless object:
\[
\Sigma_1 \times_{\partial Y} \Sigma_2 \in \kerphi.
\]
\end{definition}

\subsection{The Span Cobordism Category}

\begin{theorem}[Well-Definedness of $\Cob(\Cat)$]\label{thm:span-cob-cat}
Let $(\Cat, \phi, \partial, \alpha, \imath)$ be a boundary category with pullback-composable span cobordisms. Then there is a well-defined category $\Cob(\Cat)$ (together with its full subcategory $\Cob(\Cat^{\partial})$ on objects with non-trivial boundary) defined by:
\begin{itemize}
    \item \textbf{Objects:} Objects $X \in \Cat$ (or $X \in \Cat^{\partial}$).
    \item \textbf{Morphisms:} Equivalence classes of span cobordisms $[\Sigma, \sigma_X, \sigma_Y]: X \to Y$.
    \item \textbf{Composition:} Given $[\Sigma_1, s_1, t_1]: X \to Y$ and $[\Sigma_2, s_2, t_2]: Y \to Z$, their composite is given by the pullback of spans (Definition \ref{def:span-pullback}(2)):
    \[
    [\Sigma_2, s_2, t_2] \circ [\Sigma_1, s_1, t_1] \coloneqq \big[\Sigma_1 \times_{\partial Y} \Sigma_2, \, s_1 \circ p_1, \, t_2 \circ p_2\big]: X \to Z.
    \]
    \item \textbf{Identity Morphisms:} For every object $X \in \Cat$, since $\partial X \in \img(\partial) \subseteq \kerphi$ is boundaryless by Proposition \ref{prop:basic-relations}(i), the identity morphism $\id_X: X \to X$ is given by the diagonal span with apex $\partial X$:
    \[
    \begin{tikzcd}
        & \partial X \arrow[dl, "\id_{\partial X}"'] \arrow[dr, "\id_{\partial X}"] \\
        \partial X && \partial X
    \end{tikzcd}
    \]
    \item \textbf{Symmetric Monoidal Structure:} Whenever $(\Cat, \times, I)$ is a symmetric monoidal structure such that $\partial: (\Cat, \times, I) \to (\kerphi, \times, \partial I)$ is strong monoidal, \(\kerphi\) is closed under \(\times\), and pullbacks in $\kerphi$ commute with $\times$ (for instance, when $\times$ is the categorical product in $\kerphi$ with terminal unit $\partial I \simeq 1_{\kerphi}$---where $1_{\kerphi}$ denotes the terminal object of $\kerphi$---or when $\times = \oplus$ is a biproduct in an abelian boundary category), $(\Cob(\Cat), \times, I)$ is a symmetric monoidal category with object product $X \times Y$ and span product $[\Sigma_1 \times \Sigma_2, s_1 \times s_2, t_1 \times t_2]$.
\end{itemize}
\end{theorem}

\begin{proof}
By Definition \ref{def:pullback-composable}, the pullback apex $\Sigma_1 \times_{\partial Y} \Sigma_2$ lies in $\kerphi$. By the universal property of pullbacks, isomorphism classes of spans are preserved under pullback composition, and iterated pullbacks $(\Sigma_1 \times_{\partial Y} \Sigma_2) \times_{\partial Z} \Sigma_3 \simeq \Sigma_1 \times_{\partial Y} (\Sigma_2 \times_{\partial Z} \Sigma_3)$ are canonically isomorphic, proving associativity. Finally, for any span cobordism $\partial X \xleftarrow{s} \Sigma \xrightarrow{t} \partial Y$, the pullback of $\partial X \xrightarrow{\id_{\partial X}} \partial X \xleftarrow{s} \Sigma$ is canonically isomorphic to $\Sigma$ itself via $p_2 = \id_{\Sigma}$ and $p_1 = s$, proving that $[\partial X, \id_{\partial X}, \id_{\partial X}]$ is the identity morphism on $X$. When $(\Cat, \times, I)$ satisfies the pullback-commutation hypothesis, $(\Sigma_1 \times \Sigma'_1) \times_{\partial Y \times \partial Y'} (\Sigma_2 \times \Sigma'_2) \simeq (\Sigma_1 \times_{\partial Y} \Sigma_2) \times (\Sigma'_1 \times_{\partial Y'} \Sigma'_2)$, making $\times$ a symmetric monoidal bifunctor on $\Cob(\Cat)$. The associator, unitors, and symmetry of $\Cob(\Cat)$ are inherited from those of $(\Cat,\times,I)$; the coherence diagrams commute because $\times$ is symmetric monoidal and $\partial$ is strong monoidal, and the coherence isomorphisms are spans with identity boundary legs. The unit object is $I$, and $\partial I$ is the monoidal unit of $\mathbf{Span}(\kerphi)$; in the cartesian case of Theorem \ref{thm:span-frobenius} this monoidal unit is also the terminal object of $\kerphi$, while for a general $\times$ it need only be the monoidal unit.
\end{proof}

\begin{proposition}[Orientation Involution on the Span Cobordism Category]\label{prop:orientation-cob}
Let \(\Cat\) be an oriented boundary category with pullback-composable span cobordisms, and suppose that \((-)^*\) preserves pullbacks and boundaryless objects. Then the assignment
\[
X\longmapsto X^*,
\qquad
[\Sigma,\sigma_X,\sigma_Y]\longmapsto[\Sigma^*,\sigma_X^*,\sigma_Y^*]
\]
defines an involution
\[
(-)^*:\Cob(\Cat)\longrightarrow\Cob(\Cat)
\]
such that \((-)^{**}\cong\id_{\Cob(\Cat)}\). It is covariant: both legs of a span are reversed, but their order is not exchanged. If, in addition, \((-)^*\) is strong symmetric monoidal for the structure \(\times\) used in Theorem \ref{thm:span-cob-cat}, then it is a symmetric monoidal involution. If the hypotheses of Theorem \ref{thm:span-frobenius} hold, it is an involution of hypergraph categories.
\end{proposition}

\begin{proof}
A span cobordism \(\partial X\xleftarrow{\sigma_X}\Sigma\xrightarrow{\sigma_Y}\partial Y\) with \(\Sigma\in\ker_0(\partial)\) maps to
\[
\partial X^*\xleftarrow{\sigma_X^*}\Sigma^*\xrightarrow{\sigma_Y^*}\partial Y^*,
\]
using the boundary isomorphisms \(\beta_X,\beta_Y\) and the fact that \(\Sigma^*\in\ker_0(\partial)\) by Proposition \ref{prop:orientation-fundamental}. This is a span cobordism \(X^*\to Y^*\). Composition is preserved because \((-)^*\) preserves pullbacks, and the double dual is the identity up to \(\iota\). Monoidality with respect to \(\oplus\) follows from the monoidal orientation isomorphisms \(\kappa\); the monoidal involution for the structure \(\times\) is the additional hypothesis. The hypergraph statement follows from Theorem \ref{thm:span-frobenius}.
\end{proof}

\subsection{Frobenius Structures and Examples}

Whereas cospan bordisms in $\Bord(\Cat)$ compose via pushouts and require explicit cylinder and pair-of-pants objects to generate dualizability and Frobenius structures (Proposition \ref{prop:internal-bord-rigidity}), the dual pullback category $\Cob(\Cat)$ carries the standard diagonal Frobenius structures familiar from span categories and cartesian bicategories \cite{CarboniWalters1987, LackWaltersWood2010}. The precise statement requires the monoidal structure on $\Cat$ to restrict to the cartesian structure on $\kerphi$.

\begin{theorem}[Span Calculus and Frobenius Structures]\label{thm:span-frobenius}
Let $(\Cat,\phi,\partial,\alpha,\imath)$ be a boundary category with pullback-composable span cobordisms. Suppose that $(\Cat,\times,I)$ is a symmetric monoidal structure such that:
\begin{enumerate}[label=(\roman*)]
    \item $\partial:(\Cat,\times,I)\to(\kerphi,\times,\partial I)$ is strong symmetric monoidal;
    \item pullbacks in $\kerphi$ commute with $\times$;
    \item the monoidal structure induced by $\times$ on $\kerphi$ is cartesian, i.e.\ $\times$ is the categorical product in $\kerphi$ with terminal object $\partial I$.
\end{enumerate}
Then $(\Cob(\Cat),\times,I)$ is a symmetric monoidal category, and for every $X\in\Cob(\Cat)$ the comultiplication and multiplication spans
\[
\Delta_X:\ \partial X\xleftarrow{\ \id_{\partial X}\ }\partial X\xrightarrow{\ \Delta_{\partial X}\ }\partial X\times\partial X,
\qquad
m_X:\ \partial X\times\partial X\xleftarrow{\ \Delta_{\partial X}\ }\partial X\xrightarrow{\ \id_{\partial X}\ }\partial X,
\]
together with the unit and counit spans
\[
\eta_X:\ \partial I\xleftarrow{\ !\ }\partial X\xrightarrow{\ \id_{\partial X}\ }\partial X,
\qquad
\epsilon_X:\ \partial X\xleftarrow{\ \id_{\partial X}\ }\partial X\xrightarrow{\ !\ }\partial I,
\]
where $\Delta_{\partial X}$ is the diagonal in the cartesian category $\kerphi$ and $!$ is the unique map to the terminal object, define a special commutative Frobenius algebra structure on $X$, coherent with the symmetric monoidal structure (and natural with respect to isomorphisms of $X$). Consequently $(\Cob(\Cat),\times,I)$ is a hypergraph category.
\end{theorem}

\begin{proof}
By Theorem \ref{thm:span-cob-cat}, $(\Cob(\Cat),\times,I)$ is symmetric monoidal. The assignment $X\mapsto\partial X$ is strong symmetric monoidal by hypothesis (i) and induces an equivalence onto the full monoidal subcategory of $\mathbf{Span}(\kerphi)$ on the objects $\{\partial X:X\in\Cat\}$: a morphism $X\to Y$ in $\Cob(\Cat)$ is exactly an isomorphism class of spans $\partial X\leftarrow\Sigma\to\partial Y$ with apex $\Sigma\in\kerphi$, which is a morphism $\partial X\to\partial Y$ in $\mathbf{Span}(\kerphi)$, and composition and identities agree by Theorem \ref{thm:span-cob-cat}. The monoidal product in $\mathbf{Span}(\kerphi)$ is the cartesian product of $\kerphi$ by hypothesis (iii), and hypothesis (ii) ensures that the product of spans is computed by pullback.

In a cartesian monoidal category, $\mathbf{Span}(\kerphi)$ is a hypergraph category: every object $A$ carries the special commutative Frobenius algebra whose multiplication is the span $A\times A\xleftarrow{\Delta_A}A\xrightarrow{\id_A}A$, whose comultiplication is $A\xleftarrow{\id_A}A\xrightarrow{\Delta_A}A\times A$, and whose unit and counit are the spans with the unique map to and from the terminal object; the Frobenius, special, and commutativity laws are the standard diagrams of the cartesian structure \cite[Section 2]{LackWaltersWood2010}. A full monoidal subcategory of a hypergraph category is again a hypergraph category, with the Frobenius structure inherited objectwise. The subcategory contains the monoidal unit $\partial I$ and the objects $\partial X$, so the unit and counit spans displayed in the theorem lie in it. Hence every $X\in\Cob(\Cat)$ carries the stated special commutative Frobenius algebra, and the structures are coherent with the monoidal product because the product in $\mathbf{Span}(\kerphi)$ is cartesian; no naturality with respect to arbitrary spans is asserted. This is a boundary-parametrized formulation of the standard fact that spans in a cartesian category form a hypergraph category; the contribution here is the precise hypotheses under which the standard structure descends to $\Cob(\Cat)$.
\end{proof}

\begin{example}[The Two-Term Chain-Pair Category]\label{ex:chain-boundary}
Let $\Aat$ be an abelian category. The \emph{two-term chain-pair category} $\mathbf{ChPair}(\Aat)$ has:
\begin{itemize}
    \item \emph{objects:} quadruples $(C,Z,B,d)$, written $(C,Z,B)$ when $d$ is understood, where $C,Z\in\Aat$, $B\subseteq Z$ is a subobject, and $d:C\to Z$ satisfies $\operatorname{im}d\subseteq B$;
    \item \emph{morphisms:} pairs $(f,g):(C,Z,B)\to(C',Z',B')$ with $f:C\to C'$, $g:Z\to Z'$, $g\circ d=d'\circ f$, and $g(B)\subseteq B'$;
    \item composition and identities componentwise.
\end{itemize}
We write $B$ for the chosen boundary subobject of $Z$; it is part of the data. The additive monoidal structure is componentwise direct sum, with unit $0=(0,0,0)$. The boundary functor is
\[
\partial(C,Z,B)=(0,B,0),
\]
with zero differential on the boundary object; on morphisms, $\partial(f,g)=(0,g|_B)$. This is well defined because $g(B)\subseteq B'$. Then $\partial^2=0$, $\alpha_X=\id_0$, and
\[
\imath_{(C,Z,B)}:(0,B,0)\hookrightarrow(C,Z,B),
\qquad
\imath_{(C,Z,B)}=(0,\operatorname{inc}).
\]
The category is collarable: $0$ is initial, the boundary structure is ordinary, and the collar maps are monic. Closed objects are precisely the triples $(C,Z,0)$; the condition $\operatorname{im}d\subseteq B=0$ then forces $d=0$. Boundary objects are precisely the triples $(0,B,0)$. It is not an exact cobordism category with the active boundary subcategory of all closed objects: a closed object \((C,Z,0)\) with \(C\neq0\) has no cylinder bordism, since \(\partial W\) always has first coordinate \(0\).
\end{example}

\begin{example}[Span Frobenius Structures for Chain Pairs]\label{ex:chainpair-span-frobenius}
Let $\Aat$ be an abelian category and $\Cat=\mathbf{ChPair}(\Aat)$ with the additive structure $\oplus$ of Example \ref{ex:chain-boundary}. On the closed subcategory $\kerzero$, the operation $\oplus$ is the biproduct, hence the categorical product, with terminal object $0=\partial 0$; pullbacks in $\kerzero$ commute with $\oplus$ because $\kerzero$ is equivalent to $\Aat\times\Aat$. The boundary functor $\partial(C,Z,B)=(0,B,0)$ is strong symmetric monoidal for $\oplus$. Thus Theorem \ref{thm:span-frobenius} applies: $(\Cob(\Cat),\oplus,0)$ is a hypergraph category, and every object carries the diagonal special commutative Frobenius structure. This is a chain-pair instance of the theorem: in an additive category $\oplus$ is the biproduct, hence simultaneously product and coproduct, and the hypotheses are met on the closed subcategory.
\end{example}

\begin{remark}[Scope of the Hypergraph Structure]\label{rem:hypergraph-scope}
The hypotheses of Theorem \ref{thm:span-frobenius} are not automatic. For $\Graph^\partial$, the strong product (the graph product with $(u,v)\sim(u',v')$ whenever $u\sim u'$ and $v\sim v'$, allowing equality in one coordinate) does not restrict to a monoidal structure on $\Graph^\partial$ at all: the strong product of two one-edge graphs, each with one boundary leaf and one interior leaf, has a boundary vertex of degree $3$, not $1$, so it is not an object of $\Graph^\partial$ with the intended boundary. Hence $\partial$ is not strong monoidal for it, and the theorem does not apply. The graph computations below use only the boundary structure and do not require the hypergraph structure. For $\mathbf{Set}_\partial$, the additive monoidal structure is disjoint union, but the cartesian product \((X,A)\times(Y,B)=(X\times Y,A\times B)\) satisfies the hypotheses of Theorem \ref{thm:span-frobenius}: \(\partial\) is strong monoidal, \(\ker_0(\partial)\simeq\mathbf{FinSet}\) is cartesian, and the unit \(I=(\{\mathrm{pt}\},\{\mathrm{pt}\})\) has \(\partial I=(\{\mathrm{pt}\},\emptyset)\), the terminal object of \(\ker_0(\partial)\). Hence \(\Cob(\mathbf{Set}_\partial)\) is a hypergraph category. This does not conflict with the use of disjoint union as the additive structure in the boundary-bordism computations. The TQFT classification consequences under these hypotheses will be developed elsewhere.
\end{remark}

\begin{remark}[Opposite-Category Duality]\label{rem:opp-duality}
We record only the formal opposite-category duality. A cospan in $\Cat$ is a span in $\Cat^{\mathrm{op}}$ and a pushout in $\Cat$ is a pullback in $\Cat^{\mathrm{op}}$, so Definitions \ref{def:cospan-pushout} and \ref{def:span-pullback} yield canonical isomorphisms
\[
\mathbf{Cospan}(\kerphi)\;\simeq\;\mathbf{Span}(\kerphi^{\mathrm{op}})\;\simeq\;\mathbf{Span}(\kerphi^{\mathrm{op}})^{\mathrm{op}},
\]
the last one reversing the two legs of a span. Concretely, the first isomorphism regards a cospan \(A\to W\leftarrow B\) as the span \(A\leftarrow W\to B\) in \(\Cat^{\mathrm{op}}\), and the second sends a span \(A\leftarrow S\to B\) to \(B\leftarrow S\to A\). This is a statement about \emph{unrestricted} cospan and span categories on closed objects; it does not identify the collar-parametrized bordisms with the closed-apex span cobordisms. No direct comparison functor between the restricted categories \(\Bord(\Cat)\) and \(\Cob(\Cat)\) is asserted.
\end{remark}

%==============================================================================
\section{Boundary Bordism and Relative Exactness}\label{sec:homotopy}
%==============================================================================

\subsection{Monoidal Localization and the Mayer--Vietoris Isomorphism}

\emph{Strictification convention.} By Mac Lane's coherence theorem, we may assume without loss of generality that $(\Cat,\oplus,0)$ is a \emph{strict} symmetric monoidal category. This assumption is used only to make the stabilization category $\mathcal{G}_{\partial}(\Cat)$ a strict category: with strict associators and unitors, the composition formula in Theorem \ref{thm:localization-univ} is strictly associative and unital. The results are invariant under monoidal equivalence. In the non-strict case, $\mathcal{G}_{\partial}(\Cat)$ is a bicategory and $\mathbf{H}_{\partial}(\Cat)$ is its bicategorical localization; the statements below then hold for the homotopy category, with the obvious coherence isomorphisms inserted. All concrete examples in this paper are strict or can be strictified.

Let $(\Cat, \oplus, 0, \partial, \alpha, \imath)$ be an ordinary additive symmetric monoidal category with boundaries. By Proposition \ref{prop:monoidal-subcats}, $\Iso(\img(\partial))$ is a submonoid of the commutative monoid $\Iso(\kerzero)$.

\begin{definition}[Boundary Bordism and Localization]\label{def:localization}
Let $(\Cat, \oplus, 0, \partial, \alpha, \imath)$ be an ordinary additive symmetric monoidal category with boundaries.
\begin{enumerate}[label=(\arabic*)]
    \item Two boundaryless objects $X, Y \in \kerzero$ are \emph{stably boundary-equivalent}, written $X \sim_{\partial} Y$, if there exist boundary objects $B_1, B_2 \in \img(\partial)$ and an isomorphism $X \oplus B_1 \simeq Y \oplus B_2$ in $\kerzero$. The quotient commutative monoid is the \emph{boundary bordism monoid}:
    \[
    H_{\partial}(\Cat) \coloneqq H(\Cat; \partial, 0) = \Iso(\kerzero) / {\sim_{\partial}}.
    \]
    More generally, if $\mathcal B_{\partial}\subseteq\kerzero$ is a full symmetric monoidal subcategory containing $\img(\partial)$, we write
    \[
    H_{\partial}(\Cat;\mathcal B_{\partial}) \coloneqq \Iso(\mathcal B_{\partial})/{\sim_{\partial}},
    \]
    where $\sim_{\partial}$ is the same relation restricted to $\mathcal B_{\partial}$.
    \item Suppose further that $\Cat$ is a collarable boundary category. Following Quillen's $S^{-1}S$ construction \cite{Grayson1976}, define the \emph{stabilization category} $\mathcal{G}_{\partial}(\Cat) = \langle \img(\partial), \kerzero \rangle$ (the symmetric monoidal category generated by \(\kerzero\) under \(\oplus\) and formal inverses of the boundary objects) to be the symmetric monoidal category with the same objects as $\kerzero$ whose morphisms $[B, \widetilde{f}]: X \to Y$ are equivalence classes of pairs $(B \in \img(\partial), \, \widetilde{f}: X \oplus B \xrightarrow{\sim} Y \text{ in } \kerzero)$, where $(B, \widetilde{f}) \sim (B', \widetilde{f}')$ if and only if there is an isomorphism $\alpha: B \xrightarrow{\sim} B'$ in $\img(\partial)$ such that $\widetilde{f}' \circ (\id_X \oplus \alpha) = \widetilde{f}$ (noting that each $[B, \widetilde{f}]$ induces the underlying \emph{elementary boundary stabilization} morphism $f = \widetilde{f} \circ \eta_X: X \to Y$ in $\kerzero$, and that $\mathcal{G}_{\partial}(\Cat)$ is generated under $\oplus$ and composition by $\operatorname{Core}(\kerzero)$ and the initial boundary creations $u_B = [B, \id_B]: 0 \to B$ for $B \in \img(\partial)$). More generally, a morphism $f: X \to Y$ in $\kerzero$ is a \emph{weak boundary equivalence} ($f \in \mathcal{W}_{\partial}$) if there exist $B_1, B_2 \in \img(\partial)$ and an isomorphism $\widetilde{f}: X \oplus B_1 \to Y \oplus B_2$ in $\kerzero$ making the following stabilization square commute:
    \[
    \begin{tikzcd}
        X \arrow[r, "f"] \arrow[d, "\eta_X"'] & Y \arrow[d, "\eta_Y"] \\
        X \oplus B_1 \arrow[r, "\widetilde{f}", "\sim"'] & Y \oplus B_2
    \end{tikzcd}
    \]
    \item The \emph{homotopy boundary category} of a collarable boundary category $\Cat$ is the Gabriel--Zisman / Day monoidal localization of the stabilization category $\mathcal{G}_{\partial}(\Cat)$ at its morphisms (or of $\kerzero$ at $\mathcal{W}_{\partial}$ when all ambient morphisms in $\kerzero$ are retained):
    \[
    \mathbf{H}_{\partial}(\Cat) \coloneqq \mathbf{H}(\Cat; \partial, 0) = \mathcal{G}_{\partial}(\Cat)[\mathcal{G}_{\partial}(\Cat)^{-1}], \qquad \mathbf{H}^{\mathrm{amb}}_{\partial}(\Cat) \coloneqq \kerzero[\mathcal{W}_{\partial}^{-1}].
    \]
\end{enumerate}
\end{definition}

\begin{proposition}[Orientation Involution on Boundary Bordism]\label{prop:orientation-Hpartial}
Let \(\Cat\) be an oriented ordinary additive symmetric monoidal boundary category with monoidal orientation in the sense of Definition \ref{def:oriented-monoidal-boundary}, and with active boundary subcategory \(\img(\partial)\subseteq\mathcal B_\partial\subseteq\ker_0(\partial)\). Then \(H_\partial(\Cat;\mathcal B_\partial)\) carries a canonical involution
\[
[M]\longmapsto[M^*],
\]
compatible with \(\oplus\). If \(M\oplus M^*\in\img(\partial)\) for every \(M\in\mathcal B_\partial\), then in the group completion \([M^*]=-[M]\).
\end{proposition}

\begin{proof}
If \(X\oplus B_1\simeq Y\oplus B_2\) with \(B_1,B_2\in\img(\partial)\), then applying \((-)^*\) and the monoidal orientation isomorphisms \(\kappa\) gives \(X^*\oplus B_1^*\simeq Y^*\oplus B_2^*\), and \(B_i^*\in\img(\partial)\) by Proposition \ref{prop:orientation-fundamental}. Hence the stable boundary equivalence is stable under \((-)^*\), and the assignment is well-defined. It is an involution because \((-)^{**}\cong\id\). The monoid structure is preserved by \(\kappa\). If \(M\oplus M^*\in\img(\partial)\), then \([M]+[M^*]=0\) in the group completion.
\end{proof}

\begin{remark}[Terminology]\label{rem:homology-terminology}
The object \(H_{\partial}(\Cat)\) is a commutative monoid (a \emph{stable boundary monoid}), not a generalized homology theory: it is not graded, and in general it carries no connecting maps or excision. The name \emph{boundary bordism} is chosen to parallel Stong's cobordism semigroup and the geometric examples, where the dimension filtration recovers the ordinary bordism groups.
\end{remark}

\begin{theorem}[Universal Property of $\mathbf{H}_{\partial}(\Cat)$]\label{thm:localization-univ}
Let $(\Cat, \oplus, 0, \partial, \alpha, \imath)$ be a collarable boundary category.
\begin{enumerate}[label=(\roman*)]
    \item Both $\mathcal{G}_{\partial}(\Cat)$ and the subcategory of $\kerzero$ with morphisms $\mathcal{W}_{\partial}$ are symmetric monoidal categories (with $\mathcal{W}_{\partial} \subseteq \kerzero$ a wide symmetric monoidal subcategory). Both $\mathbf{H}_{\partial}(\Cat)$ and $\mathbf{H}^{\mathrm{amb}}_{\partial}(\Cat)$ are symmetric monoidal categories (with $\mathbf{H}_{\partial}(\Cat)$ a symmetric monoidal groupoid; for $\mathbf{H}^{\mathrm{amb}}_{\partial}(\Cat)$ this assumes the right Ore condition on $\mathcal{W}_{\partial}$), and the localization functor $\mathcal{L}: \mathcal{G}_{\partial}(\Cat) \to \mathbf{H}_{\partial}(\Cat)$ (resp.\ $\mathcal{L}_{\mathrm{amb}}: \kerzero \to \mathbf{H}^{\mathrm{amb}}_{\partial}(\Cat)$) is strong symmetric monoidal.
    \item For any symmetric monoidal category $(\mathbf{M}, \otimes_{\mathbf{M}}, 1_{\mathbf{M}})$, if $F: \mathcal{G}_{\partial}(\Cat) \to \mathbf{M}$ (resp.\ $F: \kerzero \to \mathbf{M}$) is a symmetric monoidal functor sending the initial creation morphism $u_B: 0 \to B$ of every boundary object $B \in \img(\partial)$ to an isomorphism $F(u_B): 1_{\mathbf{M}} \simeq F(0) \xrightarrow{\sim} F(B)$ in $\mathbf{M}$, then $F$ inverts all of $\mathcal{G}_{\partial}(\Cat)$ (resp.\ all of $\mathcal{W}_{\partial}$); in the ambient case, assuming the right Ore condition on $\mathcal{W}_{\partial}$, $F$ factors uniquely (up to unique monoidal natural isomorphism) through $\mathcal{L}_{\mathrm{amb}}$ (and analogously through $\mathcal{L}$ in the stabilization case):
    \[
    \begin{tikzcd}
        \mathcal{G}_{\partial}(\Cat) \arrow[r, "F"] \arrow[d, "\mathcal{L}"'] & \mathbf{M} \\
        \mathbf{H}_{\partial}(\Cat) \arrow[ur, dashed, "\overline{F}"']
    \end{tikzcd}
    \]
    \item Passing to isomorphism classes of objects in the stabilization groupoid localization $\mathbf{H}_{\partial}(\Cat)$ yields a canonical isomorphism of commutative monoids (whereas in $\mathbf{H}^{\mathrm{amb}}_{\partial}(\Cat) = \kerzero[\mathcal{W}_{\partial}^{-1}]$, non-invertible ambient morphisms from $\kerzero$ are also retained):
    \[
    \begin{tikzcd}
        \Iso(\kerzero) \arrow[r, two heads] \arrow[d, "\text{localization on objects}"'] & H_{\partial}(\Cat) \\
        \Iso\big(\mathbf{H}_{\partial}(\Cat)\big) \arrow[ur, "\sim"']
    \end{tikzcd}
    \]
\end{enumerate}
\end{theorem}

\begin{proof} The proof is given in Appendix \ref{app:localization-proof}. \end{proof}

\begin{remark}[Independence from the Mayer--Vietoris Axioms vs.\ $\pi_0(\Bord(\Cat))$]\label{rem:mv-role}
Observe that Definition \ref{def:localization} and Theorem \ref{thm:localization-univ} do \emph{not} require the Mayer--Vietoris Boundary Gluing Axioms (Axioms \ref{ax:mv-pushout}--\ref{ax:mv-cylinder}): $H_{\partial}(\Cat)$ and $\mathbf{H}_{\partial}(\Cat)$ are defined purely in terms of the monoidal structure $\oplus$ and the boundary functor $\partial$. The exact role of the Mayer--Vietoris axioms is that they identify the algebraic quotient $H_{\partial}(\Cat)$ with the \emph{connected components $\pi_0(\Bord(\Cat))$} of the cospan bordism category, as we now prove.
\end{remark}

\begin{proposition}[Mayer--Vietoris Isomorphism]\label{prop:pi0-bord}
Let $(\Cat, \oplus, 0, \partial, \alpha, \imath)$ be an exact cobordism category with boundaries (satisfying Axioms \ref{ax:mv-pushout}--\ref{ax:mv-cylinder} on its active boundary subcategory $\img(\partial) \subseteq \mathcal{B}_{\partial} \subseteq \kerzero$) equipped with a monoidal orientation in the sense of Definition \ref{def:oriented-monoidal-boundary} (with $(-)^* = \id_{\Cat}$ in the unoriented case) for which the active boundary subcategory is stable, $(\mathcal{B}_{\partial})^*\subseteq\mathcal{B}_{\partial}$, and which acts on cospan bordisms as in Proposition \ref{prop:orientation-bord}, sending $(W,\rho):M\to N$ to $(W^*,\rho^*):N\to M$, where $\rho^*:N^*\oplus M\xrightarrow{\sim}\partial W^*$ is the orientation-reversed parametrization (composed with the symmetry of $\oplus$ when necessary). Define $\sim_{\Bord}$ on $\operatorname{Ob}(\Bord(\Cat)) = \operatorname{Ob}(\mathcal{B}_{\partial})$ by declaring $M \sim_{\Bord} N$ if and only if there exists a cospan bordism $[W, \rho]: M \to N$ in $\Bord(\Cat)$. Here \(\pi_0(\Bord(\Cat))\) denotes the commutative monoid of connected components of \(\Bord(\Cat)\) under \(\oplus\).
\begin{enumerate}[label=(\roman*)]
    \item By Axioms \ref{ax:mv-pushout}--\ref{ax:mv-cylinder}, $\sim_{\Bord}$ is an equivalence relation on $\operatorname{Ob}(\mathcal{B}_{\partial})$ whose quotient monoid is the commutative monoid of connected components $\pi_0(\Bord(\Cat))$.
    \item There is a canonical monoid isomorphism. If $\partial\Cyl(M)\simeq M^*\oplus M$ and $M^*\in\mathcal B_{\partial}$ for all $M\in\mathcal B_{\partial}$, then $H_{\partial}(\Cat;\mathcal B_{\partial})$ is an abelian group, with $-[M]=[M^*]$. For $\mathcal B_{\partial}=\kerzero$, it becomes $H_{\partial}(\Cat)\simeq\pi_0(\Bord(\Cat))$:
    \[
    H_{\partial}(\Cat;\mathcal B_{\partial})
    \coloneqq \Iso(\mathcal B_{\partial})/{\sim_{\partial}}
    \;\simeq\; \pi_0(\Bord(\Cat)).
    \]
\end{enumerate}
In the oriented case the cospan legs are understood in the ambient category $\widetilde{\Cat}$, as in Proposition \ref{prop:bord-cat}.
\end{proposition}

\begin{proof}
(i) Reflexivity holds via the cylinder unit $\id_M = [\Cyl(M), \rho^M_{\Cyl}]: M \to M$ (Axiom \ref{ax:mv-cylinder}), transitivity holds because given $W_1: M \to N$ and $W_2: N \to P$, the Mayer--Vietoris pushout $W_1 \amalg_N W_2$ is a valid bordism $M \to P$ (Axiom \ref{ax:mv-cancellation}), and symmetry holds via $W^*: N \to M$ using Remark \ref{rem:orientation-involution}.

(ii) If $M \sim_{\Bord} N$ via $(W, \rho)$ with $\partial W \simeq M^* \oplus N$, then adding $\Cyl(M)$ gives $M \oplus \partial W \simeq M \oplus M^* \oplus N \simeq N \oplus \partial\Cyl(M)$, which means $M \sim_{\partial} N$. Conversely, if there is an isomorphism $\varphi: M \oplus \partial X_1 \xrightarrow{\sim} N \oplus \partial X_2$ in $\mathcal{B}_{\partial}$ (where $\partial X_1, \partial X_2 \in \img(\partial) \subseteq \mathcal{B}_{\partial}$ are active boundary objects), then $\Cyl(M) \oplus X_1$ has boundary $(M^* \oplus M) \oplus \partial X_1 \xrightarrow{\id_{M^*} \oplus \varphi} M^* \oplus N \oplus \partial X_2$. Because $\partial X_2 \in \mathcal{B}_{\partial}$, gluing $\Cyl(M) \oplus X_1$ to the orientation-reversed object $X_2^*$ (whose boundary is $(\partial X_2)^*$) along $\partial X_2$ via Axioms \ref{ax:mv-pushout} and \ref{ax:mv-cancellation} is well-defined, cancels $\partial X_2$ in the interior, and leaves a cospan bordism $W = (\Cyl(M) \oplus X_1) \amalg_{\partial X_2} X_2^*: M \to N$ in $\Bord(\Cat)$ with $\partial W \simeq M^* \oplus N$. Finally, since $\partial\Cyl(M) \simeq M^* \oplus M \in \img(\partial)$, we have $[M] + [M^*] = [\partial\Cyl(M)] = [0]$ in $H_{\partial}(\Cat; \mathcal{B}_{\partial})$, so $[M^*] = -[M]$ provides additive inverses and makes $H_{\partial}(\Cat; \mathcal{B}_{\partial})$ an abelian group.
\end{proof}

The following presentation is the standard Grothendieck-group description of the stable quotient; see \cite{Grayson1976,Quillen1973} for the localization and \(K\)-theoretic background.

\begin{theorem}[Grothendieck Presentation of Boundary Bordism]\label{thm:grothendieck-presentation}
Let $(\Cat,\oplus,0,\partial,\alpha,\imath)$ be a collarable boundary category with active symmetric monoidal subcategory $\mathcal B_{\partial}\subseteq\kerzero$ satisfying $\img(\partial)\subseteq\mathcal B_{\partial}$ (take $\mathcal B_{\partial}=\kerzero$ for the unrestricted theory). Put
\[
A=\Iso(\mathcal B_{\partial}),\qquad
J=\Iso(\img(\partial)) .
\]
Then $J\subseteq A$ is a submonoid. Let $K(A)$ be the Grothendieck group of $(A,\oplus)$, let $K(J)$ be the Grothendieck group of the submonoid $J$, and let $\langle J\rangle\subseteq K(A)$ be the subgroup generated by the image of $J$. There is a canonical isomorphism of abelian groups
\[
\operatorname{Gr}\!\big(H_{\partial}(\Cat;\mathcal B_{\partial})\big)
\;\cong\; K(A)/\langle J\rangle ,
\]
where $\operatorname{Gr}$ denotes group completion. Equivalently, there is a canonical presentation exact sequence
\[
K(J)\longrightarrow K(A)\longrightarrow
\operatorname{Gr}\!\big(H_{\partial}(\Cat;\mathcal B_{\partial})\big)
\longrightarrow0 .
\]
The map \(K(J)\to K(A)\) need not be injective; the sequence is exact only at \(K(A)\) and at the final term.
If every $M\in\mathcal B_{\partial}$ has a dual representative $M^*\in\mathcal B_{\partial}$ with $M\oplus M^*\in J$ (for example, $M\oplus M^*\simeq\partial\Cyl(M)$ under the cylinder and orientation hypotheses of Proposition \ref{prop:pi0-bord}), then $H_{\partial}(\Cat;\mathcal B_{\partial})$ is already an abelian group and hence
\[
H_{\partial}(\Cat;\mathcal B_{\partial})\;\cong\; K(A)/\langle J\rangle .
\]
\end{theorem}

\begin{proof}
Write $H=H_{\partial}(\Cat;\mathcal B_{\partial})=A/{\sim_{\partial}}$, and let $\pi:A\to H$ be the quotient map. The map $A\to K(A)/\langle J\rangle$ is additive, kills $J$, and respects stable boundary equivalence: if $M\oplus B_1\simeq N\oplus B_2$ with $B_1,B_2\in J$, then $[M]-[N]=[B_2]-[B_1]\in\langle J\rangle$. It therefore induces a homomorphism $\bar q:H\to K(A)/\langle J\rangle$.

To prove the universal property, let $\chi:H\to G$ be a monoid homomorphism to an abelian group $G$. Then $\chi\circ\pi:A\to G$ is additive and kills $J$, so it extends uniquely to a group homomorphism $K(A)\to G$ killing $\langle J\rangle$. This gives the required factorization of $\chi$ through $\bar q$. Since the classes $\bar q([M])$ generate $K(A)/\langle J\rangle$ as a group, the factorization is unique. Thus $K(A)/\langle J\rangle$ is the group completion of $H$. The displayed presentation exact sequence follows because the image of $K(J)\to K(A)$ is precisely $\langle J\rangle$.

Under the dual-representative hypothesis, the definition of stable boundary equivalence gives $[M]+[M^*]=[M\oplus M^*]=0$ in $H$, so every element of $H$ has an inverse and $H=\operatorname{Gr}(H)$. The first part of the theorem, applied to the group $H$, gives $H\cong K(A)/\langle J\rangle$. No separate well-definedness argument is needed.
\end{proof}

\begin{corollary}[Universal Additive Invariants of Boundary Bordism]\label{cor:universal-additive-invariants}
With the notation of Theorem \ref{thm:grothendieck-presentation}, every additive map $\chi:A\to G$ to an abelian group $G$ satisfying $\chi(J)=0$ factors uniquely through $\operatorname{Gr}(H_{\partial}(\Cat;\mathcal B_{\partial}))$. Under the dual-representative hypothesis it factors uniquely through $H_{\partial}(\Cat;\mathcal B_{\partial})$ itself, which is therefore the universal abelian group invariant of active closed objects in which all boundaries vanish.
\end{corollary}

\begin{proof}
The extension $K(A)\to G$ of $\chi$ kills $\langle J\rangle$, so the assertion is immediate from Theorem \ref{thm:grothendieck-presentation}.
\end{proof}

\subsection{The Relative Boundary Sequence}\label{subsec:relative-exact}

We now prove the relative connecting sequence. All exactness statements in this subsection are \emph{monoid-level}: group completion is a left adjoint and does not preserve kernels in general, so group-completed exactness is a separate hypothesis (Definition \ref{def:filtered-boundary}(iv)) and is never deduced from monoid exactness. The final exactness stage uses an explicit equality between the generated congruence and its one-step presentation; the elementary instances below check what is needed for that statement.

\begin{definition}[Relative Monoid for an Ambient Exact Pair]\label{def:ambient-pair}
Let $\Cat$ be an exact cobordism category, and let $\mathcal A\subseteq\mathcal B\subseteq\Cat$ be full replete subcategories such that:
\begin{enumerate}[label=(\roman*)]
    \item $\mathcal A$ is a collarable boundary subcategory in the sense of Definition \ref{def:collarable}, containing $0$, and closed under $\oplus$, $\partial$, the orientation involution, and summands; moreover $\Cyl(N_0)\in\mathcal A$ for every $N_0\in\ker_0(\partial|_{\mathcal A})$ that occurs as a boundary summand of $\partial K$ for some $K\in\mathcal A$ (this condition is vacuous in the one-dimensional manifold case, where every $K\in F_0$ has $\partial K=\emptyset$);
    \item $\mathcal B$ is closed under $\oplus$, $\partial$, and the relative collar pushouts in $\Cat$ that occur in the defining relations below.
\end{enumerate}
Here $\ker_0(\partial|_{\mathcal A})$ is the full subcategory of objects of $\mathcal A$ with $\partial X\simeq0$. In the unoriented case we set $N^*=N$; in the oriented case the orientation involution is the one assumed in (i), so $N_0^*\in\mathcal A$ whenever $N_0\in\mathcal A$. Put
\[
\mathcal Z_\partial(\mathcal B,\mathcal A)\coloneqq\{X\in\mathcal B:\partial X\in\operatorname{Ob}(\mathcal A),\ \partial^2X\simeq0\}.
\]
Let $R\subseteq\Iso(\mathcal Z_\partial(\mathcal B,\mathcal A))$ be the submonoid generated under $\oplus$ by $\Iso(\mathcal A)$ and $\Iso(\img(\partial|_{\mathcal B}))$. Both generators lie in $\Iso(\mathcal Z_\partial(\mathcal B,\mathcal A))$: for $X\in\mathcal A$ we have $\partial X\in\mathcal A$ and $\partial^2X\simeq0$, while for $X=\partial K$ with $K\in\mathcal B$ we have $\partial X=\partial^2K\simeq0\in\mathcal A$. Define the congruence on $\mathcal Z_\partial(\mathcal B,\mathcal A)$ generated by the direct-sum stabilizations $X\oplus U\simeq Y\oplus V$ for $U,V\in R$, and by relative collar gluings $X\sim X\amalg_{N_0}K$ with $K\in\mathcal A$, $N_0\in\ker_0(\partial|_{\mathcal A})$, and
\[
\partial X\simeq A_0\oplus N_0,\qquad \partial K\simeq N_0^*\oplus B_0,
\qquad A_0,B_0,N_0\in\ker_0(\partial|_{\mathcal A}),
\]
whenever the relative pushout lies in $\mathcal B$. The generating relations are stable under $\oplus$ by Axiom \ref{ax:mv-pushout}(iii), so the quotient is a commutative monoid. Then
\[
H_\partial^{\mathrm{amb}}(\mathcal B,\mathcal A)\coloneqq\Iso(\mathcal Z_\partial(\mathcal B,\mathcal A))/{\sim},
\qquad
\delta([X])\coloneqq[\partial X]\in H_\partial(\mathcal A).
\]
The superscript \(\mathrm{amb}\) distinguishes this ambient-pair monoid from the relative monoid $H_\partial(\Cat,\mathbf S_0)$ of Definition \ref{def:relative-monoid}.
For a relative collar gluing $X\sim X\amalg_{N_0}K$ with $K\in\mathcal A$, the cylinder closure gives $\Cyl(N_0)\in\mathcal A$, and
\[
\partial(X\amalg_{N_0}K)\oplus\partial\Cyl(N_0)
\simeq A_0\oplus B_0\oplus N_0\oplus N_0^*
\simeq \partial X\oplus\partial K.
\]
Since $\partial\Cyl(N_0)$ and $\partial K$ are boundaries in $H_\partial(\mathcal A)$, we obtain $[\partial(X\amalg_{N_0}K)]=[\partial X]$; the direct-sum stabilizations are handled similarly. Hence $\delta$ is well-defined.
\end{definition}

\begin{definition}[Raw Relative Monoid]\label{def:raw-relative}
Let $\Cat$ be a boundary category and let $\mathbf S_0\subseteq\Cat$ be a full boundary subcategory containing $0$ and closed under $\oplus$ and $\partial$. Put $\mathbf S=\ker_0(\partial|_{\mathbf S_0})=\mathbf S_0\cap\kerzero$ and let
\[
\mathcal Z_\partial(\Cat,\mathbf S_0)\coloneqq\{X\in\Cat:\partial X\in \mathbf S\}.
\]
Let $R\subseteq\Iso(\mathcal Z_\partial(\Cat,\mathbf S_0))$ be the submonoid generated under $\oplus$ by $\Iso(\mathbf S_0)$ and $\Iso(\img(\partial))$. The \emph{raw relative boundary bordism monoid} is
\[
H_\partial^{\mathrm{raw}}(\Cat,\mathbf S_0)\coloneqq \Iso(\mathcal Z_\partial(\Cat,\mathbf S_0))/{\sim_{\mathrm{raw}}},
\]
where $\sim_{\mathrm{raw}}$ is the congruence generated by the direct-sum stabilizations $X\oplus U\simeq Y\oplus V$ with $U,V\in R$. If $\Cat$ is exact, one may also impose the relative collar gluing relations of Definition \ref{def:ambient-pair}; this yields the exact relative monoid of Definition \ref{def:relative-monoid} with \(\mathcal B=\Cat\) and \(\mathcal A=\mathbf S_0\). The raw monoid is the version used for the graph and relative-set examples, where no exact-cobordism structure is assumed. When \(\partial U\in\img(\partial|_{\mathbf S_0})\), equivalently \([\partial U]=0\) in \(H_\partial(\mathbf S_0)\), for every \(U\in R\) (as in these examples), the connecting map \(\delta([X])=[\partial X]\) descends to the raw monoid.
\end{definition}

\begin{definition}[Relative Cycles and Relative Boundaries]\label{def:relative-cycles}
Let $(\Cat,\oplus,0,\partial,\alpha,\imath)$ be a collarable boundary category, and let $\mathbf S_0\subseteq\Cat$ be a full collarable boundary subcategory containing $0$ and closed under isomorphisms, $\oplus$, and $\partial$. Put
\[
\mathbf S\coloneqq\ker_0(\partial|_{\mathbf S_0})=\mathbf S_0\cap\kerzero.
\]
The full subcategory of \emph{$\mathbf S_0$-relative cycles} is
\[
\mathcal Z_\partial(\Cat,\mathbf S_0)\coloneqq\{X\in\Cat:\partial X\in\mathbf S\}.
\]
The \emph{submonoid of $\mathbf S_0$-relative boundaries} $\mathcal B_\partial(\Cat,\mathbf S_0)\subseteq\Iso(\mathcal Z_\partial(\Cat,\mathbf S_0))$ is generated under \(\oplus\) by \(\Iso(\mathbf S_0)\) and \(\Iso(\img(\partial))\). The \emph{boundary bordism monoid of $\mathbf S_0$} is
\[
H_\partial(\mathbf S_0)\coloneqq\Iso(\mathbf S)/{\sim_{\partial|_{\mathbf S_0}}},
\]
where \(S_1\sim_{\partial|_{\mathbf S_0}}S_2\) if and only if \(S_1\oplus\partial K_1\simeq S_2\oplus\partial K_2\) for some \(K_1,K_2\in\mathbf S_0\).
\end{definition}

\begin{definition}[Relative Boundary Bordism Monoid]\label{def:relative-monoid}
With the notation of Definition \ref{def:relative-cycles}, let $\sim_{\partial,\mathbf S_0}$ be the monoid congruence on $\mathcal Z_\partial(\Cat,\mathbf S_0)$ generated by:
\begin{enumerate}[label=(\roman*)]
    \item direct-sum stabilizations $X\oplus U_1\simeq Y\oplus U_2$ for $U_1,U_2\in\mathcal B_\partial(\Cat,\mathbf S_0)$;
    \item relative $\mathbf S_0$-collar gluings $X\sim_{\partial,\mathbf S_0}X\amalg_N K$, for $K\in\mathbf S_0$, $N\in\mathbf S$, and boundary decompositions $\partial X\simeq A\oplus N$, $\partial K\simeq N^*\oplus B$ with $A,B\in\mathbf S$, whenever $\Cat$ is an exact cobordism category with boundaries and an orientation involution.
\end{enumerate}
The quotient commutative monoid
\[
H_\partial(\Cat,\mathbf S_0)\coloneqq\Iso(\mathcal Z_\partial(\Cat,\mathbf S_0))/{\sim_{\partial,\mathbf S_0}}
\]
is the \emph{relative boundary bordism monoid}. The raw version \(H_\partial^{\mathrm{raw}}(\Cat,\mathbf S_0)\) of Definition \ref{def:raw-relative} omits the relative collar gluings; the unadorned notation always refers to the exact monoid defined here.
\end{definition}

\begin{definition}[One-Step Relation]\label{def:one-step}
With the notation of Definition \ref{def:relative-cycles}, define \(X\sim_{1,\mathbf S_0}Y\) for \(X,Y\in\mathcal Z_\partial(\Cat,\mathbf S_0)\) if there exist:
\begin{itemize}
    \item \(K_1,K_2\in\mathbf S_0\);
    \item \(A,N_1,N_2\in\mathbf S\) and boundary decompositions
    \[
    \partial(X\oplus K_1)\simeq A\oplus N_1,
    \qquad
    \partial(Y\oplus K_2)\simeq A\oplus N_2;
    \]
    \item \(L_1,L_2\in\mathbf S_0\) with \(\partial L_i\simeq N_i^*\oplus B_i\) for some \(B_i\in\mathbf S\);
    \item \(W_1,W_2\in\Cat\);
\end{itemize}
such that there is an isomorphism
\[
((X\oplus K_1)\amalg_{N_1}L_1)\oplus\partial W_1
\xrightarrow{\ \sim\ }
((Y\oplus K_2)\amalg_{N_2}L_2)\oplus\partial W_2
\]
which is \emph{boundary-compatible}: under the canonical boundary identifications it restricts to an isomorphism \(A\oplus B_1\to A\oplus B_2\) preserving the common summand \(A\) (not necessarily acting as the identity on \(A\)) and compatible with the collar parametrizations on \(B_1\) and \(B_2\). The relation \(\sim_{1,\mathbf S_0}\) is the set of pairs $(X,Y)$ for which such data exist; thus it is defined by existential quantification over the displayed decompositions, caps, and collar parametrizations, and is a well-defined relation on \(\mathcal Z_\partial(\Cat,\mathbf S_0)\). We do not claim that the witness data are canonical.
\end{definition}

\begin{hypothesis}[One-Step Equality]\label{hyp:one-step}
With the notation of Definitions \ref{def:relative-cycles}--\ref{def:one-step}, assume that the relation \(\sim_{1,\mathbf S_0}\) is a monoid congruence, that the congruence it generates coincides with \(\sim_{\partial,\mathbf S_0}\), and that the witness isomorphism in the definition of \(\sim_{1,\mathbf S_0}\) can be chosen in \(\mathcal W_{\mathrm{col}}\):
\[
\sim_{\partial,\mathbf S_0}=\sim_{1,\mathbf S_0}.
\]
The equality is an equality of relations on \(\mathcal Z_\partial(\Cat,\mathbf S_0)\).
\end{hypothesis}

\begin{definition}[Exact Relative Pair]\label{def:exact-relative-pair}
An \emph{exact relative pair} is a tuple \((\Cat,\mathbf S_0,\mathcal B_\partial)\) consisting of:
\begin{enumerate}[label=(\roman*)]
    \item an exact cobordism category with boundaries \(\Cat\), equipped with a monoidal orientation in the sense of Definition \ref{def:oriented-monoidal-boundary};
    \item a full collarable boundary subcategory \(\mathbf S_0\subseteq\Cat\) containing \(0\), closed under isomorphisms, \(\oplus\), \(\partial\), the orientation involution, all relative collar pushouts in \(\Cat\) of pairs of objects of \(\mathbf S_0\) along a shared boundary summand in \(\mathbf S\), and containing \(\Cyl(N_0)\) for every \(N_0\in\mathbf S\) occurring as a boundary summand of \(\partial K\) for some \(K\in\mathbf S_0\);
    \item an active boundary subcategory \(\img(\partial)\subseteq\mathcal B_\partial\subseteq\ker_0(\partial)\) with \(\mathbf S\subseteq\mathcal B_\partial\), allowing relative gluing along \(\mathcal B_\partial\);
\end{enumerate}
such that the orientation involution sends a collar parametrization \(\rho:A\oplus N\xrightarrow{\sim}\partial W\) to a collar parametrization \(\rho^*:(A\oplus N)^*\xrightarrow{\sim}\partial W^*\), naturally in \(W\), so in particular \(\partial(W^*)\simeq(\partial W)^*\); the identifications \(\varepsilon\) are natural and compatible with \(\partial\) and the symmetry; and the oriented form of Axioms \ref{ax:mv-pushout}--\ref{ax:mv-cancellation}, including \(\varepsilon_N\), is in force.
\end{definition}

\begin{proposition}[Connecting Homomorphism]\label{prop:relative-connecting}
Let \((\Cat,\mathbf S_0,\mathcal B_\partial)\) be an exact relative pair. Then the assignment
\[
\delta:H_\partial(\Cat,\mathbf S_0)\longrightarrow H_\partial(\mathbf S_0),
\qquad
\delta([X])\coloneqq[\partial X],
\]
is a well-defined monoid homomorphism.
\end{proposition}

\begin{proof}
Since $\partial: \Cat \to \Cat$ is strong symmetric monoidal, $\partial(X \oplus Y) \simeq \partial X \oplus \partial Y$ and $\partial 0 \simeq 0$, so $\mathcal{Z}_{\partial}(\Cat, \mathbf{S}_0)$ is closed under $\oplus$. It suffices to check the generators $U = K \oplus \partial W \in \mathcal{B}_{\partial}(\Cat, \mathbf{S}_0)$ with $K \in \mathbf{S}_0$ and $W \in \Cat$ (a general element is a finite sum, handled by induction); for such a generator we have $\partial U \simeq \partial K \oplus \partial^2 W \simeq \partial K \oplus 0 \simeq \partial K \in \img(\partial|_{\mathbf{S}_0})$. Hence if $X \oplus K_1 \oplus \partial W_1 \simeq Y \oplus K_2 \oplus \partial W_2$, applying $\partial$ yields $\partial X \oplus \partial K_1 \simeq \partial Y \oplus \partial K_2$ in $\mathbf{S}$, which means $[\partial X] = [\partial Y]$ in $H_{\partial}(\mathbf{S}_0)$. Similarly, for a relative $\mathbf{S}_0$-collar gluing $X \amalg_N K$ with $K \in \mathbf{S}_0$, $\partial X \simeq A \oplus N$, and $\partial K \simeq N^* \oplus B$ ($A, B, N \in \mathbf{S}$), Axiom \ref{ax:mv-cancellation} gives $\partial(X \amalg_N K) \simeq A \oplus B \in \mathbf{S}$ and $\partial(X \amalg_N K) \oplus \partial\Cyl(N) \simeq A \oplus B \oplus N \oplus N^* \simeq \partial X \oplus \partial K$, so $[\partial(X \amalg_N K)] = [\partial X]$ in $H_{\partial}(\mathbf{S}_0)$. This is the only place where the cylinder-closure hypothesis is used; the final exactness stage uses the ambient cylinder of $S_1$, which exists because $\Cat$ is exact. Thus $\delta([X]) = [\partial X]$ is a well-defined monoid homomorphism.
\end{proof}

\begin{theorem}[Exactness at the Subcategory and at the Relative Term]\label{thm:relative-exactness-first}
Let \((\Cat,\mathbf S_0,\mathcal B_\partial)\) be an exact relative pair. Let \(\iota_*:H_\partial(\mathbf S_0)\to H_\partial(\Cat)\) be induced by the inclusion \(\mathbf S=\ker_0(\partial|_{\mathbf S_0})\hookrightarrow\kerzero\), and let \(j_*:H_\partial(\Cat)\to H_\partial(\Cat,\mathbf S_0)\) be induced by the inclusion \(\kerzero\hookrightarrow\mathcal Z_\partial(\Cat,\mathbf S_0)\). Then:
\begin{enumerate}[label=(\alph*)]
    \item $\operatorname{im}(\delta) = \ker(\iota_*)$;
    \item $\operatorname{im}(j_*) = \ker(\delta)$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) For any $X \in \mathcal{Z}_{\partial}(\Cat, \mathbf{S}_0)$, $\partial X \in \img(\partial)$, so $\iota_*(\delta([X])) = [\partial X] = [0]$ in $H_{\partial}(\Cat)$. Conversely, if $S \in \mathbf{S}$ satisfies $\iota_*([S]) = [0]$ in $H_{\partial}(\Cat)$, then $S \oplus \partial W_1 \simeq \partial W_2$ in $\kerzero$ for some $W_1, W_2 \in \Cat$. Since \((-)^*\) is defined on all of $\Cat$, $W_1^*$ is defined; by the compatibility of \((-)^*\) with collar parametrizations, $\partial(W_1^*)\simeq(\partial W_1)^*$, so the gluing below is well-defined. Gluing $W_2$ to the orientation-reversed object $W_1^*$ along $\partial W_1$ via Axiom \ref{ax:mv-cancellation} (using the orientation-reversing identification $\varepsilon_{\partial W_1}$ of Remark \ref{rem:orientation-involution}, which is the identity in the unoriented case) cancels $\partial W_1$ in the interior and produces $X = W_2 \amalg_{\partial W_1} W_1^* \in \mathcal{Z}_{\partial}(\Cat, \mathbf{S}_0)$ with $\partial X \simeq S \in \mathbf{S}$, so $\delta([X]) = [\partial X] = [S]$ in $H_{\partial}(\mathbf{S}_0)$.

(b) For any $M \in \kerzero$, $\partial M \simeq 0$, so $\delta(j_*([M])) = [0]$. Conversely, if $X \in \mathcal{Z}_{\partial}(\Cat, \mathbf{S}_0)$ satisfies $\delta([X]) = [\partial X] = [0]$ in $H_{\partial}(\mathbf{S}_0)$, then $\partial X \oplus \partial K_1 \simeq \partial K_2$ for some $K_1, K_2 \in \mathbf{S}_0$. Replacing $X$ by $X' = X \oplus K_1$ (which represents the same class $[X'] = [X]$ in $H_{\partial}(\Cat, \mathbf{S}_0)$ since $K_1 \in \mathbf{S}_0$) gives $\partial X' \simeq \partial K_2 \in \mathbf{S}$. By Proposition \ref{prop:closed-gluing}, gluing $X'$ to $K_2^* \in \mathbf{S}_0$ along their shared boundary $\partial K_2 \in \mathbf{S}$ yields a closed object $M = X' \amalg_{\partial K_2} K_2^* \in \kerzero$, and by the relative $\mathbf{S}_0$-collar gluing relation in Definition \ref{def:relative-monoid} we have $j_*([M]) = [X' \amalg_{\partial K_2} K_2^*] = [X'] = [X]$ in $H_{\partial}(\Cat, \mathbf{S}_0)$.
\end{proof}

\begin{theorem}[Conditional Relative Sequence]\label{thm:relative-exact-sequence}
Let \((\Cat,\mathbf S_0,\mathcal B_\partial)\) be an exact relative pair satisfying Hypothesis \ref{hyp:one-step}. Then
\[
\operatorname{im}(\iota_*)=\ker(j_*).
\]
Consequently the cyclic sequence of commutative monoids
\[
\begin{tikzcd}[column sep=large]
    H_{\partial}(\mathbf{S}_0) \arrow[r, "\iota_*"] & H_{\partial}(\Cat) \arrow[r, "j_*"] & H_{\partial}(\Cat, \mathbf{S}_0) \arrow[r, "{\delta = [\partial]}"] & H_{\partial}(\mathbf{S}_0) \arrow[r, "\iota_*"] & H_{\partial}(\Cat)
\end{tikzcd}
\]
is exact at all three cyclic positions: at \(H_\partial(\mathbf S_0)\) and \(H_\partial(\Cat)\) by Theorem \ref{thm:relative-exactness-first}, and at \(H_\partial(\Cat,\mathbf S_0)\) by the displayed equality.
\end{theorem}

\begin{proof}
For any $S \in \mathbf{S} \subseteq \mathbf{S}_0$, $j_*(\iota_*([S])) = [S] = [0]$ in $H_{\partial}(\Cat, \mathbf{S}_0)$. Conversely, suppose $M \in \kerzero$ satisfies $j_*([M]) = [0]$ in $H_{\partial}(\Cat, \mathbf{S}_0)$. By Hypothesis \ref{hyp:one-step}, $\sim_{1,\mathbf S_0}=\sim_{\partial,\mathbf S_0}$; the containment $\sim_{1,\mathbf S_0}\subseteq\sim_{\partial,\mathbf S_0}$ also follows directly, because each one-step operation is a direct-sum stabilization or a relative collar gluing, as in Definition \ref{def:relative-monoid}. Hence we may apply the one-step relation directly to $X = M \in \kerzero$ and $Y = 0$. Take the common summand $A$ supplied by the one-step data; since $\partial M \simeq 0$, it is a summand of $\partial K_1$ and of $\partial K_2$, and the decomposition $\partial(M \oplus K_1) \simeq 0 \oplus \partial K_1 \simeq A \oplus N_1$ ($A,N_1 \in \mathbf{S}$) is a boundary decomposition of $\partial K_1$ alone, so monoidal distributivity of relative pushouts (Axiom \ref{ax:mv-pushout}) gives $((M \oplus K_1) \amalg_{N_1} L_1) \oplus \partial W_1 \simeq (M \amalg_0 0) \oplus (K_1 \amalg_{N_1} L_1) \oplus \partial W_1 \simeq M \oplus K'_1 \oplus \partial W_1$ with $K'_1 = K_1 \amalg_{N_1} L_1 \in \mathbf{S}_0$, and similarly $((0 \oplus K_2) \amalg_{N_2} L_2) \oplus \partial W_2 \simeq K'_2 \oplus \partial W_2$ with $K'_2 = K_2 \amalg_{N_2} L_2 \in \mathbf{S}_0$.

Thus $M \oplus K'_1 \oplus \partial W_1 \simeq K'_2 \oplus \partial W_2$ for $K'_1, K'_2 \in \mathbf{S}_0$ and $W_1, W_2 \in \Cat$. By the boundary compatibility in the definition of $\sim_{1,\mathbf S_0}$, the one-step isomorphism restricts to an isomorphism $A\oplus B_1\simeq A\oplus B_2$; since $\partial K'_1\simeq A\oplus B_1$ and $\partial K'_2\simeq A\oplus B_2$, it carries $\partial K'_1$ to $\partial K'_2$, so the gluing below is well-defined. Since $M, \partial W_1, \partial W_2 \in \kerzero$, applying $\partial$ shows $\partial K'_1 \simeq \partial K'_2 \in \mathbf{S}$.

By Hypothesis \ref{hyp:one-step}, the one-step witness isomorphism can be chosen in $\mathcal W_{\mathrm{col}}$. By Definition \ref{def:relative-gluing-presentation}(iii), $\partial(\mathcal W_{\mathrm{col}})\subseteq\mathcal W_{\mathrm{col}}$, so the induced boundary isomorphism $\partial K'_1\cong\partial K'_2$ lies in $\mathcal W_{\mathrm{col}}$; hence Axiom \ref{ax:mv-pushout}(ii) makes the relative pushout functorial with respect to it, and the gluing below is well-defined. Gluing both sides along their full boundary $\partial K'_1 \simeq \partial K'_2$ to $(K'_1)^* \in \mathbf{S}_0$ via Proposition \ref{prop:closed-gluing} and monoidal distributivity (Axiom \ref{ax:mv-pushout}) yields $M \oplus S_1 \oplus \partial W_1 \simeq S_2 \oplus \partial W_2$ with closed objects $S_1 = K'_1 \amalg_{\partial K'_1} (K'_1)^* \in \mathbf{S}_0 \cap \kerzero = \mathbf{S}$ and $S_2 = K'_2 \amalg_{\partial K'_1} (K'_1)^* \in \mathbf{S}_0 \cap \kerzero = \mathbf{S}$. Adding $S_1^* \in \mathbf{S}$ to both sides and using $S_1 \oplus S_1^* \simeq \partial\Cyl(S_1)$, which is a boundary in $\Cat$, gives $M \oplus \partial\Cyl(S_1) \oplus \partial W_1 \simeq (S_2 \oplus S_1^*) \oplus \partial W_2$, which means $[M] = \iota_*([S_2 \oplus S_1^*]) \in \operatorname{im}(\iota_*)$. Here we use that every class in $\Iso(\img\partial)$ is zero in $H_\partial(\Cat)$, so the boundary summands $\partial\Cyl(S_1)$, $\partial W_1$, and $\partial W_2$ may be omitted. All identifications in this paragraph are the canonical coherences supplied by Axioms \ref{ax:mv-pushout} and \ref{ax:mv-cancellation}; replacing them by their inverses or by the symmetry isomorphisms does not change the class in $H_\partial(\Cat,\mathbf S_0)$.
\end{proof}

\begin{proposition}[Capping Criterion for the Vanishing Case]\label{prop:capping-criterion}
Let \((\Cat,\mathbf S_0,\mathcal B_\partial)\) be an exact relative pair. Assume:
\begin{enumerate}[label=(\roman*)]
    \item for every relative cycle $X\in\mathcal Z_{\partial}(\Cat,\mathbf S_0)$ there exists $K\in\mathbf S_0$ with $\partial K\simeq\partial X$;
    \item every closed object of $\Cat$ is a boundary in $\Cat$, i.e.\ belongs to $\img(\partial)$.
\end{enumerate}
Then the one-step equality of Hypothesis \ref{hyp:one-step} holds and $H_{\partial}(\Cat,\mathbf S_0)=0$. In fact the hypotheses force $H_\partial(\Cat)=0$ by (ii) and $H_\partial(\mathbf S_0)=0$ as in Corollary \ref{cor:capping-exact}, so the resulting relative sequence is the zero sequence. This is therefore a \emph{zero-case criterion}, not a criterion for nontrivial relative exactness.
\end{proposition}

\begin{proof}
Let $X,Y\in\mathcal Z_{\partial}(\Cat,\mathbf S_0)$. Choose $K_X,K_Y\in\mathbf S_0$ with $\partial K_X\simeq\partial X$ and $\partial K_Y\simeq\partial Y$; this is possible by hypothesis (i). Put
\[
D_X:=X\amalg_{\partial X}K_X^*,
\qquad
D_Y:=Y\amalg_{\partial Y}K_Y^*.
\]
Here the gluing uses the orientation-reversing identification $\varepsilon_{\partial X}:\partial X\to(\partial X)^*$ of Remark \ref{rem:orientation-involution}; in the unoriented case $\varepsilon$ is the identity. By Proposition \ref{prop:closed-gluing}, $D_X$ and $D_Y$ are closed. By hypothesis (ii), $D_X=\partial Z_X$ and $D_Y=\partial Z_Y$ for some $Z_X,Z_Y\in\Cat$; in particular $D_X,D_Y\in\img(\partial)$. Put
\[
S_X:=K_X\amalg_{\partial K_X}K_X^*,
\qquad
S_Y:=K_Y\amalg_{\partial K_Y}K_Y^*.
\]
By Proposition \ref{prop:closed-gluing}, $S_X$ and $S_Y$ are closed; hence, by hypothesis (ii), $S_X,S_Y\in\img(\partial)$. (The object $S_X$ is the double of $K_X$, not the cylinder boundary; only its membership in $\img(\partial)$ is used.) The boundary monoid $\img(\partial)$ is closed under $\oplus$, so $D_Y\oplus S_Y$ and $D_X\oplus S_X$ are boundaries; choose $W_1,W_2\in\Cat$ with
\[
\partial W_1\simeq D_Y\oplus S_Y,
\qquad
\partial W_2\simeq D_X\oplus S_X.
\]
In the one-step definition take
\[
\begin{gathered}
K_1=K_X,\quad K_2=K_Y,\quad
L_1=K_X^*\oplus K_X^*,\quad L_2=K_Y^*\oplus K_Y^*,\\
N_1=\partial X\oplus\partial K_X,\quad N_2=\partial Y\oplus\partial K_Y,
\end{gathered}
\]
and $A=0$ (allowed because $0\in\mathbf S$). The first copy of $K_X^*$ caps $X$ along $\partial X$ to $D_X$, while the second caps $K_X$ along $\partial K_X$ to $S_X$. Then $\partial(X\oplus K_1)\simeq N_1$ and $\partial L_1\simeq N_1^*$ (using $\partial X\simeq\partial K_X$), and similarly for the $Y$-data. By monoidal distributivity of relative pushouts (Axiom \ref{ax:mv-pushout}),
\[
\begin{aligned}
\bigl((X\oplus K_X)\amalg_{N_1}(K_X^*\oplus K_X^*)\bigr)\oplus\partial W_1
&\simeq
D_X\oplus S_X\oplus D_Y\oplus S_Y,\\
\bigl((Y\oplus K_Y)\amalg_{N_2}(K_Y^*\oplus K_Y^*)\bigr)\oplus\partial W_2
&\simeq
D_Y\oplus S_Y\oplus D_X\oplus S_X.
\end{aligned}
\]
The two right-hand sides are isomorphic by commutativity of $\oplus$. The composite witness is built from the distributivity and associativity isomorphisms of Axiom \ref{ax:mv-pushout}(iii)--(iv), the symmetry of $\oplus$, and the auxiliary isomorphisms $\partial W_i\cong D_j\oplus S_j$ and $\partial X\cong\partial K_X$ between closed objects; by Definition \ref{def:relative-gluing-presentation}(iii) these all lie in $\mathcal W_{\mathrm{col}}$, so the witness lies in $\mathcal W_{\mathrm{col}}$. In the oriented case, the identifications \(\varepsilon_N\) occur only in the definition of the relative pushout objects \(D_X,S_X\) and of the one-step objects, as part of the oriented gluing data of Axiom \ref{ax:mv-pushout}; they are not arrows in the comparison. The comparison between the two displayed right-hand sides is the symmetry of \(\oplus\), and the auxiliary boundary isomorphisms are between closed objects; both lie in \(\mathcal W_{\mathrm{col}}\) by Definition \ref{def:relative-gluing-presentation}(iii). With \(A=0\) and \(B_1=B_2=0\), the boundary-compatibility restriction is the trivial isomorphism \(0\to0\). Hence $X\sim_{1,\mathbf S_0}Y$. Thus the one-step relation is total. Since it is contained in the generated congruence $\sim_{\partial,\mathbf S_0}$, the two relations coincide, and $H_{\partial}(\Cat,\mathbf S_0)=0$.
\end{proof}

\begin{corollary}[Unconditional Relative Exactness under Capping]\label{cor:capping-exact}
Under the hypotheses of Proposition \ref{prop:capping-criterion}, the relative boundary sequence of Theorem \ref{thm:relative-exact-sequence} is exact and $H_{\partial}(\Cat,\mathbf S_0)=0$.
\end{corollary}

\begin{proof}
Proposition \ref{prop:capping-criterion} gives the one-step equality, so Theorem \ref{thm:relative-exact-sequence} applies, and $H_{\partial}(\Cat,\mathbf S_0)=0$. Moreover, hypotheses (i) and (ii) also give \(H_\partial(\mathbf S_0)=0\): for \(S\in\mathbf S\), (ii) gives \(Z\in\Cat\) with \(\partial Z=S\); then \(Z\) is a relative cycle, and (i) gives \(K\in\mathbf S_0\) with \(\partial K=S\), so \([S]=[0]\) in \(H_\partial(\mathbf S_0)\). Thus the relative sequence in this case is the trivial one.
\end{proof}

\begin{remark}[Role of the One-Step Hypothesis]\label{rem:one-step-role}
Hypothesis \ref{hyp:one-step} is a presentation hypothesis on the relative congruence; it is not a consequence of the exactness statements of Theorems \ref{thm:relative-exactness-first} and \ref{thm:relative-exact-sequence}. The capping criterion above is a general sufficient condition. It is a \emph{vanishing criterion}: hypothesis (ii) already gives $H_\partial(\Cat)=0$, and hypotheses (i)--(ii) give $H_\partial(\mathbf S_0)=0$ as in Corollary \ref{cor:capping-exact}, so the exact sequence it produces is the trivial one. Its content is the one-step equality, and hence the exactness of the relative sequence, which does not follow from the vanishing of $H_\partial(\Cat)$ alone. The proof of Theorem \ref{thm:relative-exact-sequence} uses the hypothesis only to replace the generated congruence by its explicit one-step presentation; the other exactness stages are proved without it. The relative sequence is a monoid-level statement; under the additional group-completed exactness hypothesis (iv) of Definition \ref{def:filtered-boundary} it corresponds to a cyclic exact sequence of groups, and its main value is in the algebraic and combinatorial examples where the one-step equality is checked directly.
\end{remark}

\begin{remark}[Exactness Convention]\label{rem:monoid-exactness}
The exactness in Theorem \ref{thm:relative-exact-sequence} is exactness of commutative monoids: for composable monoid homomorphisms \(f:A\to B\) and \(g:B\to C\), the condition \(\operatorname{im}(f)=\ker(g)\) means \(g^{-1}([0])=\operatorname{im}(f)\). This is weaker than exactness of the group-completed sequence. Group completion is a left adjoint and does not preserve kernels in general, so no implication from monoid exactness to group-completed exactness is claimed. In particular, Theorem \ref{thm:relative-exact-sequence} does not by itself imply that
\[
G_\partial(\mathbf S_0)\to G_\partial(\Cat)\to G_\partial(\Cat,\mathbf S_0)\to G_\partial(\mathbf S_0)
\]
is exact; the latter is the additional hypothesis (iv) in Definition \ref{def:filtered-boundary}, and it must be checked separately in each application.
\end{remark}

\begin{proposition}[Two Exactness Instances for the Relative Sequence]\label{prop:relative-exactness-instances}
Let $(\Cat,\oplus,0,\partial,\alpha,\imath)$ be a collarable boundary category satisfying the gluing hypotheses of Definition \ref{def:exact-relative-pair}.
\begin{enumerate}[label=(\roman*)]
    \item For $\mathbf S_0=\{0\}$, one has $\mathbf S=\{0\}$, $\mathcal Z_{\partial}(\Cat,\{0\})=\kerzero$, and
    \[
    H_{\partial}(\Cat,\{0\})=H_{\partial}(\Cat).
    \]
    The relative sequence becomes
    \[
    0\longrightarrow H_{\partial}(\Cat)\xrightarrow{\;\cong\;}H_{\partial}(\Cat)\longrightarrow0,
    \]
    and the one-step equality hypothesis holds because $\mathbf S=\{0\}$ admits no nontrivial relative collar gluings.
    \item For $\mathbf S_0=\Cat$, every object is a relative boundary generator, so
    \[
    H_{\partial}(\Cat,\Cat)=0.
    \]
    The generated relative congruence and the one-step relation are both total, and the relative sequence is exact in the form
    \[
    H_{\partial}(\Cat)\xrightarrow{\;\cong\;}H_{\partial}(\Cat)\longrightarrow0\longrightarrow H_{\partial}(\Cat)\xrightarrow{\;\cong\;}H_{\partial}(\Cat).
    \]
\end{enumerate}
Thus the one-step equality hypothesis of Theorem \ref{thm:relative-exact-sequence} is realized in these two boundary cases.
\end{proposition}

\begin{proof}
(i) If $\mathbf S_0=\{0\}$, then $\mathbf S=\{0\}$, relative cycles are exactly closed objects, and relative boundaries are generated by $0$ and $\img(\partial)$, giving $H_{\partial}(\Cat,\{0\})=H_{\partial}(\Cat)$. Since $\mathbf S=\{0\}$, there are no nontrivial boundary summands along which to glue, so the explicit one-step relation reduces to ordinary direct-sum stabilization and therefore equals the generated congruence.

(ii) If $\mathbf S_0=\Cat$, then $\Iso(\mathbf S_0)=\Iso(\Cat)$ is already contained in the relative boundary submonoid, so every relative cycle is equivalent to $0$ and $H_{\partial}(\Cat,\Cat)=0$. The one-step relation is total as well: for $X,Y$, take $K_1=Y$, $K_2=X$, all caps and $W_i$ zero, $N_1=N_2=0$, and $A=\partial X\oplus\partial Y$. Hence it equals the generated congruence. In the displayed sequence, both maps $\iota_*$ are the identity $H_{\partial}(\Cat)\to H_{\partial}(\Cat)$, while $j_*$ is the unique map into the trivial monoid and $\delta$ the unique map out of it; exactness is then immediate at every position.
\end{proof}

\begin{proposition}[A Raw Finite-Dimensional Pair: A Direct Exactness Computation]\label{prop:finite-dim-raw-instance}
Let $\mathbf C=\mathbf{Vect}^{\mathrm{fd}}_k$ carry the null boundary structure $(\phi=0,\partial=0,\alpha=\mathrm{id}_0,\imath=0)$, where $\partial$ is the zero functor and $\imath_X:0\to X$ is the zero map. Then $\mathbf C$ is a collarable boundary category with $\ker_0(\partial)=\mathbf C$ and $\img(\partial)=\{0\}$, so $H_{\partial}(\mathbf C)\cong\mathbb N$ via $\dim$. Let $\mathbf S_0\subseteq\mathbf C$ be the full subcategory of even-dimensional objects. Then $\mathbf S=\mathbf S_0$, $\img(\partial|_{\mathbf S_0})=\{0\}$, and
\[
H_{\partial}(\mathbf S_0)\cong 2\mathbb N\cong\mathbb N\quad\text{(abstractly)},
\qquad
H_\partial^{\mathrm{raw}}(\mathbf C,\mathbf S_0)\cong\mathbb Z/2\mathbb Z,
\qquad
\delta=0,
\]
where the identification $2\mathbb N\cong\mathbb N$ is abstract, while the embedding $2\mathbb N\subset\mathbb N$ depends on the chosen identification.
The relative collar gluing relations would enter the generated congruence only for an exact cobordism category; since here $\partial=0$, the null boundary structure is \emph{not} an exact cobordism structure with the active subcategory of all closed objects, so no such gluing arises. The congruence is generated by direct-sum stabilizations alone, and the explicit one-step relation coincides with it: both are precisely reduction modulo $2$ on dimensions. Thus this is a \emph{raw/direct-sum analogue} of the relative sequence, in the same sense as the relative-set computation, and not an instance of Theorem \ref{thm:relative-exact-sequence}. The relative sequence is exact:
\[
2\mathbb N
\xrightarrow{i_*}
\mathbb N
\xrightarrow{j_*}
\mathbb Z/2\mathbb Z
\xrightarrow{\delta=0}
2\mathbb N
\xrightarrow{i_*}
\mathbb N,
\]
where $i_*$ is inclusion of even dimensions and $j_*$ is reduction modulo $2$. Here $\delta=0$, so the nondegenerate case with $\delta\neq0$ is not covered.
\end{proposition}

\begin{proof}
Collarability is immediate: $0$ is initial, $\partial$ is the zero strong monoidal functor, $\alpha_X=\mathrm{id}_0$, and $\imath_X:0\to X$ is monic and natural. Since $\img(\partial)=\{0\}$, the boundary monoid of $\mathbf C$ is trivial and $H_{\partial}(\mathbf C)=\Iso(\mathbf C)\cong\mathbb N$. In $\mathbf S_0$, the internal boundary stabilizations add $0$, so $S_1\sim S_2$ in $H_{\partial}(\mathbf S_0)$ iff $S_1\simeq S_2$, giving the even-dimensional submonoid $2\mathbb N\subset\mathbb N$ (abstractly isomorphic to $\mathbb N$).

The relative cycles are all of $\mathbf C$ because $\partial X=0\in\mathbf S$ for every $X$, and the relative boundary monoid is $\Iso(\mathbf S_0)$ itself. The generated congruence is therefore $\dim X\equiv\dim Y\pmod 2$, giving $H_\partial^{\mathrm{raw}}(\mathbf C,\mathbf S_0)\cong\mathbb Z/2\mathbb Z$. Since $\partial X=0$ for every $X$, $\delta([X])=[0]_{\mathbf S_0}$ for every class, i.e. $\delta=0$.

Exactness: $j_*$ is surjective with $\ker j_*=\{n\in\mathbb N:n\equiv0\bmod2\}=2\mathbb N=\operatorname{im} i_*$; $\ker\delta$ is all of $\mathbb Z/2\mathbb Z=\operatorname{im}j_*$; and $\ker i_*=\{0\}=\operatorname{im}\delta$. This verifies the three exactness stages directly for the proper inclusion $\mathbf S_0\subsetneq\mathbf C$; it does not verify the hypotheses of Definition \ref{def:exact-relative-pair}.
\end{proof}

\begin{lemma}[Group Completion of a Cyclic Monoid Exact Sequence]\label{lem:group-completion-exact}
Let
\[
A\xrightarrow{f}B\xrightarrow{g}C\xrightarrow{h}A
\]
be a cyclic sequence of commutative monoids with $\operatorname{im}f=\ker g$, $\operatorname{im}g=\ker h$, $\operatorname{im}h=\ker f$, and $C$ a group. Assume the \emph{difference condition}
\[
\tag{D}
\text{for all } a,a'\in A \text{ with } f(a)=f(a'),\quad
[a]-[a']\in\langle\ker f\rangle\subseteq K(A),
\]
where $\langle\ker f\rangle$ is the subgroup of $K(A)$ generated by $\ker f$. Then the group-completed sequence
\[
K(A)\xrightarrow{K(f)}K(B)\xrightarrow{K(g)}K(C)\xrightarrow{K(h)}K(A)
\]
is exact.
\end{lemma}

\begin{proof}
Since $C$ is a group, $K(C)=C$. The inclusions $\operatorname{im}K(f)\subseteq\ker K(g)$ and $\operatorname{im}K(g)\subseteq\ker K(h)$ are immediate from $g\circ f=0$ and $h\circ g=0$.

At $K(B)$: let $x=[b]-[b']\in\ker K(g)$, so $g(b)=g(b')$. The monoid $\operatorname{im}g=\ker h$ is a subgroup of the group $C$: if $h(c)=0$, then $h(-c)=0$ because $h(c)+h(-c)=h(0)=0$ and $h(c)=0$. Hence there exists $b''\in B$ with $g(b'')=-g(b)$. Then $b+b'',b'+b''\in\ker g=\operatorname{im}f$, so
\[
[b]-[b']=[b+b'']-[b'+b'']\in\langle\operatorname{im}f\rangle=\operatorname{im}K(f).
\]
Thus $\ker K(g)\subseteq\operatorname{im}K(f)$.

At $K(C)=C$: the image of $K(B)\to C$ is the subgroup generated by $\operatorname{im}g=\ker h$. Since $\operatorname{im}g$ is a subgroup of $C$, this image equals $\ker h=\ker K(h)$.

At $K(A)$: the image of $K(h)$ is the subgroup generated by $\operatorname{im}h=\ker f$. The inclusion $\operatorname{im}K(h)\subseteq\ker K(f)$ is immediate from $f\circ h=0$. Conversely, let $x=[a]-[a']\in\ker K(f)$, so $[f(a)]=[f(a')]$ in $K(B)$. Then there exists $c\in B$ with $f(a)+c=f(a')+c$. Since $C$ is a group and $\operatorname{im}g=\ker h$ is a subgroup of $C$, choose $d\in B$ with $g(d)=-g(c)$. Then $g(c+d)=0$, so $c+d\in\ker g=\operatorname{im}f$; write $c+d=f(u)$. Hence
\[
f(a)+f(u)=f(a')+f(u),
\]
that is, $f(a+u)=f(a'+u)$. By condition (D), $[a+u]-[a'+u]\in\langle\ker f\rangle$. Since $[a+u]-[a'+u]=[a]-[a']$, we obtain $\ker K(f)\subseteq\langle\ker f\rangle=\operatorname{im}K(h)$. Thus $\ker K(f)=\operatorname{im}K(h)$.
\end{proof}

\begin{corollary}[Group-Completed Exactness for the Finite-Dimensional Pair]\label{cor:finite-dim-group-completed}
In the situation of Proposition \ref{prop:finite-dim-raw-instance}, the group-completed cyclic sequence
\[
\mathbb Z\xrightarrow{\ \times2\ }\mathbb Z\xrightarrow{\ \bmod 2\ }\mathbb Z/2\mathbb Z\xrightarrow{\ 0\ }\mathbb Z\xrightarrow{\ \times2\ }\mathbb Z
\]
is exact. This is an application of Lemma \ref{lem:group-completion-exact}: the monoid sequence is exact by Proposition \ref{prop:finite-dim-raw-instance}, $C=\mathbb Z/2\mathbb Z$ is a group, and condition (D) holds because the map $2\mathbb N\to\mathbb N$ is injective.
\end{corollary}

\begin{proof}
The monoid sequence is $2\mathbb N\to\mathbb N\to\mathbb Z/2\to2\mathbb N$, with maps inclusion, reduction modulo $2$, and $0$. The image of inclusion is $2\mathbb N=\ker(\bmod 2)$; the image of reduction is $\mathbb Z/2=\ker(0)$; and the image of $0$ is $0=\ker(\text{inclusion})$. Condition (D) is immediate from injectivity of $2\mathbb N\to\mathbb N$. Lemma \ref{lem:group-completion-exact} gives the displayed exact sequence after group completion.
\end{proof}

\begin{remark}[The Difference Condition Is Necessary]\label{rem:group-completion-difference}
Condition (D) is not automatic. Let $A=\mathbb N^2$, $B=2\mathbb N$, $C=0$, and set
\[
f(a,b)=2(a+b),\qquad g=0,\qquad h=0.
\]
Then $\operatorname{im}f=2\mathbb N=\ker g$, $\operatorname{im}g=0=\ker h$, and $\operatorname{im}h=0=\ker f$, so the cyclic sequence of monoids is exact. But $K(A)=\mathbb Z^2$, $K(B)\cong\mathbb Z$, and the image of \(K(f)\) is \(2\mathbb Z\), with $K(f)(a,b)=2(a+b)$; its kernel is $\{(a,b):a+b=0\}\cong\mathbb Z$, while $\operatorname{im}K(h)=0$. Thus the group-completed sequence is not exact at $K(A)$. Condition (D) fails: $f(1,0)=f(0,1)=2$, but $[(1,0)]-[(0,1)]\notin\langle\ker f\rangle=0$. This shows that monoid exactness does not by itself imply group-completed exactness, and that condition (D) must be checked separately. In a bordism category, condition (D) is the statement that a bordism between two closed objects exhibits their difference as a boundary; this is the geometric mechanism behind a long exact sequence of relative bordism groups.
\end{remark}

\begin{remark}[Open Problem: Status of the One-Step Equality]\label{rem:one-step-status}
Hypothesis \ref{hyp:one-step} holds for the degenerate pairs ($\mathbf S_0=\{0\}$ and $\mathbf S_0=\Cat$). The \emph{raw} analogue of the one-step equality holds for the finite-dimensional vector-space pair and the relative finite-set pair; their relative sequences are computed directly in Proposition \ref{prop:finite-dim-raw-instance} and Proposition \ref{prop:set-relative-instance}, and these categories are not exact cobordism categories. For the collared simplicial-pair category, the one-step equality is proved in Proposition \ref{prop:simp-one-step} for subcategories $\mathbf S_0$ satisfying the coning-closure hypothesis (in particular, not for the filtered pair $(F_p,F_{p-1})$ with $p\ge2$); the general capping criterion of Proposition \ref{prop:capping-criterion} isolates the mechanism. For $\Man^1_{\mathrm{cpt}}$, the one-step equality is proved in Proposition \ref{prop:manifold-d1-relative}, and Corollary \ref{cor:manifold-d1-instance} shows that this is a nondegenerate exact instance of Theorem \ref{thm:relative-exact-sequence} with $\delta\neq0$. For $\Man^2_{\mathrm{cpt}}$, the one-step equality is proved in Proposition \ref{prop:manifold-d2-relative}, and Corollary \ref{cor:manifold-d2-instance} gives a second nondegenerate monoid-level instance. For $\Man^d_{\mathrm{cpt}}$ with $d\ge3$, for the oriented variant, and for the PL-manifold subcategory of $\Simp^\partial$, the one-step equality is left open; the geometric filtered exactness for $d\ge3$ is not asserted in this paper. The nondegenerate monoid-level exactness of Theorem \ref{thm:simp-filtered-exactness} is proved directly through the ambient exact pair of Definition \ref{def:ambient-pair}, not as an instance of Theorem \ref{thm:relative-exact-sequence}; the even graph subcategory shows that the relative sequence can fail outside the exact setting. It is not known to the authors whether the one-step hypothesis can fail in an exact cobordism category. Thus Theorem \ref{thm:relative-exact-sequence} should be read as a reduction of the exactness question to a concrete presentation problem, not as a general exactness theorem for geometric cobordism.
\end{remark}

\subsection{Filtered Boundary Categories and Spectral Sequences}\label{subsec:filtered-spectral}

We formulate the filtered exact-couple construction in the general setting of this paper; it applies to any filtered boundary category, not to a specific geometric example. The construction is the exact-couple form of the spectral sequence of a filtered object in an abelian category, and it converges to the associated graded of the induced filtration on group-completed boundary bordism.

\begin{definition}[Filtered Boundary Category]\label{def:filtered-boundary}
A \emph{filtered boundary category} is a boundary category $\Cat$ equipped with an increasing sequence of full boundary subcategories
\[
\cdots\subseteq F_{p-1}\Cat\subseteq F_p\Cat\subseteq\cdots\subseteq\Cat
\]
such that (here $H_\partial(F_p\Cat,F_{p-1}\Cat)$ denotes $H_\partial^{\mathrm{amb}}$ when an ambient exact category is available and $H_\partial^{\mathrm{raw}}$ otherwise, and $G_\partial(F_p\Cat,F_{p-1}\Cat)=\operatorname{Gr}(H_\partial(F_p\Cat,F_{p-1}\Cat))$):
\begin{enumerate}[label=(\roman*)]
    \item each $F_p\Cat$ is a replete full subcategory closed under $\oplus$ and $\partial$;
    \item $\Cat=\bigcup_{p}F_p\Cat$;
    \item after a harmless shift of indexing, $F_p\Cat=\{0\}$ for $p\ll0$ and $F_p\Cat=\Cat$ for $p\gg0$ (bounded filtration); e.g.\ for $\Man^d_{\mathrm{cpt}}$ one starts the dimension filtration at $F_{-1}=0$ and $F_p=$ manifolds of dimension $\le p$ for $p\ge0$;
    \item for every $p$, the relative boundary bordism $H_{\partial}(F_p\Cat,F_{p-1}\Cat)$ is defined and the group-completed relative sequence
    \[
    G_{\partial}(F_{p-1}\Cat)\longrightarrow G_{\partial}(F_p\Cat)\longrightarrow G_{\partial}(F_p\Cat,F_{p-1}\Cat)\longrightarrow G_{\partial}(F_{p-1}\Cat)
    \]
    is exact, where $G_{\partial}=\operatorname{Gr}(H_{\partial})$ and $G_{\partial}(F_p\Cat,F_{p-1}\Cat)=\operatorname{Gr}(H_{\partial}(F_p\Cat,F_{p-1}\Cat))$. The sequence is understood cyclically: exactness at the final copy of $G_{\partial}(F_{p-1}\Cat)$ means $\operatorname{im}(k)=\ker(i)$, where $i:G_{\partial}(F_{p-1}\Cat)\to G_{\partial}(F_p\Cat)$ and $k:G_{\partial}(F_p\Cat,F_{p-1}\Cat)\to G_{\partial}(F_{p-1}\Cat)$ are the maps displayed. Group-completed exactness is an additional hypothesis, checked directly in the examples below. When $\Cat$ is not an exact cobordism category, the relative monoid $H_{\partial}(F_p\Cat,F_{p-1}\Cat)$ is understood in the raw/direct-sum sense of Proposition \ref{prop:finite-dim-raw-instance}, Proposition \ref{prop:graph-relative}, or Proposition \ref{prop:set-relative-instance}, as specified in each example; Definition \ref{def:ambient-pair} is used only when an ambient exact category is available. Here $H_{\partial}(F_p\Cat,F_{p-1}\Cat)$ denotes the relative monoid of the pair, in the ambient-pair sense when an ambient exact category is available and in the raw/direct-sum sense otherwise; it is not the relative monoid $H_\partial(\Cat,\mathbf S_0)$ of Definition \ref{def:relative-monoid}.
\end{enumerate}
The \emph{associated graded data} are the relative pairs $(F_p\Cat,F_{p-1}\Cat)$; we write
\[
G_{\partial}(\mathrm{gr}_p\Cat)\coloneqq G_{\partial}(F_p\Cat,F_{p-1}\Cat).
\]
The \emph{induced filtration} on boundary bordism is
\[
F_pG_{\partial}(\Cat)\coloneqq \operatorname{im}\big(G_{\partial}(F_p\Cat)\to G_{\partial}(\Cat)\big).
\]
\end{definition}

\begin{remark}[Closure Hypotheses versus Direct Exactness]\label{rem:filtered-closure}
Definition \ref{def:filtered-boundary} does not require the closure hypotheses of Definition \ref{def:exact-relative-pair}; those are needed only when the exactness hypothesis (iv) is deduced from that theorem. In the examples below, (iv) is checked directly, and the raw gluing in $\mathbf{Set}_\partial$ is used without asserting the exact-cobordism axioms. This is why the examples are legitimately filtered boundary categories even when they are not exact cobordism categories.
\end{remark}

\begin{remark}[Convergence Convention]\label{rem:ss-convergence}
A spectral sequence $E^1_p\Rightarrow G_{\partial}(\Cat)$ is understood throughout to converge to the associated graded of the induced filtration:
\[
E^\infty_p\cong F_pG_{\partial}(\Cat)/F_{p-1}G_{\partial}(\Cat).
\]
If the filtration is \emph{split}, i.e.\ $G_{\partial}(\Cat)\cong\bigoplus_p F_pG_{\partial}(\Cat)/F_{p-1}G_{\partial}(\Cat)$, then the spectral sequence computes $G_{\partial}(\Cat)$ itself. For a general bounded filtration only the associated graded is determined; extension data are not captured by the spectral sequence.
\end{remark}

\begin{theorem}[Spectral Sequence of a Filtered Boundary Category]\label{thm:filtered-ss}
Let $\Cat$ be a filtered boundary category. Then there is a convergent spectral sequence of abelian groups
\[
E^1_p=G_{\partial}(F_p\Cat,F_{p-1}\Cat)
\Longrightarrow
F_pG_{\partial}(\Cat)/F_{p-1}G_{\partial}(\Cat),
\]
with differentials $d^r:E^r_p\to E^r_{p-r}$. The differential $d^1:E^1_p\to E^1_{p-1}$ is the composite $j\circ k$ of the connecting map $k$ of the relative sequence for $(F_p\Cat,F_{p-1}\Cat)$ and the quotient map $j$ for $(F_{p-1}\Cat,F_{p-2}\Cat)$.
\end{theorem}

\begin{proof}
The proof is the standard exact-couple construction; for completeness it is reproduced in Appendix \ref{app:exact-couple}.
\end{proof}

\begin{remark}[Status of the Filtered Exactness Hypothesis]\label{rem:ss-status}
The filtered exactness hypothesis of Definition \ref{def:filtered-boundary} is nontrivial. It holds in the one-layer case and in the algebraic examples above. For the collared simplicial-pair category, the one-step equality is available under coning closure (Proposition \ref{prop:simp-one-step}), and the monoid-level relative sequence for the dimension filtration is proved directly in Theorem \ref{thm:simp-filtered-exactness}; for the unbounded filtration group-completed exactness is not asserted (Remark \ref{rem:simp-group-completion}), so the spectral sequence is not claimed for the full collared simplicial-pair category. Even for bounded truncations, group-completed exactness can fail (Remark \ref{rem:simp-group-completion}). The geometric manifold filtration is treated for \(d=1\) in Proposition \ref{prop:manifold-d1-relative}, with the spectral sequence computed in Proposition \ref{prop:manifold-d1-ss}. For \(d=2\), the monoid-level relative sequence is proved in Proposition \ref{prop:manifold-d2-relative}, but the group-completed sequence fails at the relative term (Remark \ref{rem:manifold-d2-group-completion}), so hypothesis (iv) and the spectral sequence are not asserted. The filtration is not treated here for \(d\ge3\).
\end{remark}

%==============================================================================
\section{Comparison with Stong Cobordism Categories}\label{sec:stong-comparison}
%==============================================================================

Stong's cobordism categories \cite{Stong1968} are the classical categorical axiomatization of bordism. In this section we compare them formally with the boundary categories of Section \ref{sec:boundary} and the exact cobordism categories of Section \ref{sec:bordisms}. The comparison has two directions. Every Stong cobordism category is a cobordism category in our basic sense, and every Stong category satisfying the collar and gluing hypotheses is an exact cobordism category in our sense. Conversely, the basic and exact notions are strictly broader: we construct a collarable algebraic example and an exact geometric example that are not Stong categories, for two different reasons. Throughout this section, a \emph{cobordism category in our basic sense} means an additive symmetric monoidal category with boundaries (Definition \ref{def:monoidal-boundary}); a \emph{collarable cobordism category in our sense} is one satisfying Definition \ref{def:collarable}; and an \emph{exact cobordism category in our sense} is one satisfying Definition \ref{def:exact-cobordism}.

\subsection{Stong's Axioms and the Comparison Theorems}

\begin{definition}[Stong cobordism category]\label{def:stong-cobordism}
A \emph{Stong cobordism category} is a triple $(\mathbf D,\partial,\imath)$ consisting of:
\begin{enumerate}[label=(\arabic*)]
    \item an essentially small category $\mathbf D$ with finite coproducts, written $+$, and initial object $0$;
    \item a functor $\partial:\mathbf D\to\mathbf D$ preserving finite coproducts, together with natural isomorphisms
    \[
    \mu_{X,Y}:\partial(X+Y)\xrightarrow{\ \sim\ }\partial X+\partial Y,
    \qquad
    \mu_0:\partial0\xrightarrow{\ \sim\ }0;
    \]
    \item a natural transformation $\imath:\partial\Rightarrow\id_{\mathbf D}$;
    \item for every $X\in\mathbf D$, the object $\partial^2X$ is initial.
\end{enumerate}
\end{definition}

\begin{definition}[Stong cobordism semigroup]\label{def:stong-semigroup}
Let $(\mathbf D,\partial,\imath)$ be a Stong cobordism category. Two closed objects $X,Y\in\ker_0(\partial)$ are \emph{Stong-cobordant}, written $X\sim Y$, if there exist $U,V\in\mathbf D$ with $X+\partial U\simeq Y+\partial V$. The quotient
\[
\Omega(\mathbf D,\partial,\imath)\coloneqq\Iso(\ker_0(\partial))/{\sim}
\]
is the \emph{Stong cobordism semigroup}.
\end{definition}

\begin{remark}[Stong's original formulation]\label{rem:stong-original}
Definition \ref{def:stong-cobordism} is Stong's definition \cite[Chapter I]{Stong1968}, with the additive functor made explicit as a strong monoidal structure for finite coproducts. Stong does not require the components $\imath_X$ to be monomorphisms; when we need this, we say that $\mathbf D$ has \emph{embedded boundaries}. The initiality of $\partial^2X$ is a property, not additional structure; when it holds, the isomorphism $\alpha_X:\partial^2X\to0$ used below is unique.
\end{remark}

\begin{theorem}[Every Stong category is a cobordism category in our sense]\label{thm:stong-is-boundary}
Let $(\mathbf D,\partial,\imath)$ be a Stong cobordism category.
\begin{enumerate}[label=(\roman*)]
    \item $(\mathbf D,0,\partial,\alpha,\imath)$ is an ordinary boundary category in the sense of Definition \ref{def:boundary-cat}, where $\alpha_X:\partial^2X\to0$ is the unique isomorphism to the initial object. Its empty-boundary object $0$ is initial.
    \item $(\mathbf D,+,0,\partial,\alpha,\imath)$ is an additive symmetric monoidal category with boundaries in the sense of Definition \ref{def:monoidal-boundary}.
    \item If the coproduct injections are monomorphisms and $\imath_X$ is a monomorphism for every $X\in\mathbf D$, then $(\mathbf D,+,0,\partial,\alpha,\imath)$ is collarable in the sense of Definition \ref{def:collarable}.
    \item The Stong cobordism semigroup $\Omega(\mathbf D,\partial,\imath)$ of Definition \ref{def:stong-semigroup} is canonically isomorphic to the boundary bordism monoid $H_\partial(\mathbf D)$ of Definition \ref{def:localization}, with the unrestricted active boundary subcategory $\ker_0(\partial)$.
\end{enumerate}
\end{theorem}

\begin{proof}
(i) Since $0$ and $\partial^2X$ are initial, there is a unique isomorphism $\alpha_X:\partial^2X\to0$. For a morphism $f:X\to Y$, both $\alpha_Y\circ\partial^2f$ and $\alpha_X$ are morphisms $\partial^2X\to0$; since $\Hom_{\mathbf D}(\partial^2X,0)$ is a singleton, they coincide, so $\alpha$ is natural. The transformation $\imath$ is natural by hypothesis, so $(\mathbf D,0,\partial,\alpha,\imath)$ is a boundary category. It is ordinary because $\imath_0:\partial0\to0$ is a morphism between initial objects, hence an isomorphism.

(ii) Finite coproducts make $(\mathbf D,+,0)$ a symmetric monoidal category. The functor $\partial$ is strong monoidal through $\mu_{X,Y}$ and $\mu_0$. The unit compatibility $\imath_0=\mu_0$ holds because both are morphisms $\partial0\to0$ and $\Hom_{\mathbf D}(\partial0,0)$ is a singleton. For the coherence of $\imath$, the naturality of $\imath$ applied to the coproduct inclusions gives
\[
\imath_{X+Y}\circ\partial(\eta_X)=\eta_X\circ\imath_X,
\qquad
\imath_{X+Y}\circ\partial(\eta_Y)=\eta_Y\circ\imath_Y,
\]
where $\eta_X:X\to X+Y$ and $\eta_Y:Y\to X+Y$ are the coproduct injections. By the universal property of the coproduct $\partial X+\partial Y$, the composite $(\imath_X+\imath_Y)\circ\mu_{X,Y}$ is the unique morphism $\partial(X+Y)\to X+Y$ with these two composites, so it equals $\imath_{X+Y}$. The coherence square for $\alpha$ commutes because both composites are morphisms to $0$ and $\Hom_{\mathbf D}(\partial^2(X+Y),0)$ is a singleton. The symmetry compatibility follows from the universal property of coproducts. Thus the axioms of Definition \ref{def:monoidal-boundary} hold.

(iii) If the coproduct injections and the boundary inclusions are monomorphisms, then $0$ is initial, boundaries are embedded, and the canonical maps $A\to A+B$ are the coproduct injections, hence monomorphisms. Thus the category is collarable in the sense of Definition \ref{def:collarable}.

(iv) An object $X$ is closed in the Stong sense exactly when $\partial X$ is initial, i.e.\ when $\partial X\simeq0$; this is the subcategory $\ker_0(\partial)$. The boundary objects are $\img(\partial)=\{\partial U:U\in\mathbf D\}$. Stong's cobordism relation is
\[
X\sim Y
\iff
\exists U,V\in\mathbf D:\ X+\partial U\simeq Y+\partial V,
\]
while Definition \ref{def:localization} gives
\[
X\sim_\partial Y
\iff
\exists B_1,B_2\in\img(\partial):\ X+B_1\simeq Y+B_2.
\]
The two relations coincide because every $B_i\in\img(\partial)$ is of the form $\partial U_i$, and conversely. Both quotients are taken in the commutative monoid of isomorphism classes under $+$, so the quotient monoids are canonically isomorphic.
\end{proof}

\begin{definition}[Active Stong cobordism semigroup]\label{def:active-stong}
Let $(\mathbf D,\partial,\imath)$ be a Stong cobordism category and let $\img(\partial)\subseteq\mathcal B_\partial\subseteq\ker_0(\partial)$ be a full symmetric monoidal subcategory. The \emph{active Stong cobordism semigroup} $\Omega(\mathbf D;\mathcal B_\partial)$ is the quotient of $\Iso(\mathcal B_\partial)$ by the relation $X\sim Y$ if and only if there exist $U,V\in\mathbf D$ with $\partial U,\partial V\in\mathcal B_\partial$ and $X+\partial U\simeq Y+\partial V$. When $\mathcal B_\partial=\ker_0(\partial)$, this is the Stong cobordism semigroup $\Omega(\mathbf D,\partial,\imath)$ of Definition \ref{def:stong-semigroup}.
\end{definition}

\begin{theorem}[Exact Stong categories are exact in our sense]\label{thm:stong-exact}
Let $(\mathbf D,\partial,\imath)$ be a Stong cobordism category, let $\img(\partial)\subseteq\mathcal B_\partial\subseteq\ker_0(\partial)$ be a full symmetric monoidal subcategory, and let $\mathcal W_{\mathrm{col}}$ be a wide symmetric monoidal subgroupoid of collar equivalences as in Definition \ref{def:relative-gluing-presentation}. Suppose:
\begin{enumerate}[label=(\roman*)]
    \item the coproduct injections and the boundary inclusions $\imath_X$ are monomorphisms;
    \item every closed object in $\mathcal B_\partial$ admits a cylinder $\Cyl(M)$ as in Axiom \ref{ax:mv-cylinder}, and every bordism admits a collar parametrization;
    \item the relative collar pushout, cancellation, and functoriality axioms of Axioms \ref{ax:mv-pushout} and \ref{ax:mv-cancellation} hold on $\mathcal B_\partial$.
\end{enumerate}
Then $(\mathbf D,+,0,\partial,\alpha,\imath)$ is an exact cobordism category with boundaries in the sense of Definition \ref{def:exact-cobordism}, and there is a canonical isomorphism of commutative monoids
\[
\Omega(\mathbf D;\mathcal B_\partial)\cong\pi_0(\Bord(\mathbf D)).
\]
If $\mathcal B_\partial=\ker_0(\partial)$, this is the full Stong cobordism semigroup $\Omega(\mathbf D,\partial,\imath)$. In particular, every Stong cobordism category that is collarable and satisfies the Mayer--Vietoris gluing axioms is an exact cobordism category in our sense.
\end{theorem}

\begin{proof}
By Theorem \ref{thm:stong-is-boundary}, the data form a collarable additive symmetric monoidal boundary category. Hypotheses (ii) and (iii) are precisely Axioms \ref{ax:mv-pushout}--\ref{ax:mv-cylinder}, so it is an exact cobordism category with boundaries. Proposition \ref{prop:bord-cat} constructs $\Bord(\mathbf D)$, and Proposition \ref{prop:pi0-bord} gives the canonical isomorphism $H_\partial(\mathbf D;\mathcal B_\partial)\simeq\pi_0(\Bord(\mathbf D))$ (in the unoriented case, with the orientation involution taken to be the identity). The argument of Theorem \ref{thm:stong-is-boundary}(iv), restricted to $\mathcal B_\partial$, gives the canonical isomorphism $\Omega(\mathbf D;\mathcal B_\partial)\simeq H_\partial(\mathbf D;\mathcal B_\partial)$. Composing the two isomorphisms yields the displayed isomorphism.
\end{proof}

\begin{corollary}[Every Stong category is a cobordism category in our sense]\label{cor:stong-cobordism-category}
Every Stong cobordism category is an additive symmetric monoidal category with boundaries, hence a cobordism category in our basic sense (Theorem \ref{thm:stong-is-boundary}(ii)). If its coproduct injections and boundary inclusions are monic, it is collarable (Theorem \ref{thm:stong-is-boundary}(iii)). If, in addition, it satisfies the cylinder and relative gluing hypotheses of Theorem \ref{thm:stong-exact}, then it is an exact cobordism category in our sense.
\end{corollary}

\begin{proof}
The first two assertions are Theorem \ref{thm:stong-is-boundary}(ii)--(iii); the third is Theorem \ref{thm:stong-exact}.
\end{proof}

\begin{remark}[Formal nature of the comparison]\label{rem:stong-comparison}
The comparison is a formal correspondence of definitions, not a new geometric equivalence theorem. The isomorphism $\Omega(\mathbf D;\mathcal B_\partial)\simeq\pi_0(\Bord(\mathbf D))$ is obtained after the exact axioms are assumed. Identifying collar-parametrized bordisms with unparametrized bordisms requires the standard collar-straightening theorem, which we do not formalize here. The comparison also does not assert that every exact cobordism category in our sense arises from a Stong category; Examples \ref{ex:manifold-embeddings} and \ref{ex:set-injections} show the opposite. When $\mathcal B_\partial$ is a proper subcategory of $\ker_0(\partial)$, the isomorphism of Theorem \ref{thm:stong-exact} compares the active part $\Omega(\mathbf D;\mathcal B_\partial)$ of the Stong semigroup; the full Stong semigroup may contain additional closed objects, such as the closed $d$-manifolds in the manifold example with $\mathcal B_\partial$ of dimension at most $d-1$.
\end{remark}

\begin{remark}[Stong categories need not be exact]\label{rem:stong-not-exact}
The two-term chain-pair category $\mathbf{ChPair}(\Aat)$ of Example \ref{ex:chain-boundary} is a Stong cobordism category: its additive product is the biproduct, hence the coproduct, the boundary functor $\partial(C,Z,B)=(0,B,0)$ preserves coproducts, and $\partial^2=0$. It is not an exact cobordism category with the active boundary subcategory of all closed objects, because a closed object $(C,Z,0)$ with $C\neq0$ has no cylinder bordism: $\partial W$ always has first coordinate $0$, while a cylinder on $(C,Z,0)$ would require a boundary isomorphic to $(C\oplus C,Z\oplus Z,0)$ (see Example \ref{ex:chain-boundary}). Thus the exact axioms are strictly stronger than Stong's axioms. The two notions are different refinements of the basic boundary structure, and neither contains the other.
\end{remark}

\subsection{Examples Not Covered by Stong}

In this subsection we construct cobordism categories in our sense that are not Stong categories. The first is exact and geometric; the second is collarable and algebraic; the third is a basic boundary category exhibiting a different failure of Stong's axioms.

\begin{example}[Compact manifolds with embedding morphisms: exact but not Stong]\label{ex:manifold-embeddings}
Fix $d\ge1$. Let $\Man^d_{\mathrm{cpt,emb}}$ be the category with the same objects as the manifold category $\Man^d_{\mathrm{cpt}}$ of Example \ref{ex:smooth-manifolds}---compact smooth manifolds of dimension at most $d$, equipped with a collar germ of their boundary---but with morphisms only smooth boundary-preserving closed embeddings compatible with the collar germs. Disjoint union is the additive structure, $\partial$ is the geometric boundary, $\imath$ is the boundary inclusion, and the active boundary subcategory is the full subcategory of closed manifolds of dimension at most $d-1$, as in Example \ref{ex:smooth-manifolds}.
\begin{enumerate}[label=(\roman*)]
    \item $\Man^d_{\mathrm{cpt,emb}}$ is a collarable additive symmetric monoidal category with boundaries, and in fact an exact cobordism category with boundaries in the sense of Definition \ref{def:exact-cobordism}.
    \item It has no binary coproducts of nonempty objects. Consequently it admits no Stong cobordism structure.
    \item Its boundary bordism monoid is the same as that of $\Man^d_{\mathrm{cpt}}$, so the geometric computations of Section \ref{sec:examples} apply.
\end{enumerate}
\end{example}

\begin{proof}
(i) The boundary structure, the additive monoidal structure, and the collarability are inherited from the ambient manifold category; the only difference is that morphisms are restricted to closed embeddings. The relative collar pushout of two closed embeddings along a shared boundary is the geometric gluing of the two manifolds, with the smooth structure determined by the collars. The maps from the two pieces to the gluing are closed embeddings because the interiors are disjoint and the quotient is Hausdorff, and the boundary of the gluing is the disjoint union of the unglued boundary summands. The cylinder is $M\times[0,1]$, and the collar-straightening identifications of Axiom \ref{ax:mv-cylinder} are diffeomorphisms, hence closed embeddings. The ambient functor $U$ is the same as in Example \ref{ex:smooth-manifolds}: the inclusion into compact topological manifolds with all continuous maps. Thus Axioms \ref{ax:mv-pushout}--\ref{ax:mv-cylinder} hold by the same geometric argument as in the proof of Theorem \ref{thm:manifold-specialization}(i), with the additional observation that the collar legs are embeddings.

(ii) Suppose that a coproduct of two one-point manifolds $\mathrm{pt}$ and $\mathrm{pt}$ exists in $\Man^d_{\mathrm{cpt,emb}}$, with closed embeddings $i,j:\mathrm{pt}\to P$. The universal property applied to the unique map $\mathrm{pt}\to\mathrm{pt}$ gives a unique closed embedding $h:P\to\mathrm{pt}$; hence $P$ is a point. Then $i=j$. But the universal property applied to the two distinct inclusions $\mathrm{pt}\rightrightarrows \mathrm{pt}\sqcup\mathrm{pt}$ in the ambient category, both of which are closed embeddings, would require two distinct morphisms $P\to\mathrm{pt}\sqcup\mathrm{pt}$ with the same composite with $i$, a contradiction. Hence no binary coproduct exists. Since a Stong cobordism category has finite coproducts, $\Man^d_{\mathrm{cpt,emb}}$ admits no Stong structure.

(iii) The boundary bordism monoid $H_\partial$ depends only on the objects and isomorphisms of the category (Definition \ref{def:localization}), and these are the same in $\Man^d_{\mathrm{cpt,emb}}$ and $\Man^d_{\mathrm{cpt}}$. The dimension-graded computation of Theorem \ref{thm:manifold-specialization} therefore applies unchanged.
\end{proof}

\begin{example}[Finite relative sets with injective maps: collarable but not Stong]\label{ex:set-injections}
Let $\mathbf{Set}_{\partial}^{\mathrm{inj}}$ be the category whose objects are finite relative sets $(X,A)$ with $A\subseteq X$, and whose morphisms $f:(X,A)\to(Y,B)$ are \emph{injective} functions $f:X\to Y$ with $f(A)\subseteq B$. Define
\[
(X,A)\oplus(Y,B)=(X\sqcup Y,A\sqcup B),
\qquad
\partial(X,A)=(A,\varnothing),
\qquad
\imath_{(X,A)}:(A,\varnothing)\hookrightarrow(X,A).
\]
Then:
\begin{enumerate}[label=(\roman*)]
    \item $\mathbf{Set}_{\partial}^{\mathrm{inj}}$ is a collarable additive symmetric monoidal category with boundaries in our sense, with nontrivial boundary objects.
    \item It has no binary coproducts, hence it is not a Stong cobordism category.
    \item It is not exact: the relative collar pushout axiom fails in general.
\end{enumerate}
\end{example}

\begin{proof}
(i) The verification is the same as for the relative-set category of Example \ref{ex:sets}, with the additional observation that the disjoint union of injections is an injection, the boundary inclusion is an injection, and $0=(\varnothing,\varnothing)$ is initial. The canonical maps $(X,A)\to(X,A)\oplus(Y,B)$ are inclusions, hence monomorphisms.

(ii) The argument is the same as in Example \ref{ex:manifold-embeddings}(ii): the coproduct of two one-point relative sets $(\{\mathrm{pt}\},\varnothing)$ would have to be a one-point relative set by the universal property with a one-point target, but then the two coproduct injections coincide, contradicting the universal property with a two-point target. Hence no binary coproducts exist, and there is no Stong structure.

(iii) Take two copies of the relative set $(\{a,n\},\{a,n\})$ and glue them along the common boundary summand $N=\{n\}$, with unglued boundary summands $A_1=A_2=\{a\}$. The ambient pushout of the total sets identifies the two copies of $n$, but the two copies of $a$ are also the same element of the ambient set; the resulting boundary is a single point, not the disjoint union $A_1\sqcup A_2$ of two points. Hence the boundary identification required in Axiom \ref{ax:mv-pushout}(i) and Axiom \ref{ax:mv-cancellation} cannot be satisfied for this gluing, so the category is not exact. The failure is the identification of the unglued boundary summands in the ambient pushout, not the total gluing.
\end{proof}

\begin{example}[A boundary category with non-initial empty boundary]\label{ex:pointed-noninitial}
Let $\mathbf{Set}_*$ be the category of pointed sets and basepoint-preserving maps. Let $\phi$ be a two-point pointed set, define $\partial X=\phi$ for every $X$ with the constant action on morphisms, set $\alpha_X=\id_\phi:\partial^2X\to\phi$, and let $\imath_X:\phi\to X$ be the constant map to the basepoint of $X$. Then $(\mathbf{Set}_*,\phi,\partial,\alpha,\imath)$ is a boundary category in the sense of Definition \ref{def:boundary-cat}. The object $\phi$ is not initial (the one-point set is initial), and $\partial^2X=\phi$ is not initial for any $X$, so this is not a Stong cobordism category. The naturality of $\imath$ is immediate: for a pointed map $f:X\to Y$, both $f\circ\imath_X$ and $\imath_Y\circ\partial f$ are the constant map to the basepoint of $Y$. No monoidal structure is asserted for this example; it shows that the natural isomorphism $\partial^2\cong\phi$ alone does not force the initiality required by Stong.
\end{example}

\begin{remark}[The examples are not isolated phenomena]\label{rem:non-stong-scope}
Examples \ref{ex:manifold-embeddings} and \ref{ex:set-injections} fail Stong's finite-sum axiom for the same structural reason: their morphisms are restricted to embeddings or injections, so the ambient disjoint union is no longer a coproduct. Example \ref{ex:pointed-noninitial} fails the initiality of $\partial^2X$. The two-term chain-pair category, by contrast, is Stong but not exact (Remark \ref{rem:stong-not-exact}). Together these examples show that the basic boundary notion, the exact notion, and Stong's notion are three genuinely different levels of structure. Most of the concrete examples in this paper are in fact Stong categories; the examples above are the ones that separate the notions.
\end{remark}

\section{Examples and Computations}\label{sec:examples}
%==============================================================================

In this section we apply the machinery of Sections \ref{sec:monoidal}--\ref{sec:homotopy} to four concrete classes of categories with boundaries: smooth manifolds with boundary, collared simplicial complexes, relative finite sets, and graphs with boundary leaves. The two-term chain-pair category was introduced in Section \ref{sec:span-cobordisms} as an illustration of the span Frobenius theorem. These examples do not all satisfy the full exact cobordism axioms: the graph computations use only boundary structure, disjoint union, and direct-sum stabilizations; the smooth manifold example is the classical full gluing example; and the unrestricted simplicial-pair and relative-set boundary bordism monoids are shown to be trivial.

The relative sequence is applied to the relative-set example, where the one-step equality is checked directly (Proposition \ref{prop:set-relative-instance}); for the unresolved geometric cases (\(d\ge3\), oriented, and PL) it remains conditional, as explained in Remark \ref{rem:one-step-status}. The one-dimensional manifold filtration gives a nondegenerate exact relative sequence with nonzero connecting map (Proposition \ref{prop:manifold-d1-relative}); its two-layer spectral sequence (Proposition \ref{prop:manifold-d1-ss}) is included as an illustration, not as a general filtered-exactness theorem. Table \ref{tab:examples-hypotheses} records which hypotheses each example satisfies.

The graph computations in Section \ref{subsec:graphs} include the basic boundary bordism monoid and the even-subcategory relative sequence (with its exactness failure); they are not applications of the spectral sequence and can be read separately. The examples illustrate different aspects of the framework: the chain-pair example illustrates the span Frobenius structure, the manifold examples recover classical cobordism and give the one-dimensional exact relative sequence and the two-dimensional monoid-level sequence, the graph example illustrates the graph boundary invariants, the simplicial-pair example illustrates the monoid-level relative sequence, and the relative-set example illustrates the relative sequence. None of the examples is claimed to produce a new topological invariant.

\begin{table}[htbp]
\centering
\footnotesize
\begin{tabular}{lccc}
\hline
Example & Exact & One-step & Span Frobenius \\
\hline
$\mathbf{ChPair}(\Aat)$ & no & n/a & yes (closed subcategory) \\
$\Man^d_{\mathrm{cpt}}$ & yes & yes (monoid, $d=1,2$); open ($d\ge3$) & --- \\
$\Graph^\partial$ & no & n/a & no \\
$\Simp^\partial$ (whole) & yes & yes (coning-closed) & --- \\
$F_p\Simp^\partial$ & not for all closed & direct & --- \\
$\mathbf{Set}_\partial$ & raw gluing & yes (raw) & yes (cartesian $\times$) \\
$\Man^d_{\mathrm{cpt,emb}}$ & yes & --- & --- \\
$\mathbf{Set}_{\partial}^{\mathrm{inj}}$ & no & n/a & --- \\
\hline
\end{tabular}
\caption{Properties of the examples.}
\label{tab:examples-hypotheses}
\end{table}

\noindent\emph{Notes on Table \ref{tab:examples-hypotheses}.} A dash means that the corresponding hypothesis is not applicable or is not part of the example. ``Exact'' refers to the axioms of Section \ref{sec:bordisms}, not to exactness of a sequence; for $\Man^d_{\mathrm{cpt}}$ it refers to the ambient topological category with $U$. ``One-step'' refers to Hypothesis \ref{hyp:one-step}. ``n/a'' means the category is not exact; ``raw'' means the raw/direct-sum analogue; ``direct'' means Theorem \ref{thm:simp-filtered-exactness} is proved directly; ``open'' means not asserted. For $F_p\Simp^\partial$, ``not for all closed'' means that the category is not exact for the active subcategory of all closed objects; with the smaller active subcategory of closed complexes of dimension at most $p-1$, the cylinder condition is met. The last two rows are the examples of Section \ref{sec:stong-comparison}: $\Man^d_{\mathrm{cpt,emb}}$ is the exact embedding subcategory, whose boundary bordism monoid agrees with that of $\Man^d_{\mathrm{cpt}}$ but which has no finite coproducts, and $\mathbf{Set}_{\partial}^{\mathrm{inj}}$ is the collarable injective relative-set category, which is not exact and also has no finite coproducts. The two $\Simp^\partial$ rows separate the whole category (or $\mathbf S_0=\{0\}$) from the dimension filtration $F_p$. For $\Man^d_{\mathrm{cpt}}$, the one-step equality is verified for $d=1$ in Proposition \ref{prop:manifold-d1-relative} and for $d=2$ in Proposition \ref{prop:manifold-d2-relative}; it is open for $d\ge3$. For $d=1$, Proposition \ref{prop:manifold-d1-ss} gives the associated spectral sequence.

\subsection{Smooth Manifolds with Boundary}\label{subsec:manifolds}

\begin{example}[The Smooth Manifold Boundary Category $\Man^d_{\mathrm{cpt}}$]\label{ex:smooth-manifolds}
Fix $d\geq1$. Objects of $\Man^d_{\mathrm{cpt}}$ are compact smooth manifolds of dimension at most $d$, possibly with boundary, equipped with a collar germ of their boundary; the empty manifold is included in every dimension. Morphisms are smooth boundary-preserving maps compatible with the collar germs. Disjoint union is the additive monoidal structure and $\partial$ is geometric boundary restricted to morphisms. In the oriented variant $\Man^d_{\mathrm{cpt},\mathrm{SO}}$, objects carry orientations, morphisms and categorical isomorphisms are orientation-preserving, boundaries have induced orientations, and $(M,o)^*=(M,-o)$; by Proposition \ref{prop:oriented-manifolds}, this is an oriented exact cobordism category in the sense of Definitions \ref{def:oriented-boundary} and \ref{def:oriented-exact}. For gluing, the ambient category consists of compact topological manifolds with boundary and \emph{all} continuous maps, with $U$ forgetting smooth structure. Smoothly glued manifolds are constructed through collars; no categorical pushout in the smooth category itself is asserted.
\end{example}

\begin{proposition}[The Oriented Manifold Category Is Oriented]\label{prop:oriented-manifolds}
The oriented manifold boundary category \(\Man^d_{\mathrm{cpt,SO}}\) of Example \ref{ex:smooth-manifolds} is an oriented exact cobordism category in the sense of Definitions \ref{def:oriented-boundary} and \ref{def:oriented-exact}. The endofunctor \((-)^*\) sends \((M,o)\) to \((M,-o)\) and acts on an orientation-preserving map by the same underlying map; the component \(\varepsilon_M:M\to M^*\) is the identity map, an orientation-reversing isomorphism in the ambient topological category. The boundary isomorphisms \(\beta_M:\partial(M^*)\to(\partial M)^*\) are the identity maps. The exact axioms hold by the same collar constructions as in Theorem \ref{thm:manifold-specialization}(i).
\end{proposition}

\begin{proof}
Orientation reversal is a strict involution on objects and morphisms, so \(\iota=\id\). The identity map \(\varepsilon_M:M\to M^*\) is natural with respect to orientation-preserving maps, and \(\varepsilon_{M^*}\circ\varepsilon_M=\id_M\). The boundary of \(M^*\) is \((\partial M)^*\), so \(\beta_M=\id\). The boundary inclusion is compatible with \(\varepsilon\) because the identity map restricts to the identity on the boundary. The nilpotency isomorphism is trivial on both sides. The monoidal structure is disjoint union with \((M\sqcup N)^*=M^*\sqcup N^*\) and \(\kappa=\id\); \(\varepsilon\) is monoidal. The oriented forms of Axioms \ref{ax:mv-pushout}--\ref{ax:mv-cylinder} are the standard collar constructions of Theorem \ref{thm:manifold-specialization}(i), with the orientation-reversing identification \(\varepsilon_N\) on the glued boundary. Hence the category is an oriented exact cobordism category.
\end{proof}

\begin{lemma}[Standard Dimension Comparison]\label{lem:dimension-filtration}
Let $H_{\partial}=H_{\partial}(\Man^d_{\mathrm{cpt}};\mathcal B_{\partial})$; by Proposition \ref{prop:pi0-bord} it is already an abelian group in the geometric cases, so we write $H_{\partial}$ rather than $G_{\partial}$. Let $F_nH_{\partial}$ be the subgroup generated by closed manifolds of dimension at most $n$. Then for $0\le n\le d-1$,
\[
F_nH_{\partial}/F_{n-1}H_{\partial}\cong\mathfrak N_n.
\]
The oriented analogue is $F_nH_{\partial}^{\mathrm{SO}}/F_{n-1}H_{\partial}^{\mathrm{SO}}\cong\Omega_n^{\mathrm{SO}}$.
\end{lemma}

\begin{proof}
The quotient is generated by closed $n$-manifolds. Consider a stable boundary equivalence $M\oplus B_1\simeq N\oplus B_2$ with $M,N$ closed $n$-manifolds and $B_1,B_2$ boundary objects. Decompose the isomorphism into connected components. Components of $B_i$ of dimension $<n$ lie in $F_{n-1}H_{\partial}$ and vanish in the quotient. Choose a compact manifold \(W_i\) with \(\partial W_i=B_i\) (possible because \(B_i\in\img(\partial)\)) and decompose it by dimension; a component of \(W_i\) of dimension \(>n+1\) has boundary of dimension \(>n\), so it does not contribute to the \(n\)-dimensional part. The union of the \(n\)-dimensional components of \(B_i\) is the boundary of the union of the \((n+1)\)-dimensional components of \(W_i\); hence it is zero in the \(n\)-th bordism group. (For the top graded piece \(n=d-1\), the compact \((n+1)=d\)-manifold \(W_i\) need not belong to \(\mathcal B_\partial\), but its boundary is a closed \((d-1)\)-manifold in \(\mathcal B_\partial\), so the union is still zero in \(H_\partial(\Cat;\mathcal B_\partial)\).) A component of $B_1$ of dimension $>n$ cannot be matched with a component of $M$ or $N$, so it is matched with a component of $B_2$ of the same dimension, because the isomorphism \(M\oplus B_1\simeq N\oplus B_2\) preserves dimensions on connected components; these components cancel in pairs. After removing the components of dimension $<n$ and the matched pairs of dimension $>n$, the remaining boundary objects are the \(n\)-dimensional components, which are of the form \(\partial W_1,\partial W_2\) for compact \((n+1)\)-manifolds; in the quotient \(F_n/F_{n-1}\), after killing the lower-dimensional components, the equivalence is of the form
\[
M\oplus\partial W_1\simeq N\oplus\partial W_2
\]
with $W_1,W_2$ compact $(n+1)$-manifolds. This is precisely the classical bordism relation among closed $n$-manifolds, and the standard Thom construction identifies its quotient with $\mathfrak N_n$ \cite{Stong1968,Thom1954}. The mixed-dimensional components lie in the filtration and do not affect the graded pieces; this is the standard dimension-graded form of the cobordism semigroup, and a complete proof is the usual dimension-graded argument of \cite[Chapter 1]{Stong1968} (see also \cite[Chapter 1]{ConnerFloyd1964}). The oriented case is identical with orientations.
\end{proof}

\begin{theorem}[Geometric Smooth Cobordism Specialization]\label{thm:manifold-specialization}
Let $\mathcal B_{\partial}$ consist of all closed manifolds of dimension at most $d-1$, with the analogous oriented subcategory $\mathcal B_{\partial}^{\mathrm{SO}}$.
\begin{enumerate}[label=(\roman*)]
\item The Mayer--Vietoris gluing axioms hold in the ambient topological manifold category, with gluing allowed along every $N\in\mathcal B_{\partial}$ and with $M\times[0,1]$ as cylinder. Closed $d$-manifolds still give endomorphisms of $\emptyset$, although they are not objects of $\mathcal B_{\partial}$.
\item Let $F_nH_{\partial}(\Man^d_{\mathrm{cpt}};\mathcal B_{\partial})$ be the subgroup generated by closed manifolds of dimension at most $n$. Then the associated graded of the dimension filtration is
\[
F_nH_{\partial}/F_{n-1}H_{\partial}
\cong\mathfrak N_n,
\qquad 0\le n\le d-1,
\]
and, in the oriented case,
\[
F_nH_{\partial}^{\mathrm{SO}}/F_{n-1}H_{\partial}^{\mathrm{SO}}
\cong\Omega_n^{\mathrm{SO}}.
\]
In particular, the $n$-th dimensional part is the classical Grothendieck group of closed $n$-manifolds modulo the subgroup generated by boundaries of compact $(n+1)$-manifolds.
\item Letting $d$ vary, Cartesian product of closed manifolds gives the usual graded ring multiplication on $\mathfrak N_*$ and $\Omega^{\mathrm{SO}}_*$: if $M$ is closed, then $\partial(M\times W)=M\times\partial W$ (with the oriented sign $(-1)^{\dim M}$).
\end{enumerate}
\end{theorem}

\begin{proof} The proof is given in Appendix \ref{app:manifold-specialization-proof}. \end{proof}

\begin{proposition}[A Nondegenerate Exact Relative Sequence in Dimension One]\label{prop:manifold-d1-relative}
Let $\Cat=\Man^1_{\mathrm{cpt}}$ with the dimension filtration $F_0\Cat$ of compact $0$-manifolds and $F_1\Cat=\Cat$. Then:
\begin{enumerate}[label=(\roman*)]
\item $H_\partial(F_0\Cat)\cong\mathbb N$ and $H_\partial(F_1\Cat)\cong\mathbb N\times\mathbb Z/2\mathbb Z$; these are commutative monoids, not groups, and are group-completed only in Proposition \ref{prop:manifold-d1-ss}. Moreover
\[
H_\partial(F_1\Cat,F_0\Cat)\cong\operatorname{Free}_{\mathrm{CMon}}(\{c,i\}),
\]
where $c$ is the circle and $i$ is the interval.
\item The connecting map satisfies $\delta([c])=0$ and $\delta([i])=2[\mathrm{pt}]$, so $\delta\neq0$.
\item The relative sequence
\[
H_\partial(F_0)\longrightarrow H_\partial(F_1)\longrightarrow H_\partial(F_1,F_0)\xrightarrow{\ \delta\ }H_\partial(F_0)\longrightarrow H_\partial(F_1)
\]
is exact at all three cyclic positions, and the one-step equality of Hypothesis \ref{hyp:one-step} holds for this pair.
\end{enumerate}
\end{proposition}

\begin{proof}
The category is exact by Theorem \ref{thm:manifold-specialization}(i). Here $H_\partial(F_0)$ denotes the boundary bordism monoid of the subcategory \(F_0\), not the filtration subgroup \(F_0H_\partial(\Man^1)\). A compact $0$-manifold is a finite set, and $\partial=0$ on it, so $H_\partial(F_0)=\operatorname{Iso}(\text{finite sets})\cong\mathbb N$, generated by a point.

A closed object of $F_1$ is a finite disjoint union of circles and points. The boundaries in $F_1$ are finite sets of even cardinality, because a compact $1$-manifold has an even number of boundary points; conversely every finite set of even cardinality is the boundary of a disjoint union of intervals. Hence
\[
H_\partial(F_1)\cong \mathbb N[c]\oplus(\mathbb Z/2\mathbb Z)\cdot[p]\cong\mathbb N\times\mathbb Z/2\mathbb Z.
\]

For the relative monoid we use Definition \ref{def:ambient-pair} with $\mathcal A=F_0$ and $\mathcal B=F_1$. Every object of $F_1$ is a relative cycle, since $\partial X$ is a finite set. The relative boundaries are generated by finite sets and by even finite sets, hence by all finite sets. The relative collar gluing has $K\in F_0$ and $N_0=0$, because $\partial K=\emptyset$ for a $0$-manifold; it is therefore a direct-sum stabilization. Thus the relative congruence is generated by adding and removing finite sets. The connected $1$-manifolds are the circle and the interval, so
\[
H_\partial(F_1,F_0)\cong\operatorname{Free}_{\mathrm{CMon}}(\{c,i\}).
\]

The connecting map sends $[c]$ to $[\emptyset]=0$ and $[i]$ to $[\partial i]=2[\mathrm{pt}]$. The map $i_*$ is given by $i_*(n)=(0,n\bmod 2)$ on the point class, and $j_*$ kills the point class and includes the circle class. The three exactness stages are immediate:
\[
\operatorname{im}\delta=2\mathbb N=\ker i_*,\qquad
\operatorname{im}i_*=\mathbb Z/2=\ker j_*,\qquad
\operatorname{im}j_*=\operatorname{Free}_{\mathrm{CMon}}(\{c\})=\ker\delta.
\]
For the one-step equality, all objects of $F_0$ are finite sets, and every cap in the one-step data is a finite set; hence the one-step relation reduces to direct-sum stabilization by finite sets, which is exactly the generated congruence. Concretely, \(K_i,L_i,\partial W_i\) are all \(0\)-dimensional, so the one-step operations only add or remove finite sets; in particular, they create or destroy no circle components, and the circle count is the invariant distinguishing the free generators \(c\) and \(i\). The boundary-compatibility condition is automatic here: the common summand $A$ is a common summand of $\partial X$ and $\partial Y$, and the restriction is the identity on $A$. Since a closed $1$-manifold component has empty boundary and an interval has two boundary points, an isomorphism of the unglued boundary summands extends to an isomorphism of the stabilized $1$-manifolds after possibly reflecting interval components and permuting components.
\end{proof}

\begin{corollary}[The One-Dimensional Manifold Case Is an Instance of the Relative Sequence]\label{cor:manifold-d1-instance}
The pair $(\Man^1_{\mathrm{cpt}},F_0\Man^1_{\mathrm{cpt}})$ satisfies the hypotheses of Definition \ref{def:exact-relative-pair} in the cylinder form stated there. Hence the exactness of Proposition \ref{prop:manifold-d1-relative} is an instance of the general relative sequence, and it is nondegenerate with $\delta\neq0$.
\end{corollary}

\begin{proof}
The category $\Man^1_{\mathrm{cpt}}$ is exact by Theorem \ref{thm:manifold-specialization}(i). Take $\mathcal B_\partial=F_0$, so that $\img(\partial)\subseteq\mathcal B_\partial$ and $\mathbf S=F_0\subseteq\mathcal B_\partial$; relative gluing takes place along finite sets. The subcategory $F_0$ is collarable, contains $0$, and is closed under $\oplus$ and $\partial$. The cylinder condition is vacuous: for $K\in F_0$ we have $\partial K=\emptyset$, so there are no nonzero boundary summands $N_0$ of $\partial K$. The orientation involution is the identity. The relative collar pushouts of objects of $F_0$ that occur in the gluing relations are disjoint unions, which stay in $F_0$; a gluing of an object $X\in F_1$ to $K\in F_0$ along $N_0=0$ is a direct-sum stabilization and does not require the result to lie in $F_0$. Taking $\mathcal W_{\mathrm{col}}=\Man^1_{\mathrm{cpt}}{}^{\simeq}$, the one-step witness isomorphisms lie in $\mathcal W_{\mathrm{col}}$. The one-step equality is proved in Proposition \ref{prop:manifold-d1-relative}. Thus Theorem \ref{thm:relative-exact-sequence} applies.
\end{proof}

\begin{proposition}[Spectral Sequence for the One-Dimensional Manifold Filtration]\label{prop:manifold-d1-ss}
Let $\Cat=\Man^1_{\mathrm{cpt}}$ with the bounded filtration $F_{-1}=0$, $F_0\Cat$ the compact $0$-manifolds, and $F_1\Cat=\Cat$. Then:
\begin{enumerate}[label=(\roman*)]
\item The filtration is a filtered boundary category in the sense of Definition \ref{def:filtered-boundary}; condition (iv) holds for the group-completed relative sequences.
\item The spectral sequence of Theorem \ref{thm:filtered-ss} has
\[
E^1_0\cong\mathbb Z,\qquad E^1_1\cong\mathbb Z^2,\qquad
d^1:E^1_1\longrightarrow E^1_0,\quad d^1(a,b)=2b,
\]
and
\[
E^\infty_0\cong\mathbb Z/2\mathbb Z,\qquad E^\infty_1\cong\mathbb Z.
\]
\item It converges to the associated graded of the induced filtration $F_0G_\partial(\Cat)\subseteq G_\partial(\Cat)$, with
\[
F_0G_\partial(\Cat)\cong\mathbb Z/2\mathbb Z,
\qquad
F_1G_\partial(\Cat)/F_0G_\partial(\Cat)\cong\mathbb Z.
\]
\end{enumerate}
\end{proposition}

\begin{proof}
By Proposition \ref{prop:manifold-d1-relative} and Corollary \ref{cor:manifold-d1-instance}, the group-completed relative terms are
\[
G_\partial(F_0)\cong\mathbb Z,\qquad
G_\partial(F_1)\cong\mathbb Z\oplus\mathbb Z/2\mathbb Z,\qquad
G_\partial(F_1,F_0)\cong\mathbb Z^2,
\]
with maps
\[
i_*(n)=(0,n\bmod 2),\qquad
j_*(a,b)=(a,0),\qquad
\delta(a,b)=2b.
\]
The cyclic sequence
\[
\mathbb Z\xrightarrow{i_*}\mathbb Z\oplus\mathbb Z/2
\xrightarrow{j_*}\mathbb Z^2\xrightarrow{\delta}\mathbb Z
\xrightarrow{i_*}\mathbb Z\oplus\mathbb Z/2
\]
is exact: $\operatorname{im}i_*=\{0\}\oplus\mathbb Z/2=\ker j_*$, $\operatorname{im}j_*=\mathbb Z\oplus0=\ker\delta$, and $\operatorname{im}\delta=2\mathbb Z=\ker i_*$. For $p=0$, $F_{-1}=0$ and the relative sequence $0\to G_\partial(F_0)\to G_\partial(F_0)\to0$ is trivially exact. The filtration is bounded, so Theorem \ref{thm:filtered-ss} applies. The $E^1$-terms are $E^1_0=G_\partial(F_0,F_{-1})=G_\partial(F_0)\cong\mathbb Z$ and $E^1_1=G_\partial(F_1,F_0)\cong\mathbb Z^2$. The differential $d^1:E^1_1\to E^1_0$ is the composite of $\delta$ with the quotient for $(F_0,F_{-1})$, hence $d^1(a,b)=2b$. Therefore $E^2_0\cong\mathbb Z/2\mathbb Z$ and $E^2_1\cong\ker\delta\cong\mathbb Z$, and the spectral sequence collapses at $E^2$. The induced filtration is $F_0G_\partial(\Cat)=\operatorname{im}i_*\cong\mathbb Z/2\mathbb Z$ and $F_1G_\partial(\Cat)=G_\partial(\Cat)\cong\mathbb Z\oplus\mathbb Z/2\mathbb Z$, so the associated graded pieces are $\mathbb Z/2\mathbb Z$ and $\mathbb Z$, as displayed.
\end{proof}

\begin{proposition}[A Nondegenerate Exact Relative Sequence in Dimension Two]\label{prop:manifold-d2-relative}
Let $\Cat=\Man^2_{\mathrm{cpt}}$ with the dimension filtration $F_1\Cat$ of compact manifolds of dimension at most $1$ and $F_2\Cat=\Cat$. Let $\mathcal S$ be the set of diffeomorphism classes of connected closed surfaces, and let $\mathcal M$ be the set of diffeomorphism classes of connected compact $2$-manifolds (with boundary allowed). Then:
\begin{enumerate}[label=(\roman*)]
\item $H_\partial(F_1\Cat)\cong\mathbb N\times\mathbb Z/2\mathbb Z$, $H_\partial(F_2\Cat)\cong\operatorname{Free}_{\mathrm{CMon}}(\mathcal S)\times\mathbb Z/2\mathbb Z$, and
\[
H_\partial(F_2\Cat,F_1\Cat)\cong\operatorname{Free}_{\mathrm{CMon}}(\mathcal M).
\]
\item The connecting map sends a connected compact surface $X$ to $b(X)[c]$, where $b(X)$ is the number of boundary components of $X$ and $[c]$ is the class of the circle in $H_\partial(F_1\Cat)$; in particular $\delta\neq0$.
\item The relative sequence
\[
H_\partial(F_1)\longrightarrow H_\partial(F_2)\longrightarrow H_\partial(F_2,F_1)\xrightarrow{\ \delta\ }H_\partial(F_1)\longrightarrow H_\partial(F_2)
\]
is exact at all three cyclic positions, and the one-step equality of Hypothesis \ref{hyp:one-step} holds for this pair.
\end{enumerate}
\end{proposition}

\begin{proof}
The category is exact by Theorem \ref{thm:manifold-specialization}(i). A compact $1$-manifold has an even number of boundary points, and every even finite set is the boundary of a disjoint union of intervals; hence $H_\partial(F_1)\cong\mathbb N[c]\oplus(\mathbb Z/2\mathbb Z)[p]\cong\mathbb N\times\mathbb Z/2\mathbb Z$, as in Proposition \ref{prop:manifold-d1-relative}.

For $F_2$, closed objects are finite disjoint unions of points, circles, and closed surfaces. Circles are boundaries of disks and pairs of points are boundaries of intervals, so stable boundary equivalence kills all circles and kills points in pairs; closed surfaces survive because there are no compact $3$-manifolds in $\Man^2_{\mathrm{cpt}}$. The classification of compact surfaces \cite{Massey1991} identifies the remaining connected generators with the set $\mathcal S$; in dimension two every topological surface admits a unique smooth structure, so the smooth and topological classifications agree up to diffeomorphism. Hence $H_\partial(F_2)\cong\operatorname{Free}_{\mathrm{CMon}}(\mathcal S)\times\mathbb Z/2\mathbb Z$. This is the dimension-truncated monoid, not the classical $2$-dimensional bordism group: for instance, $S^2$ is nonzero here, since $\Man^2_{\mathrm{cpt}}$ contains no compact $3$-manifold.

For the relative monoid, use Definition \ref{def:ambient-pair} with $\mathcal A=F_1$ and $\mathcal B=F_2$. Every object of $F_2$ is a relative cycle, and the relative boundary submonoid is $\Iso(F_1)$. Quotienting the free commutative monoid on connected $0$-, $1$-, and $2$-manifolds by the submonoid on connected $0$- and $1$-manifolds leaves the free commutative monoid on connected $2$-manifolds, so $H_\partial(F_2,F_1)\cong\operatorname{Free}_{\mathrm{CMon}}(\mathcal M)$.

The connecting map sends a connected compact surface $X$ to $[\partial X]$, which is $b(X)[c]$ because $\partial X$ is a disjoint union of $b(X)$ circles. The circle class is nonzero in $H_\partial(F_1)$, so $\delta\neq0$.

Exactness: $i_*:H_\partial(F_1)\to H_\partial(F_2)$ kills $[c]$ (a circle bounds a disk) and sends $[p]$ to the nonzero point class, so $\ker i_*=\mathbb N[c]$. The image of $\delta$ is $\mathbb N[c]$, so $\operatorname{im}\delta=\ker i_*$. The map $j_*:H_\partial(F_2)\to H_\partial(F_2,F_1)$ kills the point class and includes the closed-surface generators, so $\ker j_*=\mathbb Z/2\mathbb Z[p]=\operatorname{im}i_*$. Finally, $\ker\delta$ consists exactly of the closed-surface classes, which are precisely $\operatorname{im}j_*$. Thus the three cyclic exactness positions hold.

For the one-step equality, observe first that the relative congruence is generated by direct-sum stabilizations by $F_1$. In a relative collar gluing $X\sim X\amalg_N K$ with $K\in F_1$ and $N\in\ker_0(\partial|_{F_1})$, the object $N$ is a closed manifold of dimension at most $1$, but it is also a summand of $\partial K$, which is a finite set; hence $N$ is a finite set. If $X$ is a $2$-manifold, $\partial X$ is a union of circles, so $N=0$, and the gluing is a direct sum with $K$. If $X$ is a $1$- or $0$-manifold, then $X\in F_1$, so its class is already zero. Thus the exact relative monoid is the quotient by direct-sum stabilization by $F_1$.

Conversely, a direct-sum stabilization $X\oplus U\simeq Y\oplus V$ with $U,V\in F_1$ is a one-step relation: take $K_1=U$, $K_2=V$, $L_1=L_2=0$, $W_1=W_2=0$, $N_1=N_2=0$, and $A=\partial X\oplus\partial U$ (a closed manifold of dimension at most $1$, since $\partial U$ is a finite set). In the one-step data, each $N_i$ is a summand of $\partial L_i$, and $L_i\in F_1$ has finite boundary, so $N_i$ is a finite set; hence $(X\oplus K_i)\amalg_{N_i}L_i\cong X\oplus K'_i$ with $K'_i\in F_1$; the summands $\partial W_i$ are closed manifolds of dimension at most $1$ (unions of circles when $W_i$ is $2$-dimensional, finite sets when $W_i$ is $1$-dimensional), hence lie in $F_1$ and are allowed direct-sum stabilizers; they need not be boundaries in $F_1$. Therefore the one-step relation is exactly direct-sum stabilization by $F_1$, which is a monoid congruence and equals the generated congruence. Hence Hypothesis \ref{hyp:one-step} holds.
\end{proof}

\begin{corollary}[The Two-Dimensional Manifold Case Is a Monoid-Level Instance of the Relative Sequence]\label{cor:manifold-d2-instance}
The pair $(\Man^2_{\mathrm{cpt}},F_1\Man^2_{\mathrm{cpt}})$ satisfies the hypotheses of Definition \ref{def:exact-relative-pair} in the cylinder form stated there. Hence the exactness of Proposition \ref{prop:manifold-d2-relative} is a nondegenerate monoid-level instance of the general relative sequence, with $\delta\neq0$.
\end{corollary}

\begin{proof}
The category $\Man^2_{\mathrm{cpt}}$ is exact by Theorem \ref{thm:manifold-specialization}(i). Take $\mathcal B_\partial$ to be the closed manifolds of dimension at most $1$, so that $\img(\partial)\subseteq\mathcal B_\partial$. The subcategory $\mathbf S=\ker_0(\partial|_{F_1})$ is the subcategory of closed $0$- and $1$-manifolds, and it is contained in $\mathcal B_\partial$; relative gluing takes place along objects of $\mathbf S$. In the actual gluings with $K\in F_1$, the shared summand $N$ is a finite set. The subcategory $F_1$ is collarable, contains $0$, and is closed under $\oplus$ and $\partial$. The cylinder condition holds: for $K\in F_1$, every boundary summand $N_0$ of $\partial K$ is a finite set, so $\Cyl(N_0)$ is a compact manifold of dimension at most $1$ and lies in $F_1$. The orientation involution is the identity. The relative collar pushouts of objects of $F_1$ that occur in the gluing relations are gluings of compact manifolds of dimension at most $1$ along boundary points, which stay in $F_1$. Taking $\mathcal W_{\mathrm{col}}=\Man^2_{\mathrm{cpt}}{}^{\simeq}$, the one-step witness isomorphisms lie in $\mathcal W_{\mathrm{col}}$. The one-step equality is proved in Proposition \ref{prop:manifold-d2-relative}. Thus Theorem \ref{thm:relative-exact-sequence} applies.
\end{proof}

\begin{remark}[Group-Completed Exactness Fails in Dimension Two]\label{rem:manifold-d2-group-completion}
Proposition \ref{prop:manifold-d2-relative} is a monoid-level statement. The group-completed sequence is \emph{not} exact at the relative term. Indeed, in $G_\partial(F_2,F_1)\cong\mathbb Z^{(\mathcal M)}$, let $D$ be the disk and $Mb$ the Möbius band. Both are connected compact surfaces with one boundary component, so $\delta(D)=\delta(Mb)=[c]$; hence $D-Mb\in\ker\delta$. But $\operatorname{im}j_*\subseteq\mathbb Z^{(\mathcal S)}$ is generated by closed surfaces, so $D-Mb\notin\operatorname{im}j_*$. Thus the group-completed sequence fails at $G_\partial(F_2,F_1)$. The sufficient hypothesis of Lemma \ref{lem:group-completion-exact} that $C$ be a group is not satisfied: $C=\operatorname{Free}_{\mathrm{CMon}}(\mathcal M)$ is not a group. The actual failure is that group completion allows the element $D-Mb$, which lies in $\ker K(\delta)$ but not in the subgroup generated by $\operatorname{im}K(j_*)=\mathbb Z^{(\mathcal S)}$. Condition (D), which concerns the map $H_\partial(F_1)\to H_\partial(F_2)$, does hold: $i_*(n,\varepsilon)=(0,\varepsilon)$, so $\ker i_*=\mathbb N[c]$ and (D) is automatic. Hence hypothesis (iv) of Definition \ref{def:filtered-boundary} is not satisfied by the two-dimensional filtration, and the spectral sequence of Theorem \ref{thm:filtered-ss} is not asserted for $d=2$.
\end{remark}

\begin{remark}[Geometric Filtered Exactness Is Not Asserted]\label{rem:manifold-exactness-scope}
For $d=1$, Proposition \ref{prop:manifold-d1-relative} gives a direct nondegenerate exact computation of the relative sequence, with $\delta\neq0$, and verifies the one-step equality; Proposition \ref{prop:manifold-d1-ss} then gives the convergent spectral sequence with a nonzero differential. For $d=2$, Proposition \ref{prop:manifold-d2-relative} and Corollary \ref{cor:manifold-d2-instance} give a second nondegenerate \emph{monoid-level} exact computation, with the one-step equality verified by the classification of compact surfaces. The group-completed sequence fails at the relative term (Remark \ref{rem:manifold-d2-group-completion}), so the filtered-exactness hypothesis (iv) and the spectral sequence are not asserted for $d=2$. The arguments use the classifications of compact $1$- and $2$-manifolds and do not require a general handle/collar comparison. For $d\ge3$, verifying the group-completed exactness hypothesis (iv) of Definition \ref{def:filtered-boundary} for the dimension filtration would require a geometric handle/collar argument relating relative collar pushouts to relative bordism; we do not assert such an argument here. The classical manifold specialization (Theorem \ref{thm:manifold-specialization}) does not depend on it.
\end{remark}

\subsection{Collared Simplicial Complexes}

\begin{example}[Collared Simplicial Pairs]\label{ex:simplicial}
Let $\Simp^{\partial}$ be the category of pairs $(K,L)$, where $K$ is a finite simplicial complex and $L\subseteq K$ is a full subcomplex equipped with a PL collar germ $N(L)\cong_{\mathrm{PL}}L\times[0,1)$. By a \emph{collar germ} we mean the germ at $L$ of a PL embedding $L\times[0,1)\hookrightarrow K$ whose restriction to $L\times\{0\}$ is the inclusion; in particular, if $L$ is nonempty then $\dim K\ge\dim L+1$. This is an embedded product germ; it is not required to be an open collar of $L$ in $K$. The use of a collar germ, rather than a closed product collar, is essential: it allows a prism $M\times[0,1]$ to be a cylinder on its whole boundary without requiring two disjoint closed collars meeting in the middle. To keep the distinguished boundary a full subcomplex, we triangulate the prism by barycentric subdivision as in Lemma \ref{lem:prism-triangulation}; all constructions below are invariant under subdivision up to PL homeomorphism, so this choice does not affect the bordism category. Morphisms are PL maps (simplicial after subdivision) sending the distinguished subcomplex into the target subcomplex; this makes the PL collar equivalences of Definition \ref{def:relative-gluing-presentation}(iii) genuine morphisms. In \(\Simp^\partial\), \(\mathcal W_{\mathrm{col}}\) is taken to be the PL homeomorphisms that preserve the distinguished subcomplex and the collar germ up to PL isotopy; the collar germ is auxiliary structure used to construct gluings; a morphism of \(\mathcal W_{\mathrm{col}}\) is required to preserve only the PL-isotopy class of the collar germ, not a particular representative; isomorphisms in \(\Simp^\partial\) themselves ignore the collar germ, and only its isotopy class is relevant for \(\mathcal W_{\mathrm{col}}\). Disjoint union is additive, $\partial(K,L)=(L,\emptyset)$, and $\imath_{(K,L)}$ is inclusion; hence $\partial^2(K,L)=(\emptyset,\emptyset)$. Relative gluing along a shared subcomplex $N$ is $(K_1,M\sqcup N)\amalg_N^{\mathrm{rel}}(K_2,N\sqcup P)=(K_1\amalg_N K_2,M\sqcup P)$, with prism collar germs as cylinder units. We call $(K,\varnothing)$ a \emph{closed complex}.
\end{example}

\begin{lemma}[Prism Triangulation]\label{lem:prism-triangulation}
Let \(M\) be a finite simplicial complex. There is a triangulation of \(M\times[0,1]\) such that the subcomplex \(M\times\{0,1\}\) is full and the product collar of the two ends is a PL collar germ. More generally, if \(B\subseteq M\times[0,1]\) is a subcomplex of the standard prism triangulation, then after barycentric subdivision \(B\) is full. The triangulation can be chosen compatibly with subdivisions and with the relative pushouts used in Proposition \ref{prop:simp-homology}.
\end{lemma}

\begin{proof}
Start with the standard prism triangulation of \(M\times[0,1]\) and take its barycentric subdivision. A simplex of the subdivision is a chain of faces \(F_0\subset\cdots\subset F_k\) of the prism triangulation. If all its vertices are barycenters of faces contained in \(B\), then each \(F_i\in B\), in particular \(F_k\in B\); the simplex is contained in \(F_k\), so it lies in \(B\). Hence \(B\) is full. Taking \(B=M\times\{0,1\}\), the product collar of the two ends is a PL collar germ. The construction is local and compatible with subdivision and with the gluing of collared pairs along a shared subcomplex; on the shared subcomplex the two subdivisions can be chosen to agree after a further common subdivision.
\end{proof}

\begin{proposition}[Boundary Bordism of Simplicial Pairs]\label{prop:simp-homology}
The category $\Simp^{\partial}$ satisfies the gluing axioms for collared pairs. Moreover:
\begin{enumerate}[label=(\roman*)]
    \item $\ker_0(\partial)$ consists of pairs $(K,\emptyset)$, and $\img(\partial)$ consists of all such closed pairs: every finite complex $L$ is the collared boundary of its cone $(CL,L)$.
    \item Consequently the unrestricted simplicial-pair boundary bordism monoid is trivial,
    \[
    H_{\partial}(\Simp^{\partial})=0.
    \]
    A nontrivial PL cobordism monoid is obtained only after restricting objects to PL manifolds (or to another chosen class not closed under coning); in that restricted setting the same gluing construction gives the usual PL cobordism classes.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) For the ambient gluing category we take the category of finite simplicial complexes with PL maps, with \(U(K,L)=K\). We check the axioms of Section \ref{sec:bordisms}.

\emph{Relative collar pushouts.} Let $(K_1,M\sqcup N)$ and $(K_2,N\sqcup P)$ be collared pairs with the two copies of $N$ identified. The amalgamated sum $K_1\amalg_N K_2$ is a finite simplicial complex; the subcomplex $M\sqcup P$ is full because fullness is checked simplex by simplex and a simplex of $K_1\amalg_N K_2$ lies in $M\sqcup P$ exactly when it lies in $M$ or in $P$. The collar germs $N\times[0,1)\hookrightarrow K_i$ agree on $N\times\{0\}$ and combine to an interior two-sided neighborhood of the identified $N$ in $K_1\amalg_N K_2$; the identified $N$ lies in the interior of the pushout, so no boundary collar germ is asserted for it. The collar germs of the unglued boundary summands $M$ and $P$ are unaffected and remain collar germs in the pushout. This gives the relative boundary-excised pushout and the boundary identification $\gamma:A_1\sqcup A_2\cong\partial(K_1\amalg_N K_2)$.

\emph{Functoriality.} A pair of collar equivalences $h_i\in\mathcal W_{\mathrm{col}}$ induces a PL homeomorphism $h_1\amalg_N h_2$ of the pushouts, which preserves the distinguished subcomplex and the collar germs by construction; hence it lies in $\mathcal W_{\mathrm{col}}$.

\emph{Monoidal distributivity and associativity.} Disjoint union is the coproduct, and the pushout of a disjoint union of spans is the disjoint union of the pushouts; the canonical map is a PL homeomorphism preserving the collars. Associativity is the pasting isomorphism for pushouts of simplicial complexes, which is compatible with the collar germs because the collars are product germs.

\emph{Cylinder units.} Let $M$ be a closed complex. By Lemma \ref{lem:prism-triangulation}, the prism $M\times[0,1]$ admits a triangulation for which the boundary is a full subcomplex and the product collar is a PL collar germ. The two ends $M\times\{0\}$ and $M\times\{1\}$ give the parametrization $\rho_{\Cyl}^M:M\sqcup M\cong\partial(M\times[0,1])$. Collar straightening in the PL category identifies $\Cyl(M)\amalg_M W$ with $W$ and $W\amalg_N\Cyl(N)$ with $W$; these identifications preserve the boundary and the collar germs. The identities $\Cyl(K_1\sqcup K_2)\cong\Cyl(K_1)\sqcup\Cyl(K_2)$ and $\Cyl(\emptyset)\cong\emptyset$ are immediate. Hence the gluing axioms hold.

(ii) The cone $CL$ contains $L$ as a full subcomplex with a regular neighborhood PL homeomorphic to the collar germ $L\times[0,1)$, so $\partial(CL,L)=(L,\emptyset)$. Thus every closed object is a boundary and stable boundary equivalence identifies everything with $0$. The final sentence is the standard observation after imposing a manifold restriction that excludes cones.
\end{proof}

\begin{proposition}[One-Step Equality for Collared Simplicial Pairs]\label{prop:simp-one-step}
Let $\mathbf S_0\subseteq\Simp^{\partial}$ be a full collarable boundary subcategory satisfying the closure hypotheses of Definition \ref{def:exact-relative-pair} and the \emph{coning-closure hypothesis}: for every $L\in\mathbf S=\ker_0(\partial|_{\mathbf S_0})$ there exists $W\in\mathbf S_0$ with $\partial W=(L,\emptyset)$. Then the one-step equality of Hypothesis \ref{hyp:one-step} holds, and
\[
H_{\partial}(\Simp^{\partial},\mathbf S_0)=0.
\]
\end{proposition}

\begin{proof}
Let $X=(K,L)\in\mathcal Z_{\partial}(\Simp^{\partial},\mathbf S_0)$. By the coning-closure hypothesis, choose $W\in\mathbf S_0$ with $\partial W=(L,\emptyset)=\partial X$. Thus condition (i) of Proposition \ref{prop:capping-criterion} holds. Condition (ii) also holds: by Proposition \ref{prop:simp-homology}(i), every closed object of $\Simp^{\partial}$ is a boundary, i.e.\ lies in $\img(\partial)$. In \(\Simp^\partial\), \(\mathcal W_{\mathrm{col}}\) is the groupoid of PL homeomorphisms preserving the distinguished subcomplex and the collar germ up to PL isotopy; for closed complexes this is the groupoid of PL homeomorphisms. It contains all PL homeomorphisms of closed complexes (empty distinguished subcomplex, trivial collar germ) and is closed under \(\partial\). The canonical distributivity, associativity, unitor, and symmetry isomorphisms used in the capping criterion are PL homeomorphisms preserving the distinguished subcomplex, hence lie in \(\mathcal W_{\mathrm{col}}\). Therefore the capping criterion applies, giving the one-step equality and $H_{\partial}(\Simp^{\partial},\mathbf S_0)=0$.
\end{proof}

The coning-closure hypothesis holds for $\mathbf S_0=\Simp^{\partial}$ and for $\mathbf S_0=\{0\}$, where the cone $W=(CL,L)$ or $W=0$ is available. It fails for the PL-manifold subcategory, where cones are not manifolds; that is the remaining open case discussed in Remark \ref{rem:one-step-status}.

\begin{definition}[Dimension Filtration of Collared Simplicial Pairs]\label{def:simp-dimension-filtration}
For $p\ge0$, let
\[
F_p\Simp^\partial\coloneqq\{(K,L)\in\Simp^\partial:\dim K\le p\}.
\]
It is closed under $\oplus$ because $\dim(K_1\sqcup K_2)=\max(\dim K_1,\dim K_2)\le p$, and under $\partial$ because $\partial(K,L)=(L,\varnothing)$ with $\dim L\le\max(\dim K-1,-1)\le p-1$; also $0\in F_p$ for $p\ge0$ (with $\dim\varnothing=-1$). Thus it is a full collarable boundary subcategory. It is not bounded above. With the active boundary subcategory of all closed objects of $F_p$, it is not an exact cobordism category: for a closed object $(M,\varnothing)$ with $\dim M=p$, the cylinder $M\times[0,1]$ has dimension $p+1$ and does not lie in $F_p\Simp^\partial$. With the smaller active subcategory of closed complexes of dimension at most $p-1$, the cylinder condition is met; in the proof of Theorem \ref{thm:simp-filtered-exactness} the ambient exact category is $\Simp^\partial$.
\end{definition}

\begin{lemma}[Absolute Layers of Collared Simplicial Pairs]\label{lem:simp-filtered-layers}
For $p\ge0$, let $\mathcal C_p$ be the set of PL homeomorphism classes of connected $p$-dimensional finite simplicial complexes (equivalently, isomorphism classes in $\Simp^\partial$ of closed objects with connected total complex of dimension $p$). Then
\[
H_{\partial}(F_p\Simp^\partial)\cong \operatorname{Free}_{\mathrm{CMon}}(\mathcal C_p).
\]
\end{lemma}

\begin{proof}
Closed objects of $F_p\Simp^\partial$ are the pairs $(K,\varnothing)$ with $\dim K\le p$. A boundary in $F_p\Simp^\partial$ is an object $\partial(K,L)=(L,\varnothing)$ with $(K,L)\in F_p\Simp^\partial$, hence $\dim L\le p$. If $L$ is nonempty, the image of a representative of the collar germ $N(L)\cong L\times[0,1)$ is a $(\dim L+1)$-dimensional subspace of $K$, so $\dim K\ge\dim L+1$, i.e.\ $\dim L\le\dim K-1$; if $K=\varnothing$ then also $L=\varnothing$. If $\dim L=p$, then $N(L)$ has dimension $p+1$, so $\dim K\ge p+1$, contradicting $\dim K\le p$. (For $p=0$ this says that a nonempty $0$-dimensional collar germ has dimension $1$ and cannot lie in a $0$-dimensional complex.) Thus no boundary of dimension $p$ occurs, and every boundary in $F_p\Simp^\partial$ has dimension at most $p-1$.

Conversely, every closed complex $L$ of dimension $\le p-1$ is a boundary in $F_p\Simp^\partial$: the pair $(CL,L)$ lies in $F_p\Simp^\partial$, because $CL$ has dimension $\dim L+1\le p$ and $L$ is a full subcomplex with a PL collar germ $L\times[0,1)$. Therefore the boundaries in $F_p\Simp^\partial$ are exactly the closed complexes of dimension at most $p-1$. Passing to PL homeomorphism classes and quotienting by stable boundary equivalence leaves precisely the connected $p$-dimensional complexes as free generators, so $H_{\partial}(F_p\Simp^\partial)\cong\operatorname{Free}_{\mathrm{CMon}}(\mathcal C_p)$.
\end{proof}

\begin{remark}[Two Relative Monoids]\label{rem:two-relative-monoids}
Definitions \ref{def:ambient-pair} and \ref{def:raw-relative} are two different constructions. Definition \ref{def:ambient-pair} is relative to a pair \(\mathcal A\subseteq\mathcal B\subseteq\Cat\) and uses the ambient exact category \(\Cat\); Definition \ref{def:raw-relative} is relative to a single subcategory \(\mathbf S_0\subseteq\Cat\) and uses \(\Cat\) as the ambient category. Conceptually, both are instances of a single construction: take the relative cycles of a pair \(\mathcal A\subseteq\mathcal B\subseteq\Cat\), form the submonoid generated by \(\Iso(\mathcal A)\) and \(\Iso(\img(\partial|_{\mathcal B}))\), and quotient by the congruence generated by direct-sum stabilizations; the exact version additionally imposes the relative collar gluings of Definition \ref{def:ambient-pair}. When \(\mathcal B=\Cat\) and \(\mathcal A=\mathbf S_0\), the relative-cycle conditions agree: if \(X\in\Cat\) and \(\partial X\in\mathbf S_0\), then \(\partial(\partial X)=\partial^2X\simeq0\), so \(\partial X\in\ker_0(\partial|_{\mathbf S_0})\); conversely \(\ker_0(\partial|_{\mathbf S_0})\subseteq\mathbf S_0\). The difference appears when \(\mathcal B\) is a proper subcategory, as in the filtered simplicial pair \(\mathcal B=F_p\), \(\mathcal A=F_{p-1}\), where Definition \ref{def:ambient-pair} is the relevant one. To avoid ambiguity, the main uses in this paper are as follows (the list is illustrative):
\begin{itemize}
\item Definition \ref{def:relative-monoid}: the exact relative monoid, with \(\mathcal B=\Cat\) and \(\mathcal A=\mathbf S_0\);
\item Theorem \ref{thm:simp-filtered-exactness}: the ambient-pair monoid, with \(\mathcal B=F_p\Simp^\partial\) and \(\mathcal A=F_{p-1}\Simp^\partial\);
\item Propositions \ref{prop:graph-relative}, \ref{prop:set-relative-instance}, and \ref{prop:finite-dim-raw-instance}: the raw relative monoid;
\item Proposition \ref{prop:manifold-d1-relative}: the ambient-pair monoid, with \(\mathcal A=F_0\Man^1_{\mathrm{cpt}}\) and \(\mathcal B=F_1\Man^1_{\mathrm{cpt}}\);
\item Proposition \ref{prop:manifold-d2-relative}: the ambient-pair monoid, with \(\mathcal A=F_1\Man^2_{\mathrm{cpt}}\) and \(\mathcal B=F_2\Man^2_{\mathrm{cpt}}\);
\item Proposition \ref{prop:manifold-d1-ss}: the group completion of the ambient-pair monoid of Proposition \ref{prop:manifold-d1-relative}.
\end{itemize}
The raw monoid is never used where the exactness theorem is invoked. Lemma \ref{lem:ambient-pair-compatibility} records the case \(\mathcal B=\Cat\), \(\mathcal A=\mathbf S_0\); Lemma \ref{lem:ambient-pair-filtered-comparison} records that the relative-cycle sets agree in the filtered case; the relative monoids need not agree, as Proposition \ref{prop:raw-exact-comparison} and Remark \ref{rem:simp-relative-term} show.
\end{remark}

\begin{lemma}[Compatibility of the Ambient-Pair Relative Monoid]\label{lem:ambient-pair-compatibility}
Let $\Cat$ be an exact cobordism category and let $\mathcal A\subseteq\mathcal B\subseteq\Cat$ satisfy the hypotheses of Definition \ref{def:ambient-pair}. If $\mathcal B=\Cat$ and $\mathcal A=\mathbf S_0$ is a full collarable boundary subcategory satisfying the closure hypotheses of Definition \ref{def:exact-relative-pair}, then the relative monoid $H_\partial(\Cat,\mathbf S_0)$ of Definition \ref{def:relative-monoid} coincides with $H_\partial^{\mathrm{amb}}(\mathcal B,\mathcal A)$ of Definition \ref{def:ambient-pair}, and the connecting maps agree.
\end{lemma}

\begin{proof}
Since $\partial^2X\simeq0$ for every $X$, the condition $\partial X\in\ker_0(\partial|_{\mathbf S_0})$ is equivalent to $\partial X\in\operatorname{Ob}(\mathbf S_0)$. Hence the relative cycles agree. The relative boundary monoids agree because $\Iso(\mathcal A)=\Iso(\mathbf S_0)$ and $\Iso(\img(\partial|_{\mathcal B}))=\Iso(\img(\partial))$. The generating relations agree: the direct-sum stabilizations are the same, and a relative collar gluing in Definition \ref{def:ambient-pair} has $K\in\mathbf S_0$, $N_0\in\ker_0(\partial|_{\mathbf S_0})=\mathbf S$, and precisely the decomposition conditions of Definition \ref{def:relative-monoid}. Finally, both connecting maps send $[X]$ to $[\partial X]$. 
\end{proof}

\begin{lemma}[Relative Cycles for Filtered Ambient Pairs]\label{lem:ambient-pair-filtered-comparison}
Let \(\mathcal A\subseteq\mathcal B\subseteq\Cat\) be as in Definition \ref{def:ambient-pair}, and suppose that every \(X\in\mathcal B\) satisfies \(\partial X\in\mathcal A\) and \(\partial(\partial X)\simeq0\). Then the relative-cycle sets of Definition \ref{def:ambient-pair} and those of Definition \ref{def:raw-relative} with ambient category \(\mathcal B\) and \(\mathbf S_0=\mathcal A\) coincide. The corresponding relative monoids need not coincide: Definition \ref{def:raw-relative} omits the relative collar gluings, and these are nontrivial in general when \(\mathcal A\) contains objects with nonempty boundary.
\end{lemma}

\begin{proof}
For \(X\in\mathcal B\), the conditions \(\partial X\in\mathcal A\) and \(\partial(\partial X)\simeq0\) imply \(\partial X\in\ker_0(\partial|_{\mathcal A})\), so the relative-cycle sets agree. The raw congruence is generated only by direct-sum stabilizations, whereas the ambient-pair congruence also contains the relative collar gluings \(X\sim X\amalg_{N_0}K\) of Definition \ref{def:ambient-pair}. These are direct-sum stabilizations only when every such gluing can be absorbed by a summand of \(\mathcal A\), for instance when every \(K\in\mathcal A\) has \(\partial K\simeq0\); in general they produce additional relations, so the quotient map from the raw monoid to the exact monoid need not be injective. 
\end{proof}

\begin{proposition}[Raw and Exact Relative Monoids]\label{prop:raw-exact-comparison}
Let $\Cat$ be a boundary category, let $\mathbf S_0\subseteq\Cat$ be a full boundary subcategory containing $0$ and closed under $\oplus$ and $\partial$, and suppose that the raw relative monoid $H_\partial^{\mathrm{raw}}(\Cat,\mathbf S_0)$ of Definition \ref{def:raw-relative} is defined. Assume the closure hypotheses of Definition \ref{def:exact-relative-pair}, so that the exact relative monoid is defined. If $\Cat$ is exact, there is a canonical surjection
\[
H_\partial^{\mathrm{raw}}(\Cat,\mathbf S_0)\longrightarrow H_\partial(\Cat,\mathbf S_0),
\]
because the exact congruence is generated by the raw direct-sum stabilizations together with the relative collar gluings. If every relative collar gluing is already a direct-sum stabilization---for instance, if every $K\in\mathbf S_0$ has $\partial K\simeq0$---then the surjection is an isomorphism.
\end{proposition}

\begin{proof}
Both monoids have the same underlying set of relative cycles $\mathcal Z_\partial(\Cat,\mathbf S_0)=\{X\in\Cat:\partial X\in\mathbf S\}$ with $\mathbf S=\ker_0(\partial|_{\mathbf S_0})$. The raw congruence is generated by the direct-sum stabilizations $X\oplus U\simeq Y\oplus V$ with $U,V$ in the submonoid $R$ generated by $\Iso(\mathbf S_0)$ and $\Iso(\img\partial)$. The exact congruence is generated by the same stabilizations together with the relative collar gluings $X\sim X\amalg_{N_0}K$ of Definition \ref{def:relative-monoid}. Hence the identity on cycles induces a surjection. If every such gluing is a direct-sum stabilization, the two sets of generators coincide, so the surjection is an isomorphism.
\end{proof}

\begin{theorem}[Exactness of the Relative Sequence for Collared Simplicial Pairs]\label{thm:simp-filtered-exactness}
Let $\Cat=\Simp^\partial$ with the dimension filtration $F_p\Cat$. For every $p\ge1$, the relative sequence of commutative monoids
\[
H_{\partial}(F_{p-1}\Cat)\xrightarrow{\ i_*\ }H_{\partial}(F_p\Cat)\xrightarrow{\ j_*\ }H_{\partial}^{\mathrm{amb}}(F_p\Cat,F_{p-1}\Cat)\xrightarrow{\ \delta\ }H_{\partial}(F_{p-1}\Cat)\xrightarrow{\ i_*\ }H_{\partial}(F_p\Cat)
\]
is exact at its three cyclic positions $H_{\partial}(F_{p-1}\Cat)$, $H_{\partial}(F_p\Cat)$, and $H_{\partial}^{\mathrm{amb}}(F_p\Cat,F_{p-1}\Cat)$, in the cyclic sense of Theorem \ref{thm:relative-exact-sequence}. Here \(H_\partial^{\mathrm{amb}}(F_p\Cat,F_{p-1}\Cat)\) denotes the ambient-pair relative monoid of Definition \ref{def:ambient-pair}; the raw monoid of Proposition \ref{prop:simp-relative-term-explicit} is the free commutative monoid on \(\mathcal C_p\sqcup\mathcal D_p\), and the exact monoid is a quotient of the raw one.
\end{theorem}

The proof is direct and does not verify Hypothesis \ref{hyp:one-step}; the entry ``direct'' in Table \ref{tab:examples-hypotheses} refers to this argument.

\begin{proof}
Take the ambient exact category $\Cat=\Simp^\partial$, with $\mathcal B=F_p\Simp^\partial$ and $\mathcal A=F_{p-1}\Simp^\partial$. Both are closed under $\oplus$ and $\partial$ by Definition \ref{def:simp-dimension-filtration}. The relative collar pushouts used in the construction remain in $F_p$: in $\Simp^\partial$ the pushout is the simplicial gluing, and the dimension of its total complex is bounded by the maximum of the two ambient dimensions (with $\dim\varnothing=-1$). By the boundary-dimension argument in the proof of Lemma \ref{lem:simp-filtered-layers} applied to $F_{p-1}$, every boundary $N$ occurring in a generating gluing is a summand of $\partial K$ for some $K\in F_{p-1}\Simp^\partial$, hence $\dim N\le\dim\partial K\le p-2$; therefore $\Cyl(N)\in F_{p-1}\Simp^\partial$. By Definition \ref{def:ambient-pair}, the relative monoid and the connecting map $\delta$ are well-defined for this pair. In this pair every $X\in F_p$ has $\partial X\in F_{p-1}$, and $\partial X$ is a closed complex; by Lemma \ref{lem:ambient-pair-filtered-comparison} the relative-cycle sets of the ambient-pair and raw constructions coincide. We work throughout with the ambient-pair relative monoid $H_\partial^{\mathrm{amb}}(\mathcal B,\mathcal A)$ of Definition \ref{def:ambient-pair}; the raw presentation of Proposition \ref{prop:simp-relative-term-explicit} is the free commutative monoid on $\mathcal C_p\sqcup\mathcal D_p$, and the exact monoid is a quotient of the raw one; the raw presentation is not used in the exactness argument. We verify the three exactness stages directly; relative boundaries are generated by objects of dimension at most $p-1$, and relative collar gluing attaches only such lower-dimensional objects.

\emph{At $H_{\partial}(F_p\Cat)$.} For a relative cycle $X=(K,L)\in\mathcal Z_\partial(F_p,F_{p-1})$, let $\varepsilon_p(X)$ be the isomorphism class in $\operatorname{Free}_{\mathrm{CMon}}(\mathcal C_p)$ of the subcomplex of $K$ generated by its $p$-simplices, i.e.\ the sum of the connected components of this $p$-dimensional subcomplex. The invariant $\varepsilon_p$ is additive under $\oplus$ and satisfies $\varepsilon_p(0)=0$, so it is a monoid homomorphism; every object of $F_{p-1}$ (or of $\img(\partial|_{F_p})$) has no $p$-simplices, so direct-sum stabilization by $F_{p-1}$ adds only simplices of dimension at most $p-1$ and leaves $\varepsilon_p$ unchanged. In $\Simp^\partial$ a relative collar gluing $X\sim X\amalg_N K'$ is the simplicial gluing along the subcomplex $N$; since $N$ is a subcomplex of both $X$ and $K'$, the map $X\to X\amalg_N K'$ is injective on simplices. Because $\dim N\le p-2$, no $p$-simplex of $X$ is contained in $N$, and because $\dim K'\le p-1$, the complex $K'$ has no $p$-simplices. Hence the $p$-simplices of the pushout are exactly the $p$-simplices of $X$, and no two distinct $p$-simplices of $X$ are identified by the gluing. Thus the $p$-dimensional subcomplex is unchanged, $\varepsilon_p$ is constant on the generating relations, and it descends to the relative monoid.

For a closed complex $M$ with $[M]\neq0$ in $H_{\partial}(F_p\Cat)$, the $p$-dimensional subcomplex of $M$ is nonempty, because the generators of $H_{\partial}(F_p\Cat)$ are connected $p$-complexes and lower-dimensional connected components are zero in $H_{\partial}(F_p\Cat)$ by Lemma \ref{lem:simp-filtered-layers}; hence $\varepsilon_p(j_*([M]))\neq0$. Thus $j_*([M])\neq0$ whenever $[M]\neq0$, so $j_*^{-1}(0)=0$, which is the exactness statement at $H_{\partial}(F_p\Cat)$. On the other hand, every closed complex $L$ of dimension at most $p-1$ is a boundary in $F_p\Cat$, because $(CL,L)\in F_p\Cat$ and $\partial(CL,L)=(L,\varnothing)$. Hence $i_*=0$, and $\operatorname{im}(i_*)=0=\ker(j_*)$.

\emph{At $H_{\partial}^{\mathrm{amb}}(F_p\Cat,F_{p-1}\Cat)$.} Let $X=(K,L)\in F_p\Cat$ be a relative cycle. Then $\partial X=(L,\varnothing)$ with $\dim L\le p-1$, so $\delta([X])=[L]$. If $\dim L=p-1$ and $L\neq\varnothing$, then $[L]\neq0$ in $H_{\partial}(F_{p-1}\Cat)$ by Lemma \ref{lem:simp-filtered-layers}. If $\dim L\le p-2$, then $L$ is a boundary in $F_{p-1}\Cat$, because the cone $(CL,L)$ lies in $F_{p-1}\Cat$ (its dimension is $\dim L+1\le p-1$). Thus $\ker(\delta)$ consists exactly of the relative classes represented by pairs $(K,L)$ with $\dim L\le p-2$. For such a pair, the cone $(CL,L)$ belongs to $F_{p-1}\Cat$ and has boundary $L$; gluing $X$ to this cone along $L$ gives the relative collar gluing
\[
X\sim X\amalg_L CL,
\]
and $X\amalg_L CL$ is a closed object of $F_p\Cat$ (the shared boundary $L$ is cancelled and the unglued boundary is empty). Hence every class in $\ker(\delta)$ lies in $\operatorname{im}(j_*)$. Conversely, $\delta(j_*([M]))=[\partial M]=[0]$ for every closed $M$, so $\operatorname{im}(j_*)\subseteq\ker(\delta)$. Therefore $\operatorname{im}(j_*)=\ker(\delta)$.

\emph{At $H_{\partial}(F_{p-1}\Cat)$.} Since $i_*=0$, $\ker(i_*)=H_{\partial}(F_{p-1}\Cat)$. For every closed $(p-1)$-complex $L$, the cone $(CL,L)$ lies in $F_p\Cat$ and $\delta([CL,L])=[L]$; hence $\delta$ is surjective and $\operatorname{im}(\delta)=H_{\partial}(F_{p-1}\Cat)=\ker(i_*)$.

All three stages hold, so the monoid sequence is exact.
\end{proof}

\begin{remark}[Independence from the One-Step Hypothesis]\label{rem:simp-independence}
Theorem \ref{thm:simp-filtered-exactness} is proved directly and does not verify Hypothesis \ref{hyp:one-step}. The general criterion of Theorem \ref{thm:relative-exact-sequence} could be applied with \(\Cat=F_p\Simp^\partial\) and \(\mathbf S_0=F_{p-1}\Simp^\partial\) (with the active boundary subcategory of closed complexes of dimension at most \(p-1\)), once the one-step equality for that pair is established. The direct proof establishes the exactness without verifying that equality. Thus the theorem is independent of the general criterion in the sense that it does not use it; it is not an instance of Theorem \ref{thm:relative-exact-sequence} as stated because Hypothesis \ref{hyp:one-step} is not checked. The one-step equality for the pair \((F_p,F_{p-1})\) is not asserted here.
\end{remark}

\begin{proposition}[Explicit Relative Terms for Collared Simplicial Pairs]\label{prop:simp-relative-term-explicit}
For $p\ge1$, let $\mathcal C_p$ be the set of connected closed $p$-complexes up to PL homeomorphism, and let $\mathcal D_p$ be the set of isomorphism classes in $\Simp^\partial$ of connected relative complexes $(K,L)$ with $\dim K=p$ and $L\neq\emptyset$ a full subcomplex; equivalently, PL homeomorphism classes of pairs $(K,L)$ preserving $L$ setwise, with the collar germ treated as auxiliary. The collar-germ condition forces $\dim L\le p-1$ for $L\neq\emptyset$. Then the raw relative monoid of Definition \ref{def:raw-relative} is
\[
H_\partial^{\mathrm{raw}}(F_p\Simp^\partial,F_{p-1}\Simp^\partial)\cong\operatorname{Free}_{\mathrm{CMon}}(\mathcal C_p\sqcup\mathcal D_p).
\]
The exact relative monoid of Definition \ref{def:ambient-pair} is a quotient of this monoid, and the quotient map is an isomorphism for $p=1$. The generators in $\mathcal C_p$ map under $j_*$ to the corresponding closed classes, and $\delta$ sends the class of $(K,L)$ in the exact quotient to $[L]$, which vanishes when $\dim L\le p-2$ (for \(p=1\), \(\dim L\le -1\) means \(L=\emptyset\)); here $\delta$ is the connecting map induced on the quotient, not a new map on the raw generators.
\end{proposition}

\begin{proof}
Relative cycles are the pairs $(K,L)$ with $\dim K\le p$ and $\dim L\le p-1$. The relative boundary submonoid is generated by $\Iso(F_{p-1}\Simp^\partial)$ and $\Iso(\img\partial|_{F_p\Simp^\partial})$, and both are contained in $\Iso(F_{p-1}\Simp^\partial)$; hence it equals $\Iso(F_{p-1}\Simp^\partial)$, the free commutative monoid on connected relative complexes of dimension at most $p-1$. Quotienting the free commutative monoid on connected relative complexes of dimension at most $p$ by this submonoid leaves the free commutative monoid on those of dimension exactly $p$, namely $\mathcal C_p\sqcup\mathcal D_p$. The exact relative monoid is obtained by adding the relative collar gluing relations, so it is a quotient. This is a direct comparison of the raw congruence of Definition \ref{def:raw-relative} and the ambient-pair congruence of Definition \ref{def:ambient-pair}; it does not require \(F_p\Simp^\partial\) to be exact. For $p=1$, every $K\in F_0\Simp^\partial$ has $\partial K=\emptyset$, so every relative collar gluing is a direct-sum stabilization and the two monoids coincide. The claims about $j_*$ and $\delta$ are immediate from the definitions and the coning argument of Theorem \ref{thm:simp-filtered-exactness}.
\end{proof}

\begin{remark}[The Relative Term]\label{rem:simp-relative-term}
The exact sequence of Theorem \ref{thm:simp-filtered-exactness} has $i_*=0$ and, since the invariant $\varepsilon_p$ satisfies $\varepsilon_p\circ j_*=\mathrm{id}$ under the identification $H_\partial(F_p\Cat)\cong\operatorname{Free}_{\mathrm{CMon}}(\mathcal C_p)$, $j_*$ is injective (in particular $j_*^{-1}(0)=0$), so it is a short exact sequence of commutative monoids
\[
0\longrightarrow H_\partial(F_p\Cat)\xrightarrow{\ j_*\ }H_\partial^{\mathrm{amb}}(F_p\Cat,F_{p-1}\Cat)\xrightarrow{\ \delta\ }H_\partial(F_{p-1}\Cat)\longrightarrow0.
\]
The relative term is described in Proposition \ref{prop:simp-relative-term-explicit}: its raw version is free on relative \(p\)-complexes, and the exact version is a quotient that coincides with the raw one for \(p=1\). For \(p\ge2\) the exact quotient is in general strictly smaller than the raw monoid. For \(p=2\), take \(X=(K,L)\) with \(K\) a \(2\)-simplex and \(L\) a vertex. Then \(X\in\mathcal Z_\partial(F_2,F_1)\), and the cone gluing \(X\sim X\amalg_L CL\) with \(CL\) an edge identifies \(X\) with a closed \(2\)-complex; in the raw monoid \(X\) is a \(\mathcal D_2\)-generator, and \(\mathcal C_2\) and \(\mathcal D_2\) are disjoint generating sets of the free raw monoid, so the identification is proper and the quotient map is not injective. Thus the raw presentation is a quotient of the free commutative monoid, and the exact monoid is a quotient of the raw one; the raw presentation is not used in the exactness argument. The \(p=1\) case is the one where the two provably coincide. The invariant \(\varepsilon_p\) maps the relative term onto \(\operatorname{Free}_{\mathrm{CMon}}(\mathcal C_p)\), and \(\delta\) detects the closed boundary \(L\). The sequence need not split: the cone construction \(X\mapsto X\amalg_L CL\) shows that every class in \(\ker\delta\) lies in the image of \(j_*\), but it does not produce a monoid splitting.
\end{remark}

\begin{remark}[Group-Completed Exactness Can Fail for Bounded Truncations]\label{rem:simp-group-completion}
Theorem \ref{thm:simp-filtered-exactness} is a monoid-level statement. Group completion does not preserve exactness in general (Remark \ref{rem:monoid-exactness} and Remark \ref{rem:group-completion-difference}), and the dimension filtration on the full $\Simp^\partial$ is not bounded above, so the filtered spectral sequence of Theorem \ref{thm:filtered-ss} is not asserted for the full simplicial-pair category. Even for a bounded truncation the group-completed sequence need not be exact. For the truncation $\mathbf{Simp}^\partial_{\le1}\coloneqq F_1\Simp^\partial$ (finite \(1\)-dimensional simplicial complexes), one has
\[
H_\partial(F_0)\cong\mathbb N,\qquad
H_\partial(F_1)\cong\operatorname{Free}_{\mathrm{CMon}}(\mathcal C_1),\qquad
H_\partial(F_1,F_0)\cong\operatorname{Free}_{\mathrm{CMon}}(\mathcal C_1\sqcup\mathcal D_1),
\]
For \(p=1\), the ambient and raw relative monoids coincide, so the notation is unambiguous here. The set $\mathcal C_1$ is the set of connected closed $1$-complexes with at least one edge and $\mathcal D_1$ is the set of PL homeomorphism classes of pairs \((K,L)\) preserving \(L\) setwise, with \(K\) a connected \(1\)-complex with at least one edge and \(L\subseteq K\) a nonempty \(0\)-dimensional full subcomplex (equivalently, a nonempty independent set of vertices); the collar germ is auxiliary and is not part of the PL-homeomorphism class. The map $i_*$ is zero, because the point is a boundary in $F_1$ (a single edge with one boundary vertex has boundary the point). The connecting map sends a generator \((K,L)\) to \(|L|[\mathrm{pt}]\). Let \(e\) be the single edge with one boundary vertex and let \(c_{\mathrm{rel}}\) be the circle with one boundary vertex. Both have exactly one boundary vertex, so \(\delta(e)=\delta(c_{\mathrm{rel}})=[\mathrm{pt}]\); but \(e\) and \(c_{\mathrm{rel}}\) are not PL homeomorphic rel boundary, since their underlying spaces are an interval and a circle, respectively. Hence \(e-c_{\mathrm{rel}}\in\ker K(\delta)\), but \(e-c_{\mathrm{rel}}\notin\operatorname{im}K(j_*)\) because the image of \(K(j_*)\) is spanned by the closed generators (empty boundary), where \(K(\delta)\) and \(K(j_*)\) denote the induced maps on Grothendieck groups. Hence the group-completed relative sequence fails to be exact at the relative term. Consequently hypothesis (iv) of Definition \ref{def:filtered-boundary} is not automatic for bounded truncations, and the spectral sequence is not claimed there either.
\end{remark}

\subsection{Relative Finite Sets}

\begin{example}[Relative Finite Sets with Raw Gluing]\label{ex:sets}
Let $\mathbf{Set}_{\partial}$ be the category of finite relative sets:
\begin{itemize}
    \item \textbf{Objects:} Pairs $(X, A)$ where $X$ is a finite set and $A \subseteq X$ is a subset (called the \emph{frontier} or \emph{boundary subset}).
    \item \textbf{Morphisms:} Functions $f: X \to Y$ such that $f(A) \subseteq B$.
    \item \textbf{Additive Monoidal Structure:} Disjoint union $(X_1, A_1) \sqcup (X_2, A_2)$ with $\phi = 0 = (\emptyset, \emptyset)$.
    \item \textbf{Boundary Structure and Raw Relative Gluing:} Set $\partial(X, A) \coloneqq (A, \emptyset)$, so $\partial^2(X, A) = (\emptyset, \emptyset)$, and $\imath_{(X,A)}: (A, \emptyset) \hookrightarrow (X, A)$ is the subset inclusion. For specified inclusions of a finite set $N$ into the frontiers of $(X_1,A_1\sqcup N)$ and $(X_2,N\sqcup A_2)$, define the raw relative pushout to be the ordinary pushout of total sets, with frontier the images of the unglued parts $A_1\sqcup A_2$. No further collar contraction or quotient is performed. Its total cardinality is $|X_1|+|X_2|-|N|$ and its frontier cardinality is $|A_1|+|A_2|$.
\end{itemize}
\end{example}

\begin{proposition}[Contrast Between $\Bord(\mathbf{Set}_{\partial})$ and $\Cob(\mathbf{Set}_{\partial})$]\label{prop:set-homology}
In $\mathbf{Set}_{\partial}$:
\begin{enumerate}[label=(\roman*)]
    \item Every closed object $(S, \emptyset) \in \ker_{\emptyset}(\partial)$ is the boundary of $(S, S) \in \mathbf{Set}_{\partial}$, so $\img(\partial) = \ker_{\emptyset}(\partial)$ and the boundary bordism monoid is trivial:
    \[
    H_{\partial}(\mathbf{Set}_{\partial}) = 0.
    \]
    \item By contrast, the span cobordism category $\Cob(\mathbf{Set}_{\partial})$ is non-trivial: its objects are pairs $(X, A)$, and a morphism $[\Sigma, s, t]: (X, A) \to (Y, B)$ is a finite correspondence (matrix of natural numbers) $A \xleftarrow{s} \Sigma \xrightarrow{t} B$ between the boundary sets $A$ and $B$, with pullback composition given by matrix multiplication of correspondences.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) For any $(S, \emptyset) \in \ker_{\emptyset}(\partial)$, we have $\partial(S, S) = (S, \emptyset)$, so $(S, \emptyset) \in \img(\partial)$, making $H_{\partial}(\mathbf{Set}_{\partial}) = \Iso(\ker_{\emptyset}(\partial))/\Iso(\img(\partial)) = 0$.

(ii) In $\Cob(\mathbf{Set}_{\partial})$, a span cobordism from $(X, A)$ to $(Y, B)$ is a span $(A, \emptyset) \xleftarrow{s} (\Sigma, \emptyset) \xrightarrow{t} (B, \emptyset)$ in $\ker_{\emptyset}(\partial) \simeq \mathbf{FinSet}$. For each $(a, b) \in A \times B$, the fiber $|s^{-1}(a) \cap t^{-1}(b)| \in \mathbb{N}$ defines an $|A| \times |B|$ matrix of non-negative integers, and the fiber product $\Sigma_1 \times_B \Sigma_2$ has fibers $\sum_{b \in B} |\Sigma_1(a,b)| \cdot |\Sigma_2(b,c)|$, which is matrix multiplication.
\end{proof}

\begin{proposition}[Direct Relative Computation for Finite Sets]\label{prop:set-relative-instance}
Let $\mathbf C=\mathbf{Set}_{\partial}$ and let $\mathbf S_0$ be the full subcategory of objects $(N,P)$ with $|P|$ even. We use the raw relative pushouts defined in Example \ref{ex:sets} and the raw relative monoid of Definition \ref{def:raw-relative}; we do not assert the general exact-cobordism hypotheses of Definition \ref{def:exact-relative-pair}. Then $\mathbf S_0$ is closed under isomorphisms, direct sums, boundary, and these raw pushouts. Its closed subcategory is $\mathbf S=\{(Y,\emptyset)\}$, and its internal boundary objects are $(P,\emptyset)$ with $|P|$ even. The relative congruence and one-step relation are: here the raw congruence uses only direct-sum stabilizations, while the one-step relation is a presentation of the ambient congruence, and the computation shows that the two coincide for this example. The displayed sequence below is the direct raw/direct-sum relative sequence, not an instance of Theorem \ref{thm:relative-exact-sequence}, since \(\mathbf{Set}_\partial\) is not exact.
\begin{enumerate}[label=(\roman*)]
    \item $H_{\partial}(\mathbf S_0)\cong\mathbb Z/2\mathbb Z$ and $H_\partial^{\mathrm{raw}}(\mathbf C,\mathbf S_0)\cong\mathbb Z/2\mathbb Z$ (the parity of $|A|$), while $H_\partial(\mathbf C)=0$. The maps are $\delta=\mathrm{id}$, $j_*=0$, and $i_*=0$, giving the directly checked exact sequence
    \[
    \mathbb Z/2\xrightarrow{0}0\xrightarrow{0}\mathbb Z/2\xrightarrow{\mathrm{id}}\mathbb Z/2\xrightarrow{0}0.
    \]
    This display is cyclic: the final \(0\) is the repeated \(H_\partial(\mathbf C)\) (the second term), and the cyclic continuation from it is to the relative \(\mathbb Z/2\) (the third term).
    \item Two relative sets $(X,A)$ and $(Y,B)$ satisfy $(X,A)\sim_{1,\mathbf S_0}(Y,B)$ if and only if $|A|\equiv|B|\pmod2$. Thus the one-step relation equals the generated relative congruence.
\end{enumerate}
\end{proposition}

\begin{proof}
Stabilization by $(N,P)\in\mathbf S_0$ changes frontier cardinality by the even number $|P|$. A relative gluing---which enters only the one-step relation, not the raw congruence of Definition \ref{def:raw-relative}---along an $n$-element subset, with cap frontier of even cardinality $p$, changes frontier cardinality from $a$ to $a+p-2n$, also preserving parity. Thus frontier parity is invariant under the raw congruence and under the one-step relation.

For the converse, suppose $|A|\geq|B|$ and $|A|-|B|=2t$; the reverse case is symmetric. Choose $N_0\subseteq A$ with $|N_0|=2t$, identify $A\setminus N_0$ with $B$, and choose $T\geq\max(|X|,|Y|)$. Take $K_1=(R,\emptyset)$ with $|R|=T-|X|$, let $L_1$ be the $t$-fold disjoint union of $D=(\{0,1\},\{0,1\})$, and take $W_2=(S,S)$ with $|S|=T-|Y|$. Glue along $N_0$ on the left and along the empty set on the right. Both final total sets have cardinality $T$, both frontiers have cardinality $|B|$, and the chosen bijection $A\setminus N_0\to B$ extends to a bijection of total sets:
\[
\big((X,A)\oplus K_1\big)\amalg_{N_0}^{\mathrm{raw}} L_1
\;\cong\;
\big((Y,B)\oplus\partial W_2\big),\qquad W_2=(S,S).
\]
This is an isomorphism of relative sets, compatible with the frontier identifications, and realizes the boundary-compatible one-step relation (with $K_2=L_2=W_1=0$). This proves that equal parity implies one-step equivalence. The converse follows from the parity invariant, so the one-step relation equals the generated congruence and is transitive. The direct cardinality calculation gives $H_\partial(\mathbf S_0)\cong\mathbb Z/2$, $H_\partial^{\mathrm{raw}}(\mathbf C,\mathbf S_0)\cong\mathbb Z/2$, $\delta=\mathrm{id}$, and $j_*=i_*=0$; these maps form an exact sequence directly, without invoking Theorem \ref{thm:relative-exact-sequence}.
\end{proof}

\subsection{Graphs with Boundary Leaves}\label{subsec:graphs}

We close the section with a combinatorial example. It illustrates the raw boundary bordism computation and a failure of relative-term exactness for a non-exact boundary category; no exact-cobordism axiom is assumed.

\begin{example}[Graphs with Boundary Leaves]\label{ex:graphs}
Let \(\Graph^{\partial}\) be the category whose objects are finite simple loopless graphs \(G=(V,E)\) with a distinguished set \(B(G)\subseteq V\) of boundary leaves of valence exactly \(1\), and whose morphisms are weak maps sending boundary leaves to boundary leaves and edges to edges or vertices. Disjoint union is the additive structure, the boundary functor is \(\partial G=P_{B(G)}\) (the discrete graph on the boundary leaves), and the collar inclusion is the inclusion of boundary vertices. Vertices of valence $1$ that are not in $B(G)$ are allowed and are called \emph{interior leaves}; only the elements of $B(G)$ are required to be boundary leaves. The empty graph is initial and $\partial$ is strong monoidal for $\sqcup$; the collar maps $G\to G\sqcup H$ are injective on vertices and edges, hence monomorphisms. The discrete graph $P_S$ is an object with $B(P_S)=\emptyset$, so its vertices have no boundary-leaf designation; this is consistent with $\partial P_S=P_\emptyset$. Thus \(\Graph^{\partial}\) is a collarable boundary category.
\end{example}

\begin{proposition}[Boundary Bordism of Graphs]\label{prop:graph-homology}
Let \(\mathcal C\) be the set of isomorphism classes of connected \emph{closed} finite simple loopless graphs ($B(G)=\emptyset$) with at least one edge. Then
\[
H_{\partial}(\Graph^{\partial})\cong\operatorname{Free}_{\mathrm{CMon}}(\mathcal C).
\]
\end{proposition}

\begin{proof}
A closed object is a graph \(G\) with \(B(G)=\emptyset\). An object of \(\img(\partial)\) is a discrete graph \(P_S\) for a finite set \(S\): it is \(\partial G\) for the matching obtained by attaching one edge to each vertex of \(S\). Conversely, every boundary is discrete. Hence stable boundary equivalence is generated by adding and removing isolated vertices. Every closed graph is therefore stably equivalent to the disjoint union of its connected components with at least one edge, and no such component is stably equivalent to a point. The monoid under disjoint union is thus free commutative on the connected closed graphs with at least one edge.
\end{proof}

The even subcategory $\Graph^\partial_{\mathrm{even}}\subseteq\Graph^\partial$ consists of the graphs whose interior vertices all have even degree. We record the relative sequence for this subcategory; it is a nontrivial raw/direct-sum computation with $H_\partial(\Graph^\partial)\neq0$ and $\delta\neq0$, not an instance of Theorem \ref{thm:relative-exact-sequence}.

\begin{proposition}[Relative Sequence for the Even Graph Subcategory]\label{prop:graph-relative}
Let $\Cat=\Graph^\partial$ and $\mathbf S_0=\Graph^\partial_{\mathrm{even}}$. Let $\mathcal C_{\mathrm{even}}\subseteq\mathcal C$ be the set of isomorphism classes of connected closed objects with all vertices of even degree, and let $\mathcal C_{\mathrm{odd}}$ be the set of isomorphism classes of connected objects of $\Graph^\partial$ with at least one edge and at least one odd-degree interior vertex; the boundary designation $B(G)$ is part of the data, so different boundary designations on the same underlying graph give different elements when the resulting objects are non-isomorphic. Let $\mathcal C_{\mathrm{odd}}^{\mathrm{cl}}\subseteq\mathcal C_{\mathrm{odd}}$ be the subset of closed objects. Note that $\mathcal C_{\mathrm{odd}}\not\subseteq\mathcal C$: the odd-interior generators may have nonempty boundary, and the relative monoid is free on them even though they are not closed. We work with the raw relative monoid of Definition \ref{def:raw-relative}: the congruence is generated by direct-sum stabilizations by $\mathbf S_0$ and $\operatorname{img}(\partial)$, with no relative collar gluing. Thus the computation does not depend on any exactness assertion for $\Graph^\partial$. Then:
\begin{enumerate}[label=(\roman*)]
    \item $H_{\partial}(\Cat)\cong\operatorname{Free}_{\mathrm{CMon}}(\mathcal C)$, and
    \[
    H_{\partial}(\mathbf S_0)\cong(\mathbb Z/2\mathbb Z)\oplus\operatorname{Free}_{\mathrm{CMon}}(\mathcal C_{\mathrm{even}}),
    \qquad
    H_\partial^{\mathrm{raw}}(\Cat,\mathbf S_0)\cong\operatorname{Free}_{\mathrm{CMon}}(\mathcal C_{\mathrm{odd}}).
    \]
    \item Under these identifications, $i_*$ kills the $\mathbb Z/2\mathbb Z$ class of the one-point graph $P_1$ and includes $\operatorname{Free}_{\mathrm{CMon}}(\mathcal C_{\mathrm{even}})$; $j_*$ kills $\operatorname{Free}_{\mathrm{CMon}}(\mathcal C_{\mathrm{even}})$ and sends the closed generators of $\mathcal C_{\mathrm{odd}}$ to themselves; and $\delta$ sends a generator $G\in\mathcal C_{\mathrm{odd}}$ to $(|B(G)|\bmod 2)[P_1]$.
    \item The monoid sequence is exact at the first copy of $H_{\partial}(\Cat)$ and at the copy of $H_{\partial}(\mathbf S_0)$ following $\delta$, but not at the relative term $H_\partial^{\mathrm{raw}}(\Cat,\mathbf S_0)$: a connected graph with at least one odd-degree interior vertex and exactly two boundary leaves lies in $\ker(\delta)$ but not in $\operatorname{im}(j_*)$. Consequently the group-completed sequence also fails at the relative term. Under the cyclic convention, the final copy of $H_{\partial}(\Cat)$ is identified with the first copy of $H_{\partial}(\Cat)$ (the second term) and is exact there.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) The first isomorphism is Proposition \ref{prop:graph-homology}. For the second, closed objects of $\Graph^\partial_{\mathrm{even}}$ are the closed graphs with all vertices of even degree. Stable boundary equivalence adds discrete graphs $P_{2m}$ (the boundaries of even-interior graphs); indeed, in an even-interior graph the sum of the degrees is twice the number of edges, boundary leaves contribute \(1\), and interior vertices contribute even degrees, so the number of boundary leaves is even, and conversely every even discrete graph is the boundary of a disjoint union of paths of length \(2\), whose interior vertices have degree \(2\). Thus in the free commutative monoid on connected closed graphs the only relation is $P_2\sim0$; this leaves the order-two class of $P_1$ together with the connected edged even graphs. For the third, every graph is a relative cycle because $\partial G=P_{B(G)}$ is a closed discrete graph, hence lies in $\mathbf S=\ker_0(\partial|_{\mathbf S_0})$. The relative boundary monoid is generated by $\mathbf S_0$ and $\operatorname{img}(\partial)$; in the free commutative monoid on connected graphs, $\mathbf S_0$ kills the graphs with no odd interior vertex and $\operatorname{img}(\partial)$ kills the discrete graphs. The surviving connected generators are exactly those with at least one odd-degree interior vertex.

(ii) The description of $i_*$ follows from $P_1\in\operatorname{img}(\partial)\subseteq\kerzero$ and from the fact that the connected even graphs are generators of both monoids. The description of $j_*$ follows because a closed graph is killed in the relative monoid exactly when it lies in $\mathbf S_0$, i.e.\ when it has no odd interior vertex. For $\delta$, $\delta([G])=[\partial G]=[P_{B(G)}]$, and in $H_{\partial}(\mathbf S_0)$ the class of $P_{B(G)}$ is $(|B(G)|\bmod 2)[P_1]$.

(iii) Exactness at $H_{\partial}(\Cat)$ is $\operatorname{im}(i_*)=\operatorname{Free}(\mathcal C_{\mathrm{even}})=\ker(j_*)$. Exactness at $H_{\partial}(\mathbf S_0)$ is $\operatorname{im}(\delta)=\mathbb Z/2\mathbb Z=\ker(i_*)$; the image is the class of $P_1$, the boundary of a single edge with one boundary leaf. At the relative term, take a connected graph $G$ with an odd-degree interior vertex and exactly two boundary leaves; explicitly, let $G$ have vertices $c,u,v,w$ and edges $cu,cv,cw$, with $B(G)=\{u,v\}$. Then $c$ has degree $3$, $w$ is an interior leaf, and $|B(G)|=2$. Thus $G\in\mathcal C_{\mathrm{odd}}$, so $[G]$ is a relative generator. It lies in $\ker(\delta)$ because $|B(G)|=2$ is even. But $[G]\notin\operatorname{im}(j_*)$: the image of $j_*$ is generated by closed graphs, while the relative congruence is generated by direct-sum stabilization by components in $\mathbf S_0$ or by discrete graphs. A generator of $\mathcal C_{\mathrm{odd}}$ is not isomorphic to a component of such a stabilizer unless it lies in $\mathbf S_0$, which it does not (it has an odd interior vertex), and it has nonempty boundary, so it cannot be a closed generator. Hence $\operatorname{im}(j_*)\neq\ker(\delta)$. The same element witnesses the failure after group completion.
\end{proof}

\begin{corollary}[Group-Completed Relative Sequence for Graphs]\label{cor:graph-relative-group}
The group-completed sequence is
\[
\mathbb Z/2\mathbb Z\oplus\mathbb Z^{(\mathcal C_{\mathrm{even}})}
\xrightarrow{i_*}
\mathbb Z^{(\mathcal C)}
\xrightarrow{j_*}
\mathbb Z^{(\mathcal C_{\mathrm{odd}})}
\xrightarrow{\delta}
\mathbb Z/2\mathbb Z\oplus\mathbb Z^{(\mathcal C_{\mathrm{even}})}
\xrightarrow{i_*}
\mathbb Z^{(\mathcal C)},
\]
with $i_*$ killing the $\mathbb Z/2\mathbb Z$ summand and including $\mathbb Z^{(\mathcal C_{\mathrm{even}})}$, $j_*$ killing $\mathbb Z^{(\mathcal C_{\mathrm{even}})}$ and including $\mathbb Z^{(\mathcal C_{\mathrm{odd}}^{\mathrm{cl}})}$, and $\delta$ sending each $G\in\mathcal C_{\mathrm{odd}}$ to $(|B(G)|\bmod 2)[P_1]$. It is exact at the first copy of $\mathbb Z^{(\mathcal C)}$ and at the copy of $\mathbb Z/2\mathbb Z\oplus\mathbb Z^{(\mathcal C_{\mathrm{even}})}$ following $\delta$, but not at the relative term $\mathbb Z^{(\mathcal C_{\mathrm{odd}})}$. Under the cyclic convention, the final copy of $\mathbb Z^{(\mathcal C)}$ is identified with the first copy of $\mathbb Z^{(\mathcal C)}$ (the second term) and requires no separate claim.
\end{corollary}

\begin{proof}
Group completion of a free commutative monoid is the free abelian group on the same generators. The descriptions of the maps and the three exactness statements follow from Proposition \ref{prop:graph-relative}. The failure at the relative term is witnessed by the same graph, whose class in $\mathbb Z^{(\mathcal C_{\mathrm{odd}})}$ is nonzero and maps to zero in $\mathbb Z/2\mathbb Z\oplus\mathbb Z^{(\mathcal C_{\mathrm{even}})}$.
\end{proof}

\begin{remark}[A Combinatorial Failure of Raw Relative-Term Exactness]\label{rem:graph-relative-failure}
Proposition \ref{prop:graph-relative} gives a failure of the raw relative sequence at the relative term, i.e.\ at stage (b) of Theorem \ref{thm:relative-exactness-first}: \(\operatorname{im}(j_*)\neq\ker(\delta)\). The obstruction is the parity of the boundary leaves: a connected graph with an odd interior vertex and an even number of boundary leaves is a relative cycle whose boundary vanishes in $H_{\partial}(\Graph^\partial_{\mathrm{even}})$, but it is not a closed graph and therefore is not in the image of $j_*$. This shows that raw relative-term exactness is not automatic for arbitrary combinatorial boundary categories and identifies where the obstruction lies. It does not test Hypothesis \ref{hyp:one-step}, which is used only for stage (c).
\end{remark}

\appendix

\section{Standard Bordism Computations}
The results in this appendix are standard consistency checks for the framework of the paper; they are included for completeness and may be skipped by readers interested primarily in the new computations.

\subsection{Proof of the Manifold Specialization Theorem}\label{app:manifold-specialization-proof}
(i) We check the three Mayer--Vietoris axioms.
\begin{itemize}
    \item \emph{Relative collar pushouts.} Given $W_1,W_2$ with boundary identifications $\rho_i:A_i\oplus N\xrightarrow{\sim}\partial W_i$, choose collars $c_i:N\times[0,1]\hookrightarrow W_i$ of the two copies of $N$. The gluing map on the common boundary component $N$ is $\rho_2|_N\circ(\rho_1|_N)^{-1}$, a diffeomorphism of $N$; after composing with the collars, the quotient $W_1\amalg_N W_2$ is a compact topological manifold with boundary $A_1\sqcup A_2$. To see that it carries a canonical smooth structure, invoke the smooth collar-gluing theorem \cite{Hirsch1976}: the atlas obtained from the two smooth atlases and the collar identifications is smooth on the overlaps, because the transition maps are the given smooth gluing maps composed with the collar projections. A different choice of collars changes the atlas by a diffeomorphism supported in a collar, and any two such choices are isotopic through collar rescalings; hence the smooth structure is independent of the choices and is functorial for collar-compatible smooth maps. The quotient is the categorical pushout in the ambient category of compact topological manifolds with all continuous maps: arbitrary continuous cocone maps agreeing on $N$ induce a unique continuous map on the quotient. Functoriality follows from the universal property. Distributivity over disjoint union and associativity follow from the corresponding properties of the topological pushout and the coproduct.
    \item \emph{Interior cancellation.} The glued copies of $N$ are identified and lie in the interior of the quotient; the remaining boundary is the disjoint union of the unglued summands $A_1$ and $A_2$. This gives the isomorphism $\gamma_{W_1,N,W_2}:A_1\sqcup A_2\xrightarrow{\sim}\partial(W_1\amalg_N W_2)$ required by Axiom \ref{ax:mv-cancellation}. The compatibility diagram of that axiom commutes because the unglued boundary summands are disjoint from the identified \(N\), and the collar germs are product germs.
    \item \emph{Cylinder units.} The cylinder $M\times[0,1]$ with the product collar is a bordism $M\to M$. Collar rescaling identifies $\Cyl(M)\amalg_M W$ with $W$ and $W\amalg_N\Cyl(N)$ with $W$; these identifications are boundary-fixing collar equivalences. The monoidal identities $\Cyl(M\sqcup N)\cong\Cyl(M)\sqcup\Cyl(N)$ and $\Cyl(\emptyset)\cong\emptyset$ are immediate.
\end{itemize}
In the oriented case the identification of the two copies of $N$ is orientation-reversing on the glued boundary, so the quotient inherits a well-defined orientation and the boundary identification $\gamma$ is orientation-preserving on the unglued summands. This verifies the oriented form of the axioms.

(ii) Proposition \ref{prop:pi0-bord} applies with the displayed active category. Lemma \ref{lem:dimension-filtration} identifies the $n$-th graded piece with $\mathfrak N_n$ (respectively $\Omega_n^{\mathrm{SO}}$); the final Grothendieck presentation is Theorem \ref{thm:grothendieck-presentation}. The mixed-dimensional components account for the filtration and do not affect the graded pieces.

(iii) When $M$ is closed, the product has no corner term and its boundary is $M\times\partial W$. Thus boundary classes form a multiplicative ideal under products by closed classes. Allowing $d$ to vary gives the classical graded products; see \cite[Chapter 1]{Stong1968} for the standard ring structure.

\section{Standard Exact-Couple Material}\label{app:exact-couple}

\subsection*{Proof of Theorem \ref{thm:filtered-ss}}
For each $p$, the group-completed relative sequence gives an exact couple
\[
D^1_p=G_{\partial}(F_p\Cat),
\qquad
E^1_p=G_{\partial}(F_p\Cat,F_{p-1}\Cat),
\]
with maps $i:D^1_p\to D^1_{p+1}$ induced by the inclusion $F_p\Cat\subseteq F_{p+1}\Cat$, $j:D^1_p\to E^1_p$ induced by the quotient, and $k:E^1_p\to D^1_{p-1}$ the connecting homomorphism. The exactness of the couple at each stage gives $j\circ k\circ j\circ k=0$, so $d^1=j\circ k$ is a differential; the derived couple has $D^2_p=i(D^1_p)$, $E^2_p=\ker(d^1)/\operatorname{im}(d^1)$, and the same construction iterated produces $d^r:E^r_p\to E^r_{p-r}$ with $d^r\circ d^r=0$ and $E^{r+1}=H(E^r,d^r)$. The boundedness $F_p\Cat=\Cat$ for $p\gg0$ and $F_p\Cat=\{0\}$ for $p\ll0$ gives strong convergence to the associated graded of the induced filtration.

\subsection*{Remarks on the exact couple}
\begin{remark}[Scope of the Filtered Spectral Sequence]\label{rem:filtered-ss-scope}
Theorem \ref{thm:filtered-ss} is the standard exact-couple spectral sequence of a bounded filtered object, applied to the filtered abelian group \(G_\partial(\Cat)\). The boundary-category structure is used only to produce this filtered group and to verify the exactness hypothesis (iv) of Definition \ref{def:filtered-boundary}. The theorem is therefore a precise construction, not a new general spectral-sequence machine. Its content lies in the examples where hypothesis (iv) is checked: the one-layer case and the filtered example of Section \ref{sec:examples}.
\end{remark}

\begin{remark}[Relation to the Classical Spectral Sequence]\label{rem:kunneth-classical}
For a filtered chain complex, the standard spectral sequence of the filtered complex \cite[Chapter 5]{Weibel1994} (see also \cite{McCleary2001}) is the exact-couple form of the same construction: the $E^1$ page is the relative homology of the layers and the $E^2$ page is the homology of the associated graded. Theorem \ref{thm:filtered-ss} is the abstract boundary-category analogue, stated under the exactness hypothesis (iv) of Definition \ref{def:filtered-boundary}. We do not assert a $\Tor$ identification in the abstract boundary setting.
\end{remark}

\section{Proof of the Localization Theorem}\label{app:localization-proof}
(i) Clearly $\id_X = [0, \id_X] \in \mathcal{G}_{\partial}(\Cat)$ and $\id_X \in \mathcal{W}_{\partial}$ (taking $B_1 = B_2 = 0$ and $\widetilde{\id_X} = \id_X$). In $\mathcal{G}_{\partial}(\Cat)$, if $[B_1, \widetilde{f}]: X \to Y$ ($\widetilde{f}: X \oplus B_1 \xrightarrow{\sim} Y$) and $[B_3, \widetilde{g}]: Y \to Z$ ($\widetilde{g}: Y \oplus B_3 \xrightarrow{\sim} Z$) are composable morphisms, their composite is $[B_1 \oplus B_3, \widetilde{g} \circ (\widetilde{f} \oplus \id_{B_3})]: X \to Z$, which is strictly associative by the strictification convention. More generally, in $\mathcal{W}_{\partial}$, if $f: X \to Y$ is witnessed by $\widetilde{f}: X \oplus B_1 \xrightarrow{\sim} Y \oplus B_2$ and $g: Y \to Z$ is witnessed by $\widetilde{g}: Y \oplus B_3 \xrightarrow{\sim} Z \oplus B_4$, then $(\widetilde{g} \oplus \id_{B_2}) \circ (\id_Y \oplus \tau_{B_2, B_3}) \circ (\widetilde{f} \oplus \id_{B_3}): X \oplus (B_1 \oplus B_3) \xrightarrow{\sim} Z \oplus (B_4 \oplus B_2)$ is an isomorphism compatible with $\eta_X$ and $\eta_Z$, so $g \circ f \in \mathcal{W}_{\partial}$. Closure under $\oplus$ is immediate from the symmetry and associativity coherences of $(\kerzero, \oplus, 0)$.

For the monoidal localization, we use Day's theorem in the following form: if $\mathcal{C}$ is a symmetric monoidal category and $\Sigma$ is a class of morphisms closed under tensor products with identities and satisfying the right Ore condition, then $\mathcal{C}[\Sigma^{-1}]$ carries a symmetric monoidal structure and the localization is strong symmetric monoidal \cite{Day1973}. In the present case $\mathbf{H}_{\partial}(\Cat)$ is the localization of $\mathcal{G}_{\partial}(\Cat)$ at \emph{all} of its morphisms. This localization is the groupoid completion of $\mathcal{G}_{\partial}(\Cat)$; it exists for any category, without an Ore condition. The tensor product descends to the groupoid completion because it is a functor and every morphism is inverted, and the symmetric monoidal coherence is inherited from $\mathcal{G}_{\partial}(\Cat)$. Hence $\mathbf{H}_{\partial}(\Cat)$ is a symmetric monoidal groupoid and $\mathcal{L}$ is strong symmetric monoidal. The same argument applies to $\mathbf{H}^{\mathrm{amb}}_{\partial}(\Cat)=\kerzero[\mathcal{W}_{\partial}^{-1}]$, where $\mathcal{W}_{\partial}$ is a wide symmetric monoidal subcategory; there the right Ore condition is part of the hypothesis that the localization be monoidal, and when it holds the localization is strong symmetric monoidal.

(ii) Since $0$ is initial in a collarable boundary category, for every $B \in \img(\partial)$ the unique map $u_B: 0 \to B$ is the morphism $[B, \id_B]: 0 \to B$ of $\mathcal{G}_{\partial}(\Cat)$ (witnessed by $\id_B: 0 \oplus B \xrightarrow{\sim} B$). Every morphism $[B,\widetilde{f}]:X\to Y$ of $\mathcal{G}_{\partial}(\Cat)$ factors as
\[
[B,\widetilde{f}]
=
[0,\widetilde{f}]\circ(\id_X\oplus u_B),
\]
where $\id_X\oplus u_B:X\to X\oplus B$ is the monoidal product of $\id_X$ and $u_B$, and $[0,\widetilde{f}]:X\oplus B\to Y$ is the morphism induced by the isomorphism $\widetilde{f}:(X\oplus B)\oplus 0\xrightarrow{\sim}Y$. The morphism $[0,\widetilde{f}]$ is an isomorphism in $\mathcal{G}_{\partial}(\Cat)$, with inverse $[0,\widetilde{f}^{-1}]$. Therefore, if $F$ is symmetric monoidal and sends every $u_B$ to an isomorphism, then
\[
F([B,\widetilde{f}])=F([0,\widetilde{f}])\circ\big(\id_{F(X)}\otimes_{\mathbf{M}}F(u_B)\big)
\]
is a composite of isomorphisms. Conversely, if $F$ inverts every morphism of $\mathcal{G}_{\partial}(\Cat)$, it inverts each $u_B$. This proves the stated equivalence. The universal property of the localization then gives the unique factorization $\overline{F}$; in the ambient case this uses the right Ore hypothesis on $\mathcal{W}_{\partial}$ from part (i).

(iii) If $X \sim_{\partial} Y$ in $H_{\partial}(\Cat)$, there exist $B_1, B_2 \in \img(\partial)$ and an isomorphism $\varphi: X \oplus B_1 \xrightarrow{\sim} Y \oplus B_2$ in $\kerzero$. The canonical injections $\eta_X: X \to X \oplus B_1$ and $\eta_Y: Y \to Y \oplus B_2$ are the underlying elementary morphisms of the morphisms $[B_1,\id]:X\to X\oplus B_1$ and $[B_2,\id]:Y\to Y\oplus B_2$ of $\mathcal{G}_{\partial}(\Cat)$. The isomorphism $\varphi$ gives the morphism $[0,\varphi]:X\oplus B_1\to Y\oplus B_2$. Hence the composite
\[
\mathcal{L}([B_2,\id])^{-1} \circ \mathcal{L}([0,\varphi]) \circ \mathcal{L}([B_1,\id]): \mathcal{L}(X) \xrightarrow{\sim} \mathcal{L}(Y)
\]
is an isomorphism in $\mathbf{H}_{\partial}(\Cat)$. Conversely, every morphism $[B,\widetilde{f}]:A\to C$ of $\mathcal{G}_{\partial}(\Cat)$ satisfies $A\sim_{\partial}C$ in $H_{\partial}(\Cat)$, because $\widetilde{f}:A\oplus B\xrightarrow{\sim}C\oplus0$ is a stable boundary equivalence. Hence any finite zigzag of morphisms of $\mathcal{G}_{\partial}(\Cat)$ connecting $X$ and $Y$ forces $X\sim_{\partial}Y$ by transitivity of $\sim_{\partial}$. Therefore $\Iso(\mathbf{H}_{\partial}(\Cat)) \simeq H_{\partial}(\Cat)$.

\end{document}